\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[section]{placeins}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[unicode,hidelinks]{hyperref}

\setlist{itemsep=0.25em,topsep=0.4em}

\theoremstyle{plain}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[proposition]{Example}

\newcommand{\newterm}[1]{\textbf{#1}}
\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}
\newcommand{\Tr}{\operatorname{Tr}}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{needspace}
\theoremstyle{definition}
\newtheorem{theorem}[proposition]{Theorem}
\newtheorem{mainresult}[proposition]{Theorem}
\newcommand{\framedresult}[1]{%
  \par\addvspace{8pt}\begingroup
  \setlength{\fboxsep}{8pt}\setlength{\fboxrule}{.65pt}%
  \noindent\fbox{%
    \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}%
    \setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}%
    \setlength{\abovedisplayshortskip}{5pt}\setlength{\belowdisplayshortskip}{5pt}%
    #1\end{minipage}}%
  \par\endgroup}
\newtheorem*{sharpresult}{Corollary}
\newcommand{\sharpcor}{\hyperref[cor:sharp]{projection corollary}}
\newcommand{\introdisplays}{%
  \setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}%
  \setlength{\abovedisplayshortskip}{2pt}\setlength{\belowdisplayshortskip}{3pt}}
\newcommand{\resultdisplay}{%
  \setlength{\abovedisplayskip}{10pt}\setlength{\abovedisplayshortskip}{10pt}%
  \setlength{\belowdisplayskip}{7pt}\setlength{\belowdisplayshortskip}{7pt}%
  \setlength{\fboxsep}{5pt}}
\newcommand{\profiletable}{%
  \resultdisplay\renewcommand{\arraystretch}{1.22}\setlength{\arraycolsep}{8pt}}
\newcommand{\topic}[1]{\par\Needspace{3.5\baselineskip}\smallskip\noindent{\bfseries #1}\enspace\ignorespaces}
\newcommand{\lead}[1]{\par\Needspace{4\baselineskip}\medskip\noindent{\large\bfseries #1\par}\smallskip}
\newcommand{\sect}[1]{\hyperref[#1]{Section~\ref*{#1}}}
\newcommand{\appref}[1]{\hyperref[#1]{Appendix~\ref*{#1}}}
\newcommand{\thmref}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cH}{\mathcal H}

\tikzset{pathline/.style={-{Stealth[length=2.3mm]},line width=.85pt,draw=black},
box/.style={draw=black,fill=white,align=center,inner sep=6pt,font=\small},
branch/.style={box,draw=black,fill=white},
side/.style={box,dashed,fill=white}}
\title{Rényi Entropy Densities and Local Limits of Pure Translation-Invariant States}
\author{Minchan Jeong}
\date{}
\makeatletter
\newcommand{\introsection}{\@startsection{section}{1}{\z@}%
  {-1.7ex}{2.3ex plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand{\@maketitle}{\begin{center}
  {\LARGE\bfseries\resizebox{\linewidth}{!}{\@title}\par}\medskip
  {\large\@author\par}\smallskip
  {\small Center for Artificial Intelligence and Natural Sciences, Korea Institute for Advanced Study\\
  85 Hoegiro, Dongdaemun-gu, Seoul 02455, Republic of Korea\\
  \href{mailto:mcjeong@kias.re.kr}{\texttt{mcjeong@kias.re.kr}}}
\end{center}}
\makeatother
\hypersetup{pdftitle={Rényi Entropy Densities and Local Limits of Pure Translation-Invariant States},
  pdfauthor={Minchan Jeong},pdfsubject={Mathematical physics},bookmarksdepth=2}
\begin{document}
\maketitle
\begingroup
\renewenvironment{abstract}{\small\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par\smallskip}
\begin{abstract}
For pure translation-invariant states on the infinite spin lattice $\Z^D$, the energy infimum at fixed von Neumann entropy density $s$ is independent of all higher Rényi densities.
For each realizable choice of these densities, the local limits are exactly the translation-invariant states of entropy density at least $s$.
Thus for every summable translation-invariant interaction the infimum equals the minimum energy per spin over this larger class.
We can match finitely many local expectations exactly in the relative interior of their joint range over this class.
For $d$ levels per site and $0\le s<\log d$, we classify all possible densities $s_a$ with $1<a\le\infty$.
Writing $t=1-1/a$, we obtain precisely the nondecreasing concave functions $F(t)=t s_a$ on $[0,1]$ with $F(0)=0$ and $F(t)\le st$.
We place auxiliary spins from hopping ground states to realize $F$ and encode them in words with fixed letter counts to match local data.
The approximants can also have $s_a=s$ for $0<a<1$ and sharp projection exponents.
Correlated digits and a three-spin phase give a second construction with equal densities at all positive orders.
For $D\ge2$ with $s_a=s>0$ at $a\ge1$, we classify lower bounds on the maximum mutual information between regions separated by a fixed fraction of the cube side $m$.
One state gives at least $c_\gamma m^D/(\log m)^\gamma$ for each $\gamma>1$ and all sufficiently large $m$.
The threshold is sharp, including on honeycomb and kagome lattices.
\end{abstract}
\endgroup
\begingroup
\introdisplays
\introsection{Introduction}\label{sec:intro}
Which states are local limits of pure translation-invariant states with prescribed Rényi densities of orders $a\ge1$?
Whenever these densities are realizable, only the von Neumann density constrains the limits.
On $\Z^D$ with $d$ levels per site ($D\ge1$, $d\ge2$), let $\mathcal T$ denote the translation-invariant states and $\mathcal P_{d,D}$ those pure on the full algebra.
Write $\rho_{B_m}=\omega_{B_m}$ for the restriction of $\omega\in\mathcal T$ to a cube of volume $V=m^D$.
For the Rényi entropies $S_a$ in natural units (\sect{sec:principle}), write whenever the limits exist
\[
 s_a(\omega)=\lim_{m\to\infty}\frac{S_a(\rho_{B_m})}{V},\qquad
 F_\omega(t)=t\,s_a(\omega)\quad(t=1-1/a,\ 1<a\le\infty),\qquad F_\omega(0)=0 .
\]
Since $s_a$ can jump at $a=1$, we fix the von Neumann density $s=s_1$ separately from $F$.
\[
 \mathcal P(s,F)=\{\omega\in\mathcal P_{d,D}:s_1(\omega)=s,\ F_\omega=F\},
 \qquad
 \mathcal K_s=\{\sigma\in\mathcal T:s_1(\sigma)\ge s\}.
\]
Each state in $\mathcal P(s,F)$ realizes all prescribed densities at once, while $\mathcal K_s$ includes mixtures.
Local convergence means trace norm convergence on every fixed finite region.

\framedresult{%
\begin{mainresult}[Local limits and the energy infimum]\label{thm:energy}
Suppose $\mathcal P(s,F)\ne\varnothing$.
For any summable translation-invariant interaction $\Phi$ with energy per spin $e_\Phi$,
\[
 \overline{\mathcal P(s,F)}^{\,\mathrm{loc}}=\mathcal K_s
 \qquad\text{and}\qquad
 \inf_{\omega\in\mathcal P(s,F)} e_\Phi(\omega)
 =\min_{\sigma\in\mathcal K_s} e_\Phi(\sigma).
\]
Any real function continuous for local convergence can replace $e_\Phi$.
Both identities still hold if we restrict both classes to the same values of finitely many continuous affine functions in the relative interior of their joint range on $\mathcal K_s$ (\sect{sec:exactlocal}).
\end{mainresult}}

\framedresult{%
\begin{mainresult}[Classification of higher Rényi densities]\label{thm:range}
We have $\mathcal P(s,F)\ne\varnothing$ exactly when
\[
 0\le s<\log d,\qquad F(0)=0,\qquad F(t)\le st,\qquad
 F\text{ is nondecreasing and concave on }[0,1].
\]
One state works for all growing balls and boxes with diverging side lengths (\sect{sec:shapes}).
\end{mainresult}}

\medskip
\noindent
\appref{app:energy} proves \thmref{thm:energy}.
\sect{sec:probprojection} and \appref{app:placement} prove \thmref{thm:range}.
\endgroup

\clearpage
\begingroup
\introdisplays
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2ex plus -.2ex}{.8ex}{\normalfont\large\bfseries}}
\makeatother
\subsection{Different spectra with the same local limits}\label{sec:energyintro}
\begingroup
\profiletable
At $0<s<\log d$, \thmref{thm:range} allows all three profiles below.
The largest eigenvalue $\lambda_{\max}$ of $\rho_{B_m}$ has exponential rate $F(1)$ since $S_\infty=-\log\lambda_{\max}$.
\[
\begin{array}{c|ccc}
 F(t) & st & s\min(t,1/2) & 0 \\ \hline
 \displaystyle\lim_{V\to\infty}-V^{-1}\log\lambda_{\max} & s & s/2 & 0
\end{array}
\]
\endgroup
\begingroup
\resultdisplay
For every admissible $F$, the same criterion decides whether $\sigma\in\mathcal T$ is a local limit.
\[
 \boxed{\displaystyle
 s_1(\sigma)\ge s\quad\Longleftrightarrow\quad
 \forall r\ge1,\quad \inf_{\omega\in\mathcal P(s,F)}
 \|\omega_{B_r}-\sigma_{B_r}\|_1=0 .}
\]
At fixed $r$, one trace norm bound controls all norm-one observables on $B_r$.
\endgroup

For qubits let $h=\ket1\bra1$ and choose $0<p<1/2$ with binary entropy $s$.
For every admissible $F$,
\[
 \inf_{\omega\in\mathcal P(s,F)}\omega(h)
 =\min_{\sigma\in\mathcal K_s}\sigma(h)=p .
\]
Only a mixed product attains $p$ (Example~\ref{ex:nonattain}).
For every admissible $F$, pure states approach $p$ and attain each value in $(p,1-p)$ (\sect{sec:exactlocal}).

\begin{sharpresult}[Optimal projection exponents]\phantomsection\label{cor:sharp}
Both identities in \thmref{thm:energy} persist on the subclass $\mathcal A_{s,F}\subseteq\mathcal P(s,F)$ with $s_a=s$ for $0<a<1$ and, uniformly in the log rank per spin $0\le R\le\log d$,
\[
 \max\nolimits_{P=P^*=P^2,\ \operatorname{rank}P\le e^{VR}}\Tr(P\rho_{B_m})
 =e^{-V C(R)+o(V)},\qquad C(R)=\max\nolimits_{0\le t\le1}\{F(t)-tR\}.
\]
For any realization the liminf of the decay exponent is at least $C(R)$ (Lemma~\ref{lem:optimal}).
At fixed $s$, $F(t)=st$ maximizes $C(R)$ at $\max(s-R,0)$.
\end{sharpresult}

For any nonempty trial family $\mathcal N\subseteq\mathcal K_s$, Proposition~\ref{prop:family} gives
\[
 \inf_{\nu\in\mathcal N}\nu(h)=\min_{\sigma\in\mathcal K_s}\sigma(h)
 \quad\text{for every local }h=h^*
 \quad\Longleftrightarrow\quad
 \overline{\mathcal N}^{\,\mathrm{loc}}=\mathcal K_s .
\]
One range tests the closed convex hull of trial marginals.
All ranges force approximation of pure targets by individual states (\sect{sec:familyproof}).
\sect{sec:map} applies this test to neural quantum states.

\subsection{How the construction separates local data from the spectrum}\label{sec:encodingintro}
The placement of auxiliary spins fixes $F$.
The spectral decomposition of the target block $\sigma_{B_b}$ then determines the encoding basis and the frequencies of its letters.
\[
\begin{array}{rcl}
 (s,F)&\xrightarrow{\ \text{placement in \sect{sec:placement}}\ }&
       \text{spins with the prescribed profile}\\[2pt]
 \sigma_{B_b}=\sum_i p_i\ket{\phi_i}\bra{\phi_i}
   &\xrightarrow{\ \text{encoding in \appref{app:energy}}\ }&
       \text{words with fixed counts of the }\phi_i .
\end{array}
\]
For $M$ blocks of $b^D$ sites, take $\sum_i n_i=M$ and $n_i/M\to p_i$.
The word span has dimension
\[
   \frac{M!}{\prod_i n_i!}
    =\exp\!\left[M S_1(\sigma_{B_b})+o(M)\right],\qquad
   S_1(\sigma_{B_b})\ge b^D s .
\]
A small tracial component makes the entropy bound strict.
A change of one letter alters the counts.
Thus even for a coherent superposition, the single-block marginals $\rho_j$ satisfy
\[
          \frac1M\sum_{j=1}^M\rho_j
          =\sum_i\frac{n_i}{M}\ket{\phi_i}\bra{\phi_i}
          \ \longrightarrow\ \sigma_{B_b}.
\]
Translation invariance turns spatial averages into local expectations.
We fix the encoding range before taking the entropy limit (\appref{app:energy}).
\clearpage
\subsection{Two wave functions and one spectral bound}\label{sec:routes}
We use two auxiliary chains with equal densities across orders.
Write $\rho_m$ for an interval state with $S_1(\rho_m)/m\to r$.
Group basis words by a label $z$, a pair of sums for the phase chain or an ordered list for the hopping chain.
Both give blocks of mass $p_z$ with normalized states $\sigma_z$.
In operator norm,
\[
 \rho_m=\bigoplus_z p_z\sigma_z,\qquad
 \|\rho_m\|=\max_z p_z\|\sigma_z\|\le\max_z p_z .
\]
If $\max_z p_z\le e^{-mr+o(m)}$, then for $1\le a\le\infty$,
\[
 mr-o(m)\le -\log\|\rho_m\|=S_\infty(\rho_m)
 \le S_a(\rho_m)\le S_1(\rho_m)=mr+o(m).
\]
For $0<a<1$, many small eigenvalues can still raise the density.
By \sect{sec:tiny} all these orders have density $r$ exactly when, for every fixed $x>r$,
\[
 \#\{i:\lambda_i(\rho_m)\ge e^{-mx}\}\le e^{mr+o(m)}
 \qquad\text{(counting multiplicity)} .
\]

\subsection{What prevents spectral concentration?}\label{sec:concentration}
The three-spin phase cancels entries between labels, while the digit law bounds each label's mass.
In the hopping chain, Slater determinant amplitudes suppress particle-count fluctuations.

\topic{Why three spins?}
At site $j$ add a correlated digit $d_j$ to an independent bit $b_j$ to form $u_j=d_j+b_j$.
Changing $X_i=u_i-\E u_i$ in $X_iX_jX_k$ leaves a term proportional to $X_jX_k$.
A change at $j$ can then affect the response at a distant $k$ (\appref{app:phase}).
A pair leaves a linear term.
For the digit law of \sect{sec:source}, the square-summable pair phases in Proposition~\ref{prop:minimal} give $s_1=0$.

For $n\ge4$, $n\equiv0,4\pmod6$, use roots $\beta_n>1$ and $\lambda\notin\mathbb R$ of $1-\sum_{j=1}^{n-1}x^j+x^n$.
On $I$ of length $m$, the phase separates words by the label $L_I$ (\appref{app:phase}).
\[
 L_I(u)=\Big(\sum_{j\in I}u_j\lambda^j,\sum_{j\in I}u_j\Big),\qquad
 L_I(u)\ne L_I(v)\ \Longrightarrow\ \rho_I(u,v)=0 .
\]
Equal sums at $\lambda$ agree at its algebraic conjugate $\beta_n^{-1}$, where allowed digit words have distinct sums (\appref{app:degrees}).
Given the bits, a label selects at most one digit word of probability $O_n(\beta_n^{-m})$.
The qubit code preserves $r=\log\beta_n\to\log 2$ and exact local formulas (\thmref{thm:headline}).

\topic{Ordered internal states.}
Delete vacancies as in Huayu Liu~\cite[Eq.~(2.1)]{huayu}.
For filling $p\in(0,1)$ and $q\ge2$ uniform internal states, $r=p\log q$.
Each list of length $k$ has mass $\Pr(N_m=k)q^{-k}\le\E q^{-N_m}$ for particle count $N_m$.
Independent positions give rank-one blocks (\sect{sec:ordered}).
\[
\begin{array}{lcc}
 & \E q^{-N_m} & s_\infty\\
 \text{Independent positions} & (1-p+p/q)^m & -\log(1-p+p/q)<r\\
 \text{Hopping ground state} & e^{-mr+O(\log m)} & r .
\end{array}
\]
Exact nearest-neighbor conversion from phase to hopping needs linear depth (Proposition~\ref{prop:convert}).

\subsection{From a prescribed curve to a wave function}\label{sec:choice}
To vary the density with the order, group short intervals (tiles) into random cycles.
A tile starts with an auxiliary spin (register) or is blank.
Its entropy budget is the register chain's density or zero.
Budgets sum to $s$ times the cycle length.
For their sum $Y_m$ over tile starts in $m$ sites, \sect{sec:cycles} gives
\[
 -\log\E e^{-tY_m}=mF(t)+O(\log m),\qquad F(t)=\min_{0\le R\le s}\{tR+C(R)\}.
\]
Take square roots of cycle probabilities as amplitudes.
Changing the number of starts displaces a register list.
Lemma~\ref{lem:place} uses this displacement to prove purity.
Encoding in the target eigenbasis then gives local approximation (\sect{sec:energy}).
\clearpage
\subsection{How much information can distant regions share?}\label{sec:freedom}
Local convergence tests fixed regions.
We now maximize over pairs of regions in $B_m$ whose separation grows at least linearly with $m$.
Use $S(U)=S_1(\rho_U)$, Euclidean distance and $\mathcal I_1=0$.
For $m\ge2$ set
\[
 I(U:W)=S(U)+S(W)-S(U\cup W),\qquad
 \mathcal I_m=\max_{\substack{U,W\subset B_m\\
                 {\rm dist}(U,W)\ge m/(32\sqrt D)}} I(U:W).
\]

\begin{mainresult}[Sharp rates for distant mutual information]\label{thm:profile}
Fix $d,D\ge2$, $0<s<\log d$ and $h\colon\mathbb N\to[0,\infty)$.
There exists $\omega\in\mathcal P_{d,D}$ with $s_a=s$ for $1\le a\le\infty$ and $\mathcal I_m\ge c h(m)$ for some $c>0$ at all large $m$ exactly when
\[
 \sum_{j\ge1}\max_{2^{j-1}\le m\le 2^j}\frac{h(m)}{m^D}<\infty .
\]
One state satisfies the first bound below with fixed $c>0$.
For every $\gamma>1$ the second holds with some $c_\gamma>0$ for all sufficiently large $m$,
\[
 \mathcal I_m\ge \frac{c\,m^D}{\log m\,(\log\log m)^2}
             \ge \frac{c_\gamma m^D}{(\log m)^\gamma}.
\]
For $\gamma\le1$ no invariant spin state of finite site dimension meets this bound at all large $m$.
\end{mainresult}

\topic{Why the threshold is one.}
At $m=2^j\ge2$, the logarithmic rate requires $\sum_j j^{-\gamma}<\infty$.
Tiling bounds each scale by a drop in entropy per site.
Conversely, couple spin differences between parallel phase or hopping chains with strength $\delta a_k$ at scale $2^k$ for fixed small $\delta>0$.
For suitable grids in $U,W$ the construction in \sect{sec:robust} gives
\[
 \sum_k a_k^2<\infty,\qquad I(U:W)\ge c\,m^D a_k^2
 \qquad (4\cdot2^k\le m<8\cdot2^k).
\]
Choose the squared strengths to dominate the dyadic maxima (\appref{app:robust}).

\topic{A circuit test.}
For each admissible $h$ choose the state from \thmref{thm:robust}.
Paired grid measurements give the trace distance bound $\tfrac12\|\rho_{B_m}-\sigma_m\|_1\to1$ for outputs $\sigma_m$ of bounded-range circuits of depth $o(m)$ on independent parallel slabs of bounded width in any orientation (Corollary~\ref{cor:input}).

\begin{corollary}[Periodic lattices]\label{cor:cells}
For $b$ spins per cell, convert per-spin rates to cell rates by
\[
    V=bm^D,\qquad (s_{\rm cell},F_{\rm cell},R_{\rm cell})=b(s,F,R).
\]
Theorems~\ref{thm:energy} and~\ref{thm:range} hold under cell translations.
Exact symmetry on a fixed patch preserves the infimum for symmetric energies (\sect{sec:cellenergy}).
For uniform spins in $D\ge2$, the sharp rates hold at a geometry-dependent gap fraction.
Coupling rotated copies on bonds or triangles gives global $180^\circ$ symmetry on the honeycomb and $120^\circ$ on kagome (\sect{sec:periodic}).
\end{corollary}

\subsection{Duality and physical constraints}\label{sec:consequences}
Let $M_L,M_R$ be the weakly closed algebras of the two half-chains in the cyclic representation and $M_R'$ the commutant of $M_R$.
Ruizhi Liu and van Luijk~\cite[Theorem~2.2]{duality} proved the equivalence below for pure translation-invariant chains.
\thmref{thm:general} extends it to mixed states at finite site dimension.
\[
       s_1=0\quad\Longleftrightarrow\quad M_L=M_R'
       \qquad\text{(half-chain Haag duality)}.
\]
Must every such pure chain satisfy duality?
The qutrit chain of \thmref{thm:main} has $s_1=\log\beta_4>0$, hence $M_L\subsetneq M_R'$.
For Huayu Liu's earlier counterexample see \sect{sec:prior}.

\sect{sec:applications} gives spin singlets at half filling and examples where all line marginals in two dimensions or all plane marginals in three coincide for an area law and a volume law.
\endgroup

\clearpage

\begingroup
\linespread{0.92}\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.9em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Local states and energy at a fixed profile}\label{sec:energy}
Fannes, Nachtergaele and Werner~\cite[p.~249]{fnw} proved weak-$*$ density of pure invariant states among invariant states on a spin chain.
We fix the entire higher profile of the approximants and determine the local closure in every dimension.
The construction in \sect{sec:placement} supplies the prescribed spectrum.
\appref{app:energy} proves the approximation and the claims below about exact constraints and variational families.

\subsection{Local approximation and the variational identity}\label{sec:variational}
Fix $(s,F)$ as in \thmref{thm:range} and write $\bar S(\sigma)=s_1(\sigma)$ for the von Neumann entropy density.
A local energy term $h$ gives the energy per site $e_\Phi(\omega)=\omega(h)$ when summed over translates in a translation-invariant state.
The \sharpcor\ shows that even imposing the smallest possible projection exponent at every rank rate leaves the energy infimum unchanged.
More generally, for any $\sigma\in\mathcal T$,
\[
  \bar S(\sigma)\ge s
  \quad\Longleftrightarrow\quad
  \forall r\ge1,\ \forall\epsilon>0,\ \exists\omega\in\mathcal A_{s,F}
  \quad \|\omega_{B_r}-\sigma_{B_r}\|_1<\epsilon ,
\]
where subscripts denote reduced matrices.
Here $\|\cdot\|_1$ is the trace norm.
The same $\omega$ approximates the expectation of every norm-one observable on $B_r$ to within $\epsilon$.
The local closure and energy infimum are unchanged if we retain only purity, translation invariance and $s_1=s$ on the approximating side.

\topic{Why the threshold is $s$.}
Every finite cube of an approximant has entropy at least $s$ times its volume by tiling.
This lower bound survives local convergence.
The converse uses the fixed counts in \sect{sec:encodingintro}, with the encoding range fixed before the entropy limit.
The entropy density of the target can exceed that of every approximant.

\begin{example}[An infimum without a pure minimizer]\label{ex:nonattain}
For qubits let $h=\ket{1}\bra{1}$ and $0<s<\log 2$.
If $p\in(0,1/2)$ solves $-p\log p-(1-p)\log(1-p)=s$, then
\[
       \inf_{\omega\in\mathcal A_{s,F}}\omega(h)=p
       \qquad\text{for every admissible }F .
\]
Indeed, at occupation $q=\sigma(h)$ the one-site entropy is at most the binary entropy of $q$, by dephasing.
Hence $\bar S\ge s$ requires $q\ge p$.
The product with one-site matrix $\operatorname{diag}(1-p,p)$ attains $p$.
Equality forces this diagonal marginal and saturation of subadditivity on every cube, so the mixed product is the unique minimizer.
\end{example}
\subsection{Local limits under exact constraints}\label{sec:exactlocal}
Which joint values can one pure state match while approximating a prescribed target?
For the admissible pair $(s,F)$ write
\[
 \mathcal K_s=\{\sigma\in\mathcal T:\bar S(\sigma)\ge s\},
 \qquad E_s(h)=\min_{\sigma\in\mathcal K_s}\sigma(h).
\]
The set $\mathcal K_s$ is compact and convex by Eq.~\eqref{eq:localtiling} and entropy concavity.

\begin{theorem}[Local limits with exact constraints]\label{thm:interior}
Let $x:\mathcal K_s\to\mathbb R^n$ be continuous and affine, and put $Y=x(\mathcal K_s)$.
Fix $u$ in the interior of $Y$ relative to its affine hull.
For $X\subseteq\mathcal K_s$ write $X[u]=\{\omega\in X:x(\omega)=u\}$.
\resultdisplay
Then
\[
 \boxed{\overline{\mathcal A_{s,F}[u]}^{\,\mathrm{loc}}
 =\overline{\mathcal P(s,F)[u]}^{\,\mathrm{loc}}=\mathcal K_s[u].}
\]
One may require the approximants to obey the same spectral limits on every sequence of regions in Lemma~\ref{lem:sections}.
\end{theorem}

Thus one can match a marginal exactly in the relative interior by fixing expectations of a Hermitian basis, while approximating any compatible target on larger cubes.
For a single local term $h$, every value strictly between $E_s(h)$ and $-E_s(-h)$ occurs.
Example~\ref{ex:nonattain} shows why a boundary value can exclude every pure state.
We encode a finite choice of nearby targets and vary the amplitudes until the constraints hold exactly (\sect{sec:interiorproof}).

\topic{Summable interactions.}
The variational identity also applies to translation-invariant interactions $\Phi$ with
\[
 h=\sum_{X\ni0}\frac{\Phi(X)}{|X|},\qquad
 \sum_{X\ni0}\frac{\|\Phi(X)\|}{|X|}<\infty .
\]
The expectation of $h$ is continuous by norm convergence.
Dividing each term among its sites counts it once in the open cube Hamiltonian.
For each fixed shape the fraction lost to the boundary tends to zero, so dominated convergence gives $e_\Phi(\omega)=\omega(h)$.

\subsection{The energy cost of restricting the trial states}\label{sec:energycost}
A family that cannot approximate a target on a fixed cube may still reproduce every energy infimum at that range.
The distinction is whether mixtures of the trial marginals can approximate the target marginal.

\begin{proposition}[Energy error of a variational family]\label{prop:family}
Fix a nonempty family $\mathcal N\subseteq\mathcal K_s$.
Let $K_r$ consist of all $B_r$ marginals of $\mathcal K_s$ and $C_r$ be the closed convex hull of the $B_r$ marginals of $\mathcal N$.
For self-adjoint $h$ supported on $B_r$, the worst error is
\[
 \Delta_r=\sup_{\|h\|\le1}\left[\inf_{\nu\in\mathcal N}\nu(h)-E_s(h)\right]
 =\max_{\rho\in K_r}\min_{\tau\in C_r}\|\rho-\tau\|_1 .
\]
With the same family at every range,
\[
 \Delta_r=0\ \text{for every }r
 \quad\Longleftrightarrow\quad
 \overline{\mathcal N}^{\,\mathrm{loc}}=\mathcal K_s .
\]
\end{proposition}

At one range the formula tests mixtures.
Over all ranges, purity and \thmref{thm:energy} give approximation by individual members.
Section~\ref{sec:familyproof} also bounds the error in computing the benchmark $E_s(h)$ on a finite cube.

\subsection{Periodic lattices and exact symmetry on a finite patch}\label{sec:cellenergy}
We measure entropy and energy per physical spin.
A symmetry that moves sites between cells imposes a further condition.
Consider $b$ distinct translates $t_j+T\Z^D$ with $T$ invertible and $d_j\ge2$ levels on sublattice $j$.
We require invariance under translations by $T\Z^D$.

\begin{corollary}[Energy per spin on periodic lattices]\label{cor:cellenergy}
Theorems~\ref{thm:energy} and~\ref{thm:range} and the \sharpcor\ hold per spin on boxes of complete cells with every side diverging, provided
\[
         0\le s<\frac1b\sum_{j=1}^b\log d_j .
\]
Let a finite group $G$ act by site symmetries normalizing the cell translations, preserving site dimensions and possibly acting by on-site unitaries.
If the energy per spin of a summable interaction is $G$-invariant, the pure infimum at fixed $(s,F)$ is unchanged when, for any prescribed finite patch $B$, we require
\[
     \omega(gA)=\omega(A)\qquad(g\in G,\ A\text{ supported in }B).
\]
Every $G$-invariant target in $\mathcal K_s$ remains locally approximable under these exact constraints.
\end{corollary}

\begin{proof}
Group each cell into one site of dimension $q=\prod_j d_j$.
This preserves purity, local convergence and the translation action.
For $n$ cells the volume is $bn$ spins, so the cell parameters and the projection exponent obey
\[
 (s_{\rm cell},F_{\rm cell},R_{\rm cell})=(bs,bF,bR),\qquad
 C_{\rm cell}(bR)=bC(R).
\]
Divide the energy per cell by $b$.

Each symmetry sends $(x,j)$ to $(M_g x+c_{g,j},\pi_g(j))$ for an integer unimodular matrix $M_g$, lattice shifts $c_{g,j}$ and a permutation $\pi_g$.
The image of a cell cube differs from the full cells of $M_g B_m$ by $O(m^{D-1})$ spins.
The entropy triangle inequality bounds the change of $S_1$ by the same order.
Translates of $M_g B_m$ tile the lattice.
Packing a large ordinary cube with these tiles at fixed $m$ gives a lower bound on their entropy density by the cube limit.
Conversely, packing $M_g B_m$ with fixed cubes leaves a vanishing fraction as $m\to\infty$.
Taking the cube side to infinity gives the reverse bound.
Thus $G$ preserves $\mathcal K_s$.

For a Hermitian basis $(A_i)$ on $B$, let $y(\tau)=(\tau(gA_i))_{g,i}$ and let $P$ average the group index.
The compact convex image $Y=(1-P)y(\mathcal K_s)$ is invariant under group shifts.
Averaging the orbit of a point of its relative interior stays in that interior and gives zero.
Apply \thmref{thm:interior} to $x=(1-P)y$ at zero.
Finally, averaging any minimizing state in $\mathcal K_s$ over $G$ gives an invariant minimizer by affinity of the energy.
Approximating it proves the assertion.
\end{proof}

The patch may grow along the approximating sequence.
Requiring one pure state to have the symmetry on the entire algebra is a separate problem (\sect{sec:map}).

\section{The largest eigenvalue and the entropy gap}\label{sec:principle}
To test spectral concentration in a block $\rho$, write $\|\cdot\|$ for the operator norm and use
\[
 S_0=\log\operatorname{rank}\rho,\qquad
 S_1=S=-\Tr(\rho\log\rho),\qquad
 S_a=\frac{\log\Tr(\rho^a)}{1-a},\qquad
 S_\infty=-\log\|\rho\|,
\]
where the third formula applies to $0<a<\infty$ with $a\ne1$.
On a chain write $\rho_m$ for $\rho_{B_m}$.

\subsection{A criterion in terms of blocks}\label{sec:blocks}
Consider any orthogonal decomposition $\rho=\bigoplus_\ell p_\ell\sigma_\ell$ with $p_\ell>0$ and $\Tr\sigma_\ell=1$, omitting zero blocks.
Write $H(p)=-\sum_\ell p_\ell\log p_\ell$, $H_\infty(p)=-\log\max_\ell p_\ell$ and $w_\ell=p_\ell\|\sigma_\ell\|$.

\begin{proposition}[An exact test for simultaneous optimality]\label{prop:design}
Put $w_*=\max_\ell w_\ell$.
Then
\begin{align}
 S_1(\rho)-S_\infty(\rho)
 &=\sum_\ell p_\ell\big[S_1(\sigma_\ell)-S_\infty(\sigma_\ell)\big]
   +\sum_\ell p_\ell\log\frac{w_*}{w_\ell} \label{eq:exactgap}\\
 &\le H(p)-H_\infty(p)+\sum_\ell p_\ell S_1(\sigma_\ell).\label{eq:design}
\end{align}
For a sequence with $S_1(\rho)/V\to s$, all densities of orders $1\le a\le\infty$ equal $s$ if and only if both sums in Eq.~\eqref{eq:exactgap} are $o(V)$.
\end{proposition}
\begin{proof}
Each block contributes its own eigenvalues multiplied by $p_\ell$.
Thus $S_1(\rho)=H(p)+\sum p_\ell S_1(\sigma_\ell)$ and $S_\infty(\rho)=-\log w_*$.
Adding and subtracting $\sum p_\ell S_\infty(\sigma_\ell)$ gives the identity.
Both terms are nonnegative and $w_*\le\max p_\ell$ gives the bound.
The equivalence follows from $S_\infty\le S_a\le S_1$.
\end{proof}

The first sum averages the entropy gap within each block.
The second compares each block's largest eigenvalue with the largest in the whole matrix.
A rare block can determine $w_*$.
The simpler sufficient test in Eq.~\eqref{eq:design} uses only label probabilities and the average entropy within labels.
For instance, $\max p_\ell\le e^{-Vs+o(V)}$ and $S_1(\rho)\le Vs+o(V)$ suffice, since
\[
       Vs-o(V)\le -\log\max p_\ell\le S_\infty(\rho)\le S_a(\rho)\le S_1(\rho).
\]
These tests concern the spectrum.
In particular, they do not imply purity of a state on the full lattice.

\subsection{Eigenvalues visible at an exponential scale}\label{sec:tiny}
Suppose $s_1=s$.
What condition gives $s_a=s$ also for every $0<a<1$?
For a block of volume $V$ let $N_V(t)$ count, with multiplicity, the eigenvalues of its density matrix $\rho$ that are at least $e^{-Vt}$.
Then
\[
 \bigl(s_a=s\text{ for every }0<a<1\bigr)
 \quad\Longleftrightarrow\quad
 \limsup_{V\to\infty}V^{-1}\log N_V(t)\le s
 \text{ for every fixed }t>s .
\]
For $t>s$ the largest eigenvalue exceeds the threshold eventually.
Each counted eigenvalue contributes at least $e^{-aVt}$ to $\Tr\rho^a$.
Under equality the upper limit is at most $at+(1-a)s$.
Send $a$ down to zero after taking the volume limit.
Conversely fix $0<a<1$ and choose $t>\max\{s,(\log d)/a\}$.
Concavity bounds the contribution from the counted eigenvalues, and there are at most $d^V$ remaining ones, so
\[
       \Tr\rho^a\le N_V(t)^{1-a}+e^{V(\log d-at)} .
\]
This gives the upper bound on the density, and $S_a\ge S_1$ gives the lower bound.
Thus full rank is compatible with equality at every positive order.
The hopping chain in \sect{sec:ordered} realizes this possibility.

\subsection{The profile and the probability retained by a subspace}\label{sec:probprojection}
We prove necessity in \thmref{thm:range} and identify the function that determines the placement probabilities.
For a block of volume $V$ with Schatten norms $\|\rho\|_a$, set
\[
 F_V(t)=-V^{-1}\log\|\rho\|_a=tS_a(\rho)/V,\qquad t=1-1/a\in[0,1].
\]
Monotonicity of norms makes $F_V$ nondecreasing.
Hölder interpolation between any two orders gives $\|\rho\|_a\le\|\rho\|_b^\theta\|\rho\|_c^{1-\theta}$ when $1/a=\theta/b+(1-\theta)/c$ and $0\le\theta\le1$.
Thus $F_V$ is concave and $F_V(t)\le tS_1(\rho)/V$ by entropy monotonicity.
These inequalities pass to the limit.
Tiling a large cube with translates of any fixed cube $B$ gives $s\le S_1(\rho_B)/|B|\le\log d$ by subadditivity.
Equality at $\log d$ would force every cube to be maximally mixed, hence the state would be the mixed tracial product.

\topic{Supporting lines.}
Every secant slope of an admissible $F$ lies in $[0,s]$ by concavity and the bound at zero.
A supporting line from above therefore exists at every $t$, including both endpoints, with slope $r\in[0,s]$.
Its intercept is $C(r)$ from the \sharpcor.
In particular
\begin{equation}\label{eq:supporting}
 F(t)=\min_{0\le r\le s}\{tr+C(r)\},\qquad 0\le C(r)\le s-r,\qquad C(s)=0 .
\end{equation}
As a maximum of affine functions of slopes in $[-1,0]$, $C$ is $1$-Lipschitz.
The slope $F'_+(0)$ can be strictly smaller than $s$.
For instance $F(t)=0$ at $s>0$ satisfies every condition.

\topic{Prescribing only some orders.}
For $0\le s<\log d$, prescribe any subset of the points $(t,t s_a)$ with $1<a\le\infty$ and adjoin $(0,0)$.
Realizability is equivalent to all secant slopes lying in $[0,s]$ and consecutive slopes on every increasing triple being nonincreasing.
Indeed the slope bound extends the data continuously to the closure of their domain.
Interpolate across each gap by a line and continue constantly after the last point.
To see concavity, interpolate on nested finite subsets of the closed domain containing its endpoints with dense union, again using a constant tail.
These polygons are concave and $s$-Lipschitz.
They converge on the closed domain by density and inside each gap by convergence at its endpoints.
The limit satisfies \thmref{thm:range}.

\topic{Projection bounds.}
Let $p_k$ be the greatest mass retained at rank at most $k$ and $M_V(R)=p_{\lfloor e^{VR}\rfloor}$ for $R\ge0$.

\begin{lemma}[Projection and approximation]\label{lem:optimal}
List the eigenvalues $\lambda_j$ of $\rho$ in decreasing order, padding by zeros.
For every integer $k\ge1$,
\[
 p_k=\sum_{j=1}^k\lambda_j,\qquad
 \min_{\operatorname{rank}\sigma\le k}\tfrac12\|\rho-\sigma\|_1=1-p_k ,
\]
where $\sigma$ ranges over density matrices.
If $S_1(\rho)/V\to s$, then
\[
 \limsup_{V\to\infty}-V^{-1}\log M_V(R)\le\max\{s-R,0\}.
\]
For $s_\infty=s$ the limit exists and equals this bound.
If the entire profile exists, then
\[
 \liminf_{V\to\infty}-V^{-1}\log M_V(R)\ge C(R)\qquad(0\le R\le\log d).
\]
\end{lemma}

\begin{proof}
The diagonal entries of a projection lie in $[0,1]$ and sum to its rank, so the first $k$ eigenvectors maximize the retained mass.
Measuring the support of $\sigma$ gives the trace distance lower bound.
The normalized restriction to the leading eigenspace of dimension $k$ attains it, with the full state used if its rank is smaller.

Fix $\epsilon>0$ and sample an eigenvalue $\lambda$ with its own probability.
Markov's inequality for $-\log\lambda$ gives mass at least $\epsilon/[2(s+\epsilon)]$ on at most $e^{V(s+\epsilon)}$ eigenvalues for all large $V$.
The leading $k$ capture at least $\min(1,ke^{-V(s+\epsilon)})$ times this mass.
Letting $\epsilon$ decrease to zero proves the bound, including $R=s$.
For equality use $p_k\le\min(1,k\|\rho\|)$.
For each $0\le t\le1$, Hölder's inequality gives $p_k\le k^t\|\rho\|_a$ at $1/a=1-t$.
Taking the lower limit at fixed $t$ gives $F(t)-tR$, and maximizing gives $C(R)$.
\end{proof}

\topic{Above the entropy density.}
Suppose $s_a=s$ for all $0<a\le1$.
For every $R>s$ and $A>0$, the loss $1-M_V(R)$ is at most $e^{-AV}$ for all sufficiently large $V$.
Indeed take $b>A+\log d$.
By \sect{sec:tiny} a subspace of dimension at most $\lfloor e^{VR}\rfloor$ eventually contains all eigenvectors with eigenvalues at least $e^{-Vb}$.
The rest have total weight at most $d^Ve^{-Vb}$.
If $R<s_0=\lim V^{-1}\log\operatorname{rank}\rho$ the loss is nevertheless strictly positive for large $V$.
These density bounds alone do not give the probability at $R=s$.
Proposition~\ref{prop:critical} treats that threshold in the hopping chain.

\section{Design of the phase construction}\label{sec:results}
The first construction gives qubit densities approaching $\log 2$ and permits interactions between chains.
For periodic vectors $\psi_N$ on $N$ sites, \newterm{exact closure} means that one system with a solution rule independent of size and observable determines
\[
 z=\lim_{N\to\infty}N^{-1}\log\langle\psi_N,\psi_N\rangle,\qquad
 \omega(O)=\lim_{N\to\infty}\frac{\langle\psi_N,O\psi_N\rangle}{\langle\psi_N,\psi_N\rangle}
\]
for every fixed local $O$.
We take these limits before increasing the block size.
The solution may involve convergent series or integrals.

\begin{mainresult}[Optimal qubit chains from polynomial labels]\label{thm:headline}
For integers $n\ge4$ with $n\equiv0$ or $4\pmod6$, let $\beta_n$ be the largest real root of
\[
  p_n(x)=1-\sum_{j=1}^{n-1}x^j+x^n,\qquad s(n)=\log\beta_n .
\]
For each such $n$ and every integer $D\ge1$, a pure translation-invariant state on $\Z^D$ with one qubit per site admits exact closure with $z=0$ and satisfies
\[
 \lim_{m\to\infty}\frac{S_a(\rho_{B_m})}{V}=s(n)
 \quad(0<a\le\infty),\qquad 0<s(n)<\log 2,\qquad \lim_{n\to\infty}s(n)=\log 2 .
\]
These states attain the optimal exponent in Lemma~\ref{lem:optimal} at $s=s(n)$.
\end{mainresult}

In $D>1$ independent lines give all positive orders, while the coupled construction preserves $1\le a\le\infty$ (\sect{sec:space}).
We first build a chain of qutrits (three-level spins) at $n=4$ with $\beta=\beta_4$.
Two binary codes then preserve length (\sect{sec:tiles}) or impose half filling (\sect{sec:half}).

Purity on the full algebra excludes even decompositions that break translation symmetry.
The labels must carry extensive entropy while concealing every fixed central word from an observer who also sees the exterior.

\topic{Which words can interfere?}
Set $p=p_4$ and let $\lambda$ be its root in the upper half-plane.
For an interval $I$ assign to each spin word $u\in\{0,1,2\}^I$ the label
\[
    L_I(u)=\left(\sum_{j\in I}u_j\lambda^j,\ \sum_{j\in I}u_j\right).
\]
We seek $\rho_I(u,v)=0$ for $L_I(u)\ne L_I(v)$ and $\max_z\Pr(L_I=z)\le C\beta^{-|I|}$.
Purity also requires excluding coherences that might cancel in a mixture.

\topic{How to distribute the labels.}
The real number $r=\beta^{-1}$ and $\lambda$ have the same minimal polynomial.
Equality of two weighted sums at $\lambda$ therefore implies equality at $r$.
We choose correlated digits $d_j\in\{0,1\}$ whose words on any fixed interval $I$ have distinct sums at $r$ and probabilities bounded by a constant times $r^{|I|}$.
The identity
\[
            1=r+r^2+r^5+r^8+\cdots
\]
gives the probabilities for successive independent choices of the words $0,10,11000,11001000,\ldots$.
Each word ends at a renewal, where the next length is chosen independently.
\sect{sec:source} gives the stationary version of this process and the corresponding law on a ring.

\topic{How to retain coherence.}
To allow different words with one label, set $q_j=d_j+b_j$ with independent Bernoulli bits of parameter $\theta\in(0,1)$ independent of the digits.
Given the bits, the label still fixes the digits.
For instance, the coefficient differences of $100020$ and $020001$ in increasing powers give
\[
          1-2x+2x^4-x^5=(1-x)p(x),
\]
which vanishes at both $\lambda$ and $1$.
We can also change distant bits at fixed digits.

\topic{From probabilities to one vector.}
Sum hidden probabilities first to get the observed ring law $\nu_N$ and line law $\nu$.
The triple phase $\Phi_N$ gives a single normalized vector and, on tracing out the common exterior $t$,
\[
 \psi_N(q)=\sqrt{\nu_N(q)}e^{i\Phi_N(q)},\qquad
 \rho_{N,I}(u,v)=\sum_t\psi_N(ut)\overline{\psi_N(vt)}.
\]
At fixed $I$ unequal-label entries vanish as $N\to\infty$.
For equal labels the relative phase converges in mean square as the diameter cutoff grows (\thmref{thm:local}).

\topic{What the equations determine.}
Given the exterior spin measurement $t$, Eq.~\eqref{eq:condition} gives the conditional matrix $K_I(t)$.
For $O$ supported on $I$,
\[
  z=0,\qquad \omega(O)=\int\Tr[K_I(t)O]\,d\nu_{I^c}(t),
\]
where $\nu_{I^c}$ is the exterior marginal.
The precision cost of this integral can vary.

\topic{Spectrum and purity.}
Averaging rank-one conditional blocks can increase rank.
We control this entropy cost by the classical information across the two ends (\sect{sec:spectral}).
The same phase estimate that separates labels excludes hidden coherences in a mixture (\sect{sec:criterion}).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 design/.style={draw=black,line width=.65pt,align=center,font=\normalsize,
 inner xsep=0pt,inner ysep=4pt,outer sep=0pt,minimum height=1.78cm,text width=7.45cm},
 span/.style={design,text width=15.65cm},
 flow/.style={-{Stealth[length=2.25mm,width=1.8mm]},line width=.8pt,shorten <=.4pt,shorten >=.5pt}]
\node[design] (law) at (-4.10,0) {Correlated digits $d_j$ and bits $b_j$\\determine the probability $\nu_N(q)$\\of each word $q$.};
\node[design] (wave) at (4.10,0) {The phase couples triples of sites.\\[2pt]$\displaystyle\psi_N(q)=\sqrt{\nu_N(q)}\,e^{i\Phi_N(q)}$};
\draw[flow] (law.east)--(wave.west);
\node[span] (label) at (0,-2.37) {Group the words on $I$ by their two sums $L_I$.\\Averaging over the exterior removes entries between different groups.\\At fixed exterior, each occupied group contributes one rank-one block.};
\draw[flow] (law.south)--(law.south |- label.north);
\draw[flow] (wave.south)--(wave.south |- label.north);
\node[design] (mass) at (-4.10,-4.74) {The largest eigenvalue is at most\\the largest group probability,\\bounded by $C\beta^{-m}$ on $m$ sites.};
\node[design] (record) at (4.10,-4.74) {The group and exterior lose local\\information, and the phase excludes\\a hidden mixture.};
\draw[flow] (mass.north |- label.south)--(mass.north);
\draw[flow] (record.north |- label.south)--(record.north);
\node[design] (rates) at (-4.10,-7.11) {The group count and boundary\\information give the upper bound.\\$S_a(\rho_m)/m\to\log\beta$ for $a\ge1$.};
\node[design] (pure) at (4.10,-7.11) {The infinite chain is pure.\\The entropy of each interval\\measures its entanglement.};
\draw[flow] (mass.south)--(rates.north);
\draw[flow] (record.south)--(pure.north);
\node[span] (extensions) at (0,-9.48) {For qubits we encode the full path with a new law for the auxiliary bits.\\Local encoding and decoding at equal length change entropy only at the boundary.\\Coupling lines before encoding gives the same rates in every fixed dimension.};
\draw[flow] (rates.south)--(rates.south |- extensions.north);
\draw[flow] (pure.south)--(pure.south |- extensions.north);
\end{tikzpicture}
\caption{The spin probabilities and phase enter both the spectral and purity tests.
For degree $n$ the same construction uses $\beta_n$ in place of $\beta$ and allows up to $n+1$ ones in each auxiliary word (\sect{sec:near}).}
\label{fig:design}
\end{figure}

\section{Construction of the qutrit chain}\label{sec:three}
The positive root controls word probabilities and a complex root determines interference.

\subsection{The four-state digit process}\label{sec:source}
We construct the digit law for $q_j=d_j+b_j\in\{0,1,2\}$, keeping the bits independent.

\topic{One polynomial, two roles.}
Divide $p(x)$ by $x^2$ and set $y=x+x^{-1}$.
The equation becomes $y^2-y-3=0$.
The larger root gives $\beta$ and $r=\beta^{-1}$, while the smaller gives $\lambda$ and its conjugate, with $|\lambda|=1$ and $\operatorname{Im}\lambda>0$.
The polynomial is irreducible since $y^2-4$ at the larger root has a negative conjugate and cannot be a square in the real quadratic field.
Thus two finite integer polynomials agree at $\lambda$ exactly when they agree at $r$.
This also holds for Laurent polynomials after shifting the indices.

\topic{The choice of the digit process.}
The conjugates of $\beta$ are its reciprocal and a pair on the unit circle, so $\beta$ is a quartic Salem number.
Cheng, Fang, Ma and Zhang~\cite[Theorem~1.1]{cheng} proved that the series of reciprocal powers of such a number with independent fair signs has a law of Hausdorff dimension strictly below one.
Our construction uses correlated digits and allows an explicit bound on every label probability.
The same polynomial controls both the probability estimate in \sect{sec:spectral} and the admissible coherences in \sect{sec:local}.

\topic{Correlated digits.}
Start with remainder $t_0=1$ and let $a_k=\lfloor\beta t_{k-1}\rfloor$, $t_k=\beta t_{k-1}-a_k$ for $k\ge1$.
Substitution in $p$ gives $a_1a_2\ldots=1(100)^\infty$ and $t_4=t_1$.
The expansion $1=\sum_{k\ge1}a_k r^k$ makes $w_k=a_k r^k$ a probability distribution.
Choose lengths $k$ independently with probabilities $w_k$.
For each length emit the digits $a_1\cdots a_{k-1}0$ and mark the final zero as a reset.
The first place where this word falls below the expansion of one is its last digit.
Choosing an index with $a_k=1$ allows precisely this change to zero.
The age counts the digits since the last reset.
In this example $(1-r)(1-r^3)=r^2$, so $1=r+r^2+r^5+r^8+\cdots$.
The first four choices of words are therefore $0$, $10$, $11000$ and $11001000$, with respective probabilities $r$, $r^2$, $r^5$ and $r^8$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,age/.style={circle,draw=black,very thick,fill=white,minimum size=8mm,font=\rmfamily\bfseries},tag/.style={font=\small,fill=white,inner sep=1.8pt}]
\node[age] (a0) at (0,0) {0};
\node[age] (a1) at (3.3,0) {1};
\node[age] (a2) at (6.6,0) {2};
\node[age] (a3) at (9.9,0) {3};
\draw[pathline] (a0) -- node[tag]{digit 1} (a1);
\draw[pathline] (a1) -- node[tag]{digit 1} (a2);
\draw[pathline] (a2) -- node[tag]{digit 0} (a3);
\draw[pathline] (a3.north) to[out=145,in=35] node[tag,above]{digit 0} (a1.north);
\draw[pathline,dashed] (a1.south) to[out=215,in=325] node[tag,below]{0, reset} (a0.south);
\draw[pathline,dashed] (a0.north west) to[out=135,in=225,looseness=5] node[tag,left]{0, reset} (a0.south west);
\end{tikzpicture}
\caption{Ages before the next digit, with repeated remainders identified.
An arrow gives the digit emitted at this step.
Three observed zeros force age zero at the end.}\label{fig:ages}
\end{figure}

\topic{Probabilities on the line.}
At age $k$, a reset has probability $\frac{a_{k+1}r}{t_k}$ and continuation has probability $\frac{r t_{k+1}}{t_k}$.
These follow by dividing by the survival probability $r^kt_k$.
Figure~\ref{fig:ages} identifies age four with age one.
Start the four-state chain in its stationary distribution.

\topic{Probabilities on a ring.}
Sum over cyclic segmentations with at least one reset, counting each marked configuration once.
Give each segmentation weight $\prod w_k=r^N$ and each bit string $b$ probability $\theta^{\sum_j b_j}(1-\theta)^{N-\sum_j b_j}$.
Normalize and sum the probabilities of all hidden configurations yielding the same $q$ to obtain $\nu_N(q)$.
The stationary line law $\nu$ is the local limit (\appref{app:limits}).

\subsection{Wave function and local expectations}\label{sec:local}
The phase creates a selection rule for the entries of the density matrix.
The same parameters determine diagonal probabilities and the expectations of spin flips.
A triple with one changed spin and two exterior spins leaves a product of the two exterior variables in the relative phase.
Resampling two distant windows isolates precisely the products joining those windows (\appref{app:phase}).

\topic{The amplitude.}
Write $X_j=q_j-\E_\nu q_0$ and $c_{ij}=\operatorname{Re}(\lambda^{i-j})$.
For each unordered triple choose integer representatives within an arc of diameter less than $N/4$ if one exists.
Let $R=1+\max(i,j,k)-\min(i,j,k)$ on this arc.
Count the triple once if $R<N/4$ and omit it otherwise.
For real strength $g\ne0$ and exponent $1/2<\alpha\le1$, set $J_R=gR^{-\alpha}$.
The normalized state has amplitudes
\begin{equation}\label{eq:amp}
 \psi_N(q)=\sqrt{\nu_N(q)}\exp\!\left[
 i\sum_{\{i,j,k\}} J_R(c_{ij}+c_{ik}+c_{jk})X_iX_jX_k
 \right].
\end{equation}
Write $\Phi_N$ for the real sum in the exponent.
The factor $e^{i\Phi_N}$ has modulus one, so the measurement law is still $\nu_N$.

\topic{Two sums for a word.}
For a word $u$ in an interval $I$ define its label
\[
           L_I(u)=\left(\sum_{j\in I}u_j\lambda^j,\ \sum_{j\in I}u_j\right).
\]
Let $t$ be the configuration outside $I$ and $\pi_I(u\mid t)$ the conditional probability of $u$ under $\nu$.
For equal labels define $D_I(u,v;t)$ as the mean-square limit of the phase for $ut$ minus the phase for $vt$ with a common cutoff $R\le M$ on the line.
Terms wholly outside $I$ cancel before taking the limit.

\begin{theorem}[Local equations]\label{thm:local}
Fix real $g\ne0$, $1/2<\alpha\le1$ and $0<\theta<1$ in Eq.~\eqref{eq:amp}.
The local limit exists and is invariant under one-site translations.
The matrix conditional on measuring the exterior in the spin basis has entries
\begin{equation}\label{eq:condition}
 (K_I(t))_{uv}=
 \begin{cases}
 \sqrt{\pi_I(u\mid t)\pi_I(v\mid t)}\,e^{iD_I(u,v;t)}, & L_I(u)=L_I(v),\\
 0, & L_I(u)\ne L_I(v).
 \end{cases}
\end{equation}
With $\nu_{I^c}$ the marginal law of the exterior,
\[
 \rho_I=\int K_I(t)\,d\nu_{I^c}(t),\qquad
 \omega(O)=\int\Tr[K_I(t)O]\,d\nu_{I^c}(t).
\]
\end{theorem}

A common cutoff makes phase differences additive within each label.
Choose a reference word $u_0$ of positive conditional probability in that label.
Writing $v_u=\sqrt{\pi_I(u\mid t)}\,e^{iD_I(u,u_0;t)}$ gives $K_I(t)_{uw}=v_u\overline{v_w}$ on its block.
Thus the block has rank one regardless of how many words it contains.
The phase need not converge on an individual infinite configuration.
For equal labels, the cancellation in \appref{app:limits} gives convergence of the relative phase in mean square after truncation.
For unequal labels, \appref{app:phase} proves weak convergence of its exponential to zero.
These arguments also allow any fixed diagonal observation in the exterior, as required for the conditional formula.

\topic{Computing the conditional probabilities.}
Form a four-by-four matrix $T_q$ for each $q$ by retaining edges of Figure~\ref{fig:ages} with digit $d$ such that $q-d\in\{0,1\}$ and multiplying each such probability by $\theta$ if $q-d=1$ or by $1-\theta$ if $q-d=0$.
Write $T_u=T_{u_1}\cdots T_{u_m}$ and let $\sigma$ be the stationary row of $\sum_q T_q$.
Then $\nu(u)=\sigma T_u\one$, with $\one$ the column of ones.
Extend $I$ on each side to the first observed run of three zeros, giving flanking words $l,r'$ that include those runs.
Since each run fixes the age at its end, $\pi_I(u\mid t)=\nu(lur')/\sum_v\nu(lvr')$ almost surely.

\begin{mainresult}[Exact closure and a volume law on the qutrit chain]\label{thm:main}
Let $\beta$ be the largest real root of $p(x)=x^4-x^3-x^2-x+1$.
Fix a real phase strength $g\ne0$, a decay exponent $1/2<\alpha\le1$ and a bit probability $0<\theta<1$.
The normalized states in Eq.~\eqref{eq:amp} on rings of $N$ qutrits converge on every fixed finite region as $N\to\infty$.
Their limit $\omega$ is pure on the full spin algebra over $\Z$ and invariant under translation by one site.
The family admits exact closure with $z=0$.
The equations in \thmref{thm:local} determine $\omega(O)$ for every fixed local operator $O$.
For a constant $C$ independent of $m$,
\[
 \|\rho_m\|\le C\beta^{-m},\qquad
 \lim_{m\to\infty} S_a(\rho_m)/m=\log\beta>0
 \quad(0<a\le\infty).
\]
\end{mainresult}

The local equations are proved in Appendices~\ref{app:limits} and~\ref{app:phase}.
We next give the two arguments needed to pass from them to \thmref{thm:main}.

\section{Purity and the interval spectrum}\label{sec:purity}
The distribution of the labels must have extensive entropy and reveal asymptotically no information about any fixed word.
We state a general purity criterion and then identify the two spectral bounds that give the common Rényi density.

A state is a compatible family of positive matrices of trace one on all finite sets, with compatibility under partial traces.
Equivalently it is a state on the norm closure of the union of the finite matrix algebras, embedded by tensoring identities.
Every decomposition must hold on that entire algebra.

\subsection{A criterion for conditional matrices of rank one within labels}\label{sec:criterion}
Two pure states can assign the same probabilities to spin measurements in one basis.
For example, decomposing $\one_2/2$ in the basis $\ket{\pm}=(\ket0\pm\ket1)/\sqrt2$ gives components with the same diagonal and opposite off-diagonal entries.
In the infinite chain a decomposition must work on every interval at once.
A proposed off-diagonal entry must therefore agree with every extension of the interval.
This requirement gives the second test below.

\topic{Setting.}
Consider any state on a countable spin lattice with finite site dimensions and diagonal law $\nu$.
Assume that for every finite region $I$ the conditional matrix $K_I(t)$ splits into rank-one blocks on the occupied labels.
One can also work just with intervals on a chain.
Write $K_I=V_IV_I^*$, with one column of $V_I$ per label.
The nonzero entry in row $u$ belongs to column $L_I(u)$ and equals $\sqrt{\pi_I(u\mid t)}\,\xi_I(u,t)$ with $|\xi_I(u,t)|=1$.
Omit rows of probability zero.
Choose the phase of one nonzero entry per column to be zero.

\topic{The matching assumption.}
For $J\supset I$, denote by $uw$ the combined word with $w$ on $J\setminus I$.
For each fixed $w$, extending $u$ to $uw$ must map its label injectively to a label on $J$.
For fixed $u,v$, the pairs
\[
                \big(L_J(uw),L_J(vw)\big)
\]
must form a partial matching as $w$ varies.
Each first label has only one partner and conversely.
For additive labels the difference of the two labels is fixed, which proves both properties.

\Needspace{10\baselineskip}
\begin{theorem}[Purity from paired labels]\label{thm:purity}
Under these assumptions the state is pure if and only if both tests below hold.
\begin{enumerate}[leftmargin=1.6em,label=\arabic*.]
\item Record test.
The record on $I$ consists of the exterior word and the label of the actual word on $I$.
Every event readable from every record up to null sets has probability zero or one.
\item Phase test.
Fix any $I,u,v$ with $L_I(u)\ne L_I(v)$.
Consider bounded complex functions $f$ of the exterior of $I$ that vanish unless both words have positive conditional probability.
For every $J\supset I$ and almost every exterior $t$ of $J$, require
\begin{equation}\label{eq:phase}
      \overline{\xi_J(uw,t)}\,\xi_J(vw,t)\,f(wt)
\end{equation}
to be constant over all $w$ with the same ordered pair of labels for which both extended words are allowed.
The only such $f$ must vanish almost surely.
\end{enumerate}
\end{theorem}

The proof in \appref{app:criterion} constructs a genuine mixture from any single failed test.
Neither test assumes a polynomial or independent hidden variables.

\subsection{Purity of the quartic construction}\label{sec:verification}
The entropy of the label of a long interval is proportional to its length.
Yet its label and full exterior reveal asymptotically no information about any fixed central word.
The distinction is between the entropy of the whole label and what can be inferred about a prescribed site.

The proof of the first test has two steps.
Independence of disjoint bit blocks bounds how much information a fixed block can leave in a record readable at every scale.
The polynomial relation then lets us change individual bits without changing that limiting information.
This removes a possible joint dependence on bits and digits (\appref{app:record}).

For the second test, suppose a component of a mixture has a nonzero entry between two labels.
The function of the exterior in Eq.~\eqref{eq:phase} would have to follow the change in their relative phase when we resample distant spins.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.96cm,y=.8cm]
\draw[black,line width=.8pt] (-.3,0)--(14.4,0);
\foreach \a/\b/\c/\s in {0/3.5/black/fixed neighborhood,6.4/8.6/black/first window,11/13.2/black/second window}{
\filldraw[fill=\c!10,draw=\c] (\a,-.22) rectangle (\b,.22);
\node[font=\small\rmfamily,text=\c] at ({(\a+\b)/2},.69) {\s};}
\node[font=\small] at (1.75,-.7) {$u$ or $v$};
\node[font=\small] at (7.5,-.7) {near $n$};
\node[font=\small] at (12.1,-.7) {near $2n$};
\end{tikzpicture}
\caption{Resample the hidden bits in two distant windows, where $n$ now measures distance.
The change from doing both detects the phase that a local function would miss.}\label{fig:windows}
\end{figure}

A measurable $f$ can be approximated in mean square by functions of finitely many coordinates.
Its response to resampling the distant bits in Figure~\ref{fig:windows} must therefore vanish.
The triple interaction forces a nonvanishing joint response (\appref{app:phase}).
These responses are incompatible, as shown in \appref{app:density}.
This proves purity without assuming translation invariance of the components.

\subsection{Rényi entropy of the qutrit chain}\label{sec:spectral}
A single label can contain many words.
The key estimate bounds their total probability, which controls the weight of every eigenvector even after averaging over the exterior.

\begin{theorem}[Interval spectrum]\label{thm:spectrum}
Let $M_{\rm av}=\sum_k k w_k$ be the mean segment length.
For the state in \thmref{thm:local},
\[
    \|\rho_m\|\le\frac{\beta^{-m}}{M_{\rm av}(1-r)},\qquad
    \lim_{m\to\infty}\frac{S_a(\rho_m)}m=\log\beta
       \quad(0<a\le\infty).
\]
\end{theorem}

Conditioning on the extra bits reduces a label to a digit word.
The path probabilities telescope, bounding the weight of every label by a constant times $\beta^{-m}$.
Since the phase separates the blocks, $\|\rho_m\|\le\max_\ell p_\ell\le C\beta^{-m}$, hence $S_\infty\ge m\log\beta-\log C$.
In the other direction, there are at most $C\beta^m(m+1)^3$ labels.
This count bounds the entropy after observing the exterior.
Averaging over the exterior can increase the entropy.
Let $I_m$ be the classical mutual information between the spin readings on $I$ and on its exterior.
For any stationary chain with von Neumann entropy density $s_\omega$, Lemma~\ref{lem:exterior} gives
\[
       m s_\omega\ \le\ I_m+\E S(K_I)\ \le\ S(\rho_m).
\]
Here $I_m$ is bounded by the entropy of the two boundary ages, and $\E S(K_I)$ is at most the logarithm of the label count.
\appref{app:spectrum} proves both bounds.
For $0<a<1$ the number of labels alone need not control the entropy of the averaged blocks.
We separate the dependence on interior and exterior spins in each relative phase.
At every fixed exponential threshold only $\exp[o(m)]$ eigenvalues per label can exceed it.
The counting criterion of \sect{sec:tiny} then completes \thmref{thm:main} (\sect{sec:series}).

\topic{Approximation at finite length.}
The norm bound gives $M_m(R)\le C\exp[-m(\log\beta-R)]$.
By Lemma~\ref{lem:optimal} the smallest trace distance at that rank is $1-M_m(R)$.
In particular a representation factoring through two indices of size $\chi$ across the ends has interval rank at most $\chi^2$.
At trace distance at most $\epsilon<1$ this requires
\[
            1-\epsilon\le C\chi^2\beta^{-m},
            \qquad \chi\ge\sqrt{(1-\epsilon)/C}\,\beta^{m/2}.
\]
This does not bound the cost of computing a fixed local expectation.

\subsection{Memory and interaction order at fixed probabilities}\label{sec:necessary}
Fix any degree $n$ in \thmref{thm:headline}.
Use the qutrit law with independent bits, before any binary coding.
After the first $n$ continuation digits $1^{n-2}00$ the graph returns to age one (\appref{app:degrees}).
Powers of a digit denote repetitions.

\begin{proposition}[Runs, memory and pair interactions]\label{prop:minimal}
The longest possible run of the spin $2$ has length $n-2$, so $222$ is forbidden for $n=4$ and allowed for $n=6$.
The smallest dimension of fixed matrices in an exact representation $P(u)=l T_{u_1}\cdots T_{u_m}r_0$ of the stationary spin probabilities is $n$, where $l,r_0$ are a row and a column.

Dropping the phase gives bounded interval entropy, uniformly on the rings.
For the same ring probabilities, replace the phase by any fixed translation-invariant pair phase
\[
               \sum_{1\le r<N/4} J_r\sum_{j\in\Z_N}X_j X_{j+r},
               \qquad \sum_{r\ge1}|J_r|^2<\infty .
\]
Every resulting local limit has zero von Neumann entropy density.
The triple interaction in Eq.~\eqref{eq:amp} gives positive density throughout the stated power range.
\end{proposition}

A change of one spin in a pair phase leaves a linear function of distant spins.
Its tail vanishes in mean square for square-summable coefficients.
A triple leaves a quadratic function.
Two distant windows then contribute a sum over pairs of sites, which can retain a nonvanishing variance at each of many scales.
This is where the third spin enters the cancellation argument.
The restriction on pair phases concerns this family of measured laws.
The nonnegative hopping construction in \sect{sec:ordered} has a different measurement law.

\topic{A bound for general phases at fixed probabilities.}
Across an interval of length $m$ and its complement, let $r_{N,m}$ be the least complex matrix rank among matrices agreeing with the phase factor on the support of the measured probabilities.
If $s_1=s>0$ in the local limit, then
\[
       \liminf_{m\to\infty}\frac1m\liminf_{N\to\infty}\log r_{N,m}\ \ge\ s .
\]
In particular the phase factor must have exponentially large rank across these cuts.
The rank bound leaves open how many parameters suffice to evaluate the phase.
\topic{Rank at fixed accuracy.}
Let $r_\epsilon(N,m)$ be the least rank of a complex multiplier that approximates the phase factor in root mean square under the fixed ring law, allowing its modulus to vary.
For the triple phase and every $0<\epsilon<1$,
\[
 \lim_{m\to\infty}\liminf_{N\to\infty}\frac{\log r_\epsilon(N,m)}m
 =\lim_{m\to\infty}\limsup_{N\to\infty}\frac{\log r_\epsilon(N,m)}m
 =\log\beta_n .
\]
Thus fixed error gives a sharp rate for the phase alone.
\appref{app:necessity} proves the claims of this subsection.

\section{Qubit chains and the one-bit supremum}\label{sec:lattice}
We construct a second process that admits a reversible binary code and has the same entropy densities as the qutrit chain.
Changing the degree of the polynomial then brings the common entropy density arbitrarily close to one bit per qubit.

\subsection{A binary code that preserves length}\label{sec:tiles}
Encode each tile of length $\ell$ by $\ell$ bits.
Record the digit path, the tiling and the auxiliary word separately.
The five coefficients of $p$ require at most five auxiliary ones per tile for the purity test.
The number of inputs then fits since
\[
          O(\beta^\ell)\sum_{j=0}^5\binom{\ell}{j}=o(2^\ell).
\]
Two consecutive lengths avoid a fixed alignment and leave both coding radii bounded.

\begin{mainresult}[Equal densities under a length-preserving code]\label{thm:tiles}
For $g,\alpha$ as in \thmref{thm:main}, the normalized binary ring vectors defined by the reversible code of \appref{app:tiles} converge locally to a pure state invariant under one-site translations.
They admit exact closure with $z=0$.
There is no prescribed filling.
For some constant $C$ independent of $m$,
\[
 \|\rho_m\|\le C\beta^{-m},\qquad
 \lim_{m\to\infty} S_a(\rho_m)/m=\log\beta\quad(0<a\le\infty).
\]
\end{mainresult}

The entropy cost of coding comes only from tiles crossing the ends of an interval.
We must verify both purity tests again because the bits in a tile are dependent.
\appref{app:tiles} proves these claims, including the choice of the code.

\subsection{Approaching one bit per qubit}\label{sec:near}

We can increase the common density without increasing the one-site dimension.
The range of the binary code is allowed to grow with the chosen density.
Take $n\ge4$ with $n\equiv0$ or $4\pmod 6$ and recall
\[
    p_n(x)=1-\sum_{j=1}^{n-1}x^j+x^n .
\]
For $n=4$, Theorems~\ref{thm:tiles} and~\ref{thm:robust} give $s(4)=\log\beta_4$ in every fixed dimension.
The same properties of the roots hold throughout this family.

\begin{lemma}\label{lem:roots}
The polynomial $p_n$ is irreducible over the rationals.
It has two positive reciprocal roots $\beta_n>1$ and $1/\beta_n$, and all other roots are simple and on the unit circle.
As $n$ increases through these degrees, $\beta_n\to2$ from below.
\end{lemma}

The root $\beta_n$ determines the digit process, and a nonreal root determines the label.
We first keep the three physical symbols $q_j=d_j+b_j$.

\begin{corollary}[Qutrit chains at every admissible degree]\label{cor:qdegrees}
For each $n$ in \thmref{thm:headline}, use the $n$ ages of \appref{app:degrees} and any root $\lambda$ of $p_n$ in the upper half-plane.
With the independent bits and phase parameters of \thmref{thm:main}, Eq.~\eqref{eq:amp} gives a pure translation-invariant local limit with exact closure and norm rate $z=0$.
For a constant $C_n$ independent of $m$,
\[
 \|\rho_m\|\le C_n\beta_n^{-m},\qquad
 \lim_{m\to\infty} S_a(\rho_m)/m=\log\beta_n
 \quad(0<a\le\infty).
\]
\end{corollary}

For qutrits $\log 2$ is this family's limit, below the site bound $\log 3$.
For qubits use \sect{sec:tiles} with at most $n+1$ ones per auxiliary word.
Since $\beta_n<2$ the binary code still fits.
See \appref{app:degrees} for the proof of \thmref{thm:headline}.

For each admissible $n$ and fixed $D\ge2$, both examples satisfy \thmref{thm:robust} and Corollaries~\ref{cor:input} and~\ref{cor:cubes} at $s=\log\beta_n$, with constants allowed to depend on $n,D,h$ and the line parameters.
As $s$ approaches one bit each fixed qubit cube approaches the maximally mixed product.

\section{The entropy gap for independent vacancies}\label{sec:prior}
We compare the spectra of vacancy and phase chains at equal von Neumann density and test their coherences on a few sites.

\topic{The existence question.}
Farkas and Zimborás~\cite[Section~III]{farkas} constructed pure translation-invariant chains with zero density and interval entropy eventually exceeding any prescribed nonnegative sublinear lower bound.
Ruizhi Liu and van Luijk~\cite[after Theorem~2.2]{duality} asked whether the density must always vanish.
The connection with the algebras of the two half-chains is developed in \sect{sec:duality}.

\topic{Vacancy chains and the range of densities.}
Huayu Liu~\cite[Theorem~1.1]{huayu} gave a counterexample in December 2026.
His Theorem~1.2 realizes every von Neumann density in $[0,\log d)$ for each site dimension $d\ge2$, even with maximally mixed marginals up to any prescribed finite length.
The theorem also gives clustering across a single gap and finite-range ground states.
In a separate construction Liu~\cite[Theorem~1.2]{liuunique} realizes each $0<s<\log d$ as the density of a unique ground state of a frustration-free chain.

For the basic chain Liu also gives the nearest-neighbor frustration-free exchange interaction~\cite[p.~8]{huayu}.
We use \emph{internal states} for the nonvacant basis labels, also called colors in the vacancy literature.

Li and Han~\cite[Eqs.~(1) and (10)]{lihan} give the same three-state interval matrices as Liu's Eq.~(1.2) at $q=2$.
Their periodic records exchange the entries of each pair in Liu's Eq.~(3.1), leaving the equality test unchanged.
Their finite-ring ground state~\cite[Eq.~(15)]{lihan} pairs opposite indices in particle order at fixed total number.
We retain this pairing and change the position amplitudes and Hamiltonian in \sect{sec:ordered}.
For the three-state chain, Li and Han~\cite[Section~7]{lihan} also give the sharp $N^{-1/4}$ rate at which the bias of a fixed local measurement in decompositions of the interval state vanishes as one adds $N$ sites on each side.
We obtained the quartic phase construction, the half-filled code and the mixed-state duality criterion of \sect{sec:duality} independently of the vacancy models.
Reading Li and Han prompted the spectral comparison.

\topic{Local expectations.}
In both approaches the interval matrices determine all local expectations.
In the three-state model let $C(u)$ be the string of internal states left after deleting vacancies from a word $u$.
For an observable $O$ on $m$ sites, Liu~\cite[Eq.~(1.2)]{huayu} with two internal states gives
\[
       \omega(O)=3^{-m}\!\!\sum_{u,v:\,C(u)=C(v)}\!\!\bra{v}O\ket{u}.
\]
The periodic model~\cite[Eq.~(3.1)]{huayu} records each internal state together with its position modulo the period and weights each word by the square root of its probability.
Our Eq.~\eqref{eq:condition} averages relative phases with a correlated exterior law.

In both vacancy models each distinct record fixes a rank-one block of the interval matrix.
In the phase construction two additive sums fix a rank-one block only after conditioning on the exterior.
A product basis is a choice of an orthonormal basis at each site.
Table~\ref{tab:comparison} matches the qubit densities and separately compares the uniform three-state vacancy model with our qutrit family.

\begin{table}[!ht]
\centering\small
\setlength{\belowcaptionskip}{9pt}
\caption{Chain constructions and entropy densities $s_a=\lim_m S_a(\rho_m)/m$.
For each degree $n$ we choose the vacancy probability and period to match $s_1=s=\log\beta_n$ for qubits.
The probability $p_k$ is the largest mass retained at rank $k=\lfloor e^{mR}\rfloor$.
The qutrit examples have different densities, and $g$ sets the phase strength.}
\label{tab:comparison}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{3.8cm}p{5.3cm}p{5.9cm}@{}}
\toprule
\textbf{Qubits} & Periodic records~\cite[Eq.~(3.1)]{huayu} & \thmref{thm:headline} \\
\midrule
Construction & Record the positions of occupied sites in order, modulo the period & Apply a three-spin phase to correlated digits plus sparse bits and encode at the same length \\
$s_1$ & $s$ & $s=\log\beta_n$ \\
$s_a$, $1<a<\infty$ & $s_a<s$ & $s_a=s$ \\
$s_\infty$ & $s_\infty<s$ & $s_\infty=s$ \\
As $n\to\infty$ & $s_1,s_a,s_\infty\to\log 2$ & $s_1=s_a=s_\infty\to\log 2$ \\
Decay exponent of $p_k$ & Strictly less than $s-R$ & $s-R$ for every $0\le R<s$ \\
\midrule
\textbf{Qutrits} & Two internal states~\cite[Eq.~(1.2)]{huayu} & Corollary~\ref{cor:qdegrees} \\
\midrule
Construction & Use independent uniform letters and delete vacancies & Add independent bits to correlated digits and apply a three-spin phase \\
Label of a word & Internal states in order & Weighted sum and ordinary sum \\
$s_1$ & $(2/3)\log 2$ & $\log\beta_n$ \\
$s_a$, $1<a<\infty$ & $\frac{a}{a-1}\log(3/(1+2^{1/a}))$ & $\log\beta_n$ \\
$s_\infty$ & $\log(3/2)$ & $\log\beta_n$ \\
Smallest support with no diagonal product basis & Two adjacent sites & Four sites $\{0,1,n,n+1\}$ for sufficiently small $|g|>0$ \\
Purity argument & Two records fail to commute under concatenation~\cite[Prop.~2.1]{huayu} & Loss of local information and a test for hidden coherences \\
\bottomrule
\end{tabular}
\end{table}

The strict inequalities in the qubit comparison follow at each fixed $n$ from Propositions~\ref{prop:empty} and~\ref{prop:strictmass}.
Both qubit families approach one bit for $1\le a\le\infty$ as $n$ grows.
For the vacancy model with occupation probability $u$ and period $p_0\ge2$, we prove in \appref{app:vacancy} that
\[
 s_\infty\ge -\log\max(u,1-u)-H(1/p_0),
\]
where $H$ denotes binary entropy.
As $s_1$ tends to $\log 2$, the occupation probability tends to $1/2$ and the period diverges.
Only the right column attains equality of the orders at each fixed positive density in the table.
The definition of $p_k$ is in \sect{sec:probprojection}.

\topic{A local distinction.}
In each vacancy model a one-site matrix element on a pair one period apart leaves a nonnormal matrix on the other site, ruling out any diagonal product basis (\appref{app:localtests}).
The phase chains require four sites at small nonzero coupling (Proposition~\ref{prop:few}).

\topic{Why the entropy rates differ.}
The $2^k$ lists of length $k$ each have mass $3^{-m}\binom{m}{k}$.
For $1<a<\infty$ set $x_k=3^{-m}\binom{m}{k}2^{k/a}$.
Then
\[
  (\Tr\rho_m^a)^{1/a}=\|x\|_a\le
  \|x\|_1=\left(\frac{1+2^{1/a}}3\right)^m
  \le(m+1)^{1-1/a}\|x\|_a.
\]
This gives Table~\ref{tab:comparison}.
The binomial count concentrates near $2m/3$, giving $s_1=(2/3)\log 2$.
A single list has greatest mass near $m/2$, giving $s_\infty=\log(3/2)$.

For period $p_0$ and vacancy probability $v_0=1-u$, group $p_0$ sites into one letter.
Record the ordered internal states and position residues.
The residues restart each period, giving independent lists empty with probability $v_0^{p_0}$.
See \appref{app:vacancy} for incomplete periods.

At matched $s>0$, Proposition~\ref{prop:strictmass} gives exponentially more retained mass for these models at every rank $\lfloor e^{mR}\rfloor$, $0\le R<s$.
It uses independence after grouping.
Proposition~\ref{prop:count} treats correlated letters.
For $p_0=2$ and $v_0=1/2$ the binary diagonal law is fair and independent, whereas \thmref{thm:binary} excludes $111$.

\subsection{An obstruction for independent letters with empty encodings}\label{sec:empty}

The number of nonempty outputs can force a gap even when the concatenated word hides this count.

Let $\pi$ be a probability law on a finite alphabet and assign a finite string to each letter.
Write $C(u)$ for the concatenated string of the word $u$, and let $b\in(0,1)$ be the probability that a letter produces a nonempty string.
Discard letters of probability zero.
For words of length $n$ with product law $\pi^n$, use the matrices of Huayu Liu~\cite[Eq.~(2.1)]{huayu},
\[
 D_n(u,v)=\sqrt{\pi^n(u)\pi^n(v)}\,\one_{\{C(u)=C(v)\}} .
\]
Liu~\cite[Proposition~2.1]{huayu} identifies the nonzero eigenvalues with the record probabilities.
For $0<b<1$ he proves purity exactly when two letter records fail to commute under concatenation.
Our estimates below require only the spectral formula.

Let $R_k$ be the law of the concatenation of $k$ independent strings drawn from the conditional law given a nonempty string.
Take $R_0$ to be the point mass at the empty string.
For a probability vector $P$ write $H_a(P)=S_a(\operatorname{diag}P)$.

\begin{proposition}\label{prop:empty}
For $1\le a\le\infty$ the limits $h_a=\lim_{k\to\infty}H_a(R_k)/k$ and $s_a=\lim_{n\to\infty}S_a(D_n)/n$ exist.
Writing $\tau_a=1-1/a$ with $\tau_\infty=1$, we have
\[
 s_1=b h_1,\qquad
 s_a=-\frac{1}{\tau_a}\log(1-b+b e^{-\tau_a h_a})
       \quad(1<a\le\infty).
\]
If $s_1>0$, then $s_a<s_1$ for every $a>1$, including infinity.
\end{proposition}

The proof in \appref{app:vacancy} conditions on the number of nonempty outputs.
Its fluctuations explain why a vacancy model can have the same von Neumann density as our chain but a larger leading eigenvalue on the exponential scale.

\topic{The gap holds for every rank budget below the density.}
The difference in the largest eigenvalue persists when exponentially many eigenvectors are retained.
The rate $R$ below is per input letter.
For $0<x,b<1$ let
\[
  D(x\Vert b)=x\log(x/b)+(1-x)\log((1-x)/(1-b))
\]
be the relative entropy of two Bernoulli laws and put $y_+=\max\{y,0\}$.

\begin{proposition}\label{prop:strictmass}
For $D_n$ in Proposition~\ref{prop:empty} with $s=b h_1>0$, let $M_n(R)$ be the sum of its largest $\lfloor e^{nR}\rfloor$ eigenvalues as in Lemma~\ref{lem:optimal}.
For each $0\le R<s$,
\[
 \lim_{n\to\infty}-n^{-1}\log M_n(R)
 \le \inf_{0<x<1}\{D(x\Vert b)+(x h_1-R)_+\}<s-R .
\]
\end{proposition}

For a periodic model, divide the exponent per group by the period and measure rank at the corresponding rate per group.
The comparison extends to independent stacks of these chains (\appref{app:vacancy}).

\subsection{Correlated outputs and random numbers of retained letters}\label{sec:randomcount}

A positive probability of a vacancy alone does not explain the gap.
We give a sufficient condition that allows both correlated vacancies and correlated retained letters.
Only the distribution of the number retained and the conditional entropy of the output enter the proof.

\begin{proposition}\label{prop:count}
For each $n$, let the nonzero spectrum of a density matrix $D_n$ be the positive masses of a discrete output $Y_n$.
Suppose $K_n\in\{0,\ldots,n\}$ satisfies $\E K_n/n\to b>0$ and the conditional law of $Y_n$ given $K_n=k$ is $R_k$, independent of $n$ whenever the event has positive probability.
Assume $H_1(R_k)<\infty$ and $H_1(R_k)/k\to h>0$.
For $t>0$ put
\[
 \Gamma(t)=\liminf_{n\to\infty}\frac1n
 \log \E\exp[-t(K_n-\E K_n)] .
\]
Then $S_1(D_n)/n\to b h$ and, for $1<a\le\infty$ and $\tau_a=1-1/a$,
\[
 \limsup_{n\to\infty}\frac{S_a(D_n)}n
 \le b h-\frac{\Gamma(\tau_a h)}{\tau_a}.
\]
\end{proposition}

A positive value of $\Gamma(\tau_a h)$ suffices for a strict gap at order $a$.
\appref{app:vacancy} gives the proof, an example with a Markov occupation law and a periodic example without a gap.

\subsection{Local changes of the spin variables}\label{sec:localchange}

The gap in Rényi densities persists under bounded-range unitary circuits of sublinear depth, even when gates cross the ends of the interval.
Here we require exact agreement of the resulting interval states.

\begin{lemma}[Local embeddings and circuit depth]\label{lem:localchange}
Let the input and output chains have site dimension $d$.
Suppose observables on $m$ output sites in an interval are represented by a unital $*$-homomorphism into the algebra of an input interval of $m+\ell_m$ sites.
Let $\sigma_m$ be the restriction of the input state to this representation and $\rho_{m+\ell_m}$ its matrix on the larger interval.
Then
\[
    |S_a(\sigma_m)-S_a(\rho_{m+\ell_m})|\le\ell_m\log d
    \qquad(0\le a\le\infty).
\]
For a translation-invariant input and $\ell_m=o(m)$ all existing densities are preserved.
For $T_m$ layers of nearest-neighbor unitary gates on the chain,
\[
      |S_a(\sigma_m)-S_a(\rho_m)|\le4T_m\log d
\]
on aligned intervals, in particular for log rank.
\end{lemma}

\topic{The same von Neumann density.}
For two equiprobable internal states given occupation, Proposition~\ref{prop:empty} gives
\[
 b=\frac{\log\beta}{\log2}\quad\Longrightarrow\quad
 s_\infty=-\log(1-b/2)<s_1=\log\beta .
\]
This matches \thmref{thm:main} at order one using only interval matrices.
The positive-density periodic models retain a gap under finite grouping.
At matching site dimensions a bounded-range unitary circuit converting either chain into the other needs at least linear depth (\appref{app:vacancy}).
At matched $s_1$ this order-infinity argument does not control fixed trace-norm error.

\subsection{Local measurements on the qutrit chain}
The qutrit chain agrees with its diagonal mixture on every triple of sites, but four sites suffice to distinguish them at small nonzero coupling.
We ask whether single-site basis changes can remove every off-diagonal entry.

Call a finite state \newterm{diagonal in a product basis} if separate orthonormal bases at its sites make its density matrix diagonal.
The bases may vary from site to site.

\begin{proposition}[The smallest support without a diagonal product basis]\label{prop:few}
For each $n$ in Corollary~\ref{cor:qdegrees}, every marginal on at most three sites is diagonal in the spin basis, at arbitrary separations.
For sufficiently small nonzero $|g|$ the marginal on $\{0,1,n,n+1\}$ is not diagonal in any product basis.
\end{proposition}

\appref{app:localtests} exhibits the observation and proves the lower bound on the support.

\topic{Consequences for local Hamiltonians.}
Dephasing the qutrit chain gives a consistent translation-invariant mixture $\omega_{\rm diag}$ of spin configurations with law $\nu$.
Both bit outcomes occur, so this mixture differs from the pure state $\omega$.
Proposition~\ref{prop:few} gives
\[
 \omega_{\rm diag}(A)=\omega(A)\qquad (|\operatorname{supp}A|\le3).
\]
Thus sums of translates of finitely many such terms, of any fixed diameter, cannot have $\omega$ as unique translation-invariant energy-density minimizer.
For his unique ground states, Liu~\cite[Theorem~1.3]{liuunique} rules out uniqueness for any bounded interaction order with summable term norms at each site.
Failure of product-basis diagonality on four sites alone does not prove entanglement there.

\section{Hopping ground states with ordered internal states}\label{sec:ordered}
In Huayu Liu's vacancy construction~\cite[Eqs.~(1.2) and (2.1)]{huayu}, deleting the vacancies leaves an ordered list of internal states.
We keep this rule and replace independent occupations by a filled band of free fermions.
At the same filling, site dimension and one-site state, this closes the Rényi gap for uniform internal states without changing the von Neumann density.

\topic{A common spectral calculation.}
Take a vacancy and $q\ge2$ internal states with probabilities $r_c>0$ summing to one conditional on occupation.
Set $\sigma_{\mathrm c}=\operatorname{diag}(r_1,\ldots,r_q)$.
In each word separate the occupation pattern from the ordered list of internal states.
Both interval matrices below then have the form
\begin{equation}\label{eq:sector}
 \rho_m=\bigoplus_{k=0}^m K_{m,k}\otimes \sigma_{\mathrm c}^{\otimes k},
 \qquad
 \Tr \rho_m^a=\sum_{k=0}^m \Tr(K_{m,k}^a)(\Tr \sigma_{\mathrm c}^a)^k\quad(0<a<\infty).
\end{equation}
Here $K_{m,k}$ is the unnormalized occupation matrix for $k$ particles on $m$ sites.
Its trace is the probability of that count.
The moment identity follows by taking powers of the direct sum.
The spectrum within each count matters as well as the count probabilities.

Only $K_{m,k}$ changes.
For independent occupations of probability $p\in(0,1)$, equal amplitudes at fixed count give one positive eigenvalue $\binom{m}{k}p^k(1-p)^{m-k}$.
For hopping we use the Slater determinant of consecutive Fourier modes.
For the particle count $N_m$, \sect{sec:hopproof} gives
\[
 \operatorname{Var}_{\rm independent}N_m=mp(1-p),\qquad
 \operatorname{Var}_{\rm hopping}N_m=O(\log(m+1)).
\]
The full spectrum below determines the Rényi densities.

\begin{theorem}[Ground states of hopping with ordered internal states]\label{thm:ordered}
For each $0<p<1$ and $\sigma_{\mathrm c}$ as above there is a pure translation-invariant spin chain with interval matrices \eqref{eq:sector} and one-site matrix $(1-p)\oplus p\sigma_{\mathrm c}$.
It is a local limit of nonnegative, translation-invariant ground vectors at fixed particle number on rings with filling tending to $p$.
For $t>0$ each nearest-neighbor bond contributes the term
\[
 -t\sum_{c=1}^q\big(\ket{0c}\bra{c0}+\ket{c0}\bra{0c}\big).
\]
Let $u_1,\ldots,u_m$ be the eigenvalues of the $m$-site restriction of the projection
\[
 P_{ii}=p,\qquad P_{ij}=\frac{\sin(\pi p(i-j))}{\pi(i-j)}\quad(i\ne j).
\]
The block eigenvalues, with multiplicities, are the products obtained by choosing one entry from each list
\[
       (1-u_i,u_i r_1,\ldots,u_i r_q),\qquad 1\le i\le m .
\]
Consequently $s_0=\log(q+1)$ and $s_a=p S_a(\sigma_{\mathrm c})$ for every fixed $0<a\le\infty$.
\end{theorem}

\topic{What changes at the same filling.}
With uniform internal states both chains have $s_1=p\log q$.
For $1<a\le\infty$ and $\tau_a=1-1/a$ their densities are
\[
 \begin{aligned}
 s_a^{\mathrm{independent}}&=-\tau_a^{-1}\log(1-p+p q^{-\tau_a})<p\log q,\\
 s_a^{\mathrm{hopping}}&=p\log q .
 \end{aligned}
\]
At $q=2$ and $p=2/3$, both single sites are maximally mixed.
The two min-entropy densities are $\log(3/2)$ and $(2/3)\log 2$, respectively.
Thus the same ordering rule admits both a strict gap and simultaneous optimality.
In the hopping chain all $(q+1)^m$ eigenvalues are positive.
Yet for any fixed $t>p\log q$, at most $\exp[mp\log q+o(m)]$ exceed $e^{-mt}$ by \sect{sec:tiny}.
The hopping example attains the subspace exponent $\max(s_1-R,0)$ by \sect{sec:probprojection}.

\begin{proposition}[At the critical rate]\label{prop:critical}
For the hopping chain of \thmref{thm:ordered} with uniform internal states, let $s=p\log q$ and $k=\lfloor e^{ms}\rfloor$.
For some $C>c>0$ and all sufficiently large $m$,
\[
                           m^{-C}\le p_k\le m^{-c}.
\]
\end{proposition}
Thus even at the entropy rate the optimal subspace retains a vanishing fraction, with zero exponential decay rate.
The proof in \sect{sec:critical} uses the direct chain before any further coding.

\topic{The fermionic boundary condition.}
For two uniform internal states, a change of the pair vectors gives singlet ground states of periodic spinful hopping with double occupation forbidden, at fixed particle number.
Their interval matrices away from the ordering cut have the same spin limit.
The proof in \appref{app:vacancy} keeps the fermionic sign at the closing bond.
Neither ground-state uniqueness nor a gap is assumed.
The claim concerns projected hopping and makes no assertion about selection at finite repulsion.

\topic{The same label bound in both constructions.}
In Eq.~\eqref{eq:sector} with uniform internal states the weight of a particular list of length $k$ is $\Pr(K_m=k)q^{-k}$, where $K_m$ is the interval occupation count.
The largest weight lies between $\E q^{-K_m}/(m+1)$ and $\E q^{-K_m}$.
For independent occupations the expectation is $(1-p+p/q)^m$.
For the determinant it is
\[
       \prod_{i=1}^m (1-u_i+u_i/q)
       =\exp[-mp\log q+O(\log(m+1))].
\]
Indeed $\log(1-u+u/q)+u\log q$ vanishes at both ends and has absolute value bounded by $C_q u(1-u)$.
Now use $\sum_i u_i=mp$ and $\sum_i u_i(1-u_i)=O(\log(m+1))$ from \sect{sec:hopproof}.
This is the counterpart of the bound $C\beta^{-m}$ in \sect{sec:spectral}.
Here the average entropy left inside the lists is at most the occupation entropy $\sum_i S_1(\operatorname{diag}(1-u_i,u_i))=o(m)$ by the same endpoint argument as in \sect{sec:hopproof}.
For the phase chain the exterior average can increase rank.
There the estimate on the classical information at the two ends supplies the entropy bound instead.

\topic{Total number and interval number.}
On a ring fix an even particle count $n$ with $n/N\to p$.
Pair opposite indices among the $n$ occupied sites in cyclic order.
For uniform internal states each pair is $q^{-1/2}\sum_c\ket{cc}$.
Uniform amplitudes on all $n$-subsets yield sampling without replacement, hence independent occupation of each fixed set of sites in the limit.
In the hopping ground vector the same pairing is weighted by
\[
        A_N(x)=N^{-n/2}\prod_{i<j}2\sin\frac{\pi(x_j-x_i)}{N},
        \qquad 0\le x_1<\dots<x_n<N.
\]
The probability of the occupied set $x$ is $|A_N(x)|^2$.
Both ring vectors are pure and have exactly $n$ particles.
The change in the interval spectrum comes from the spatial correlations of their positions.

\subsection{Changes of basis and exact circuit conversion}\label{sec:basis}
Equality at all positive orders can coexist with an extensive difference in log rank.
The following comparison uses the qutrits before coding.

\begin{proposition}[A rank obstruction at equal densities]\label{prop:convert}
For every degree $n$ in \thmref{thm:headline}, compare the qutrit chain of Corollary~\ref{cor:qdegrees} with the uniform hopping chain at $q=2$ and filling $p=\log\beta_n/\log 2$.
Both have density $\log\beta_n$ at every positive order.
Writing $L=n-1$, any nearest-neighbor unitary circuit converting either state exactly into the other on $m$ consecutive sites has depth
\[
       T_m\ge\frac{\lfloor m/L\rfloor}{4\log3}
                       \log\frac{3^L}{3^L-1}.
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:minimal} the word of $L$ twos is forbidden.
Positivity kills every row of zero diagonal weight, so disjoint length-$L$ tests give rank at most $3^m(1-3^{-L})^{\lfloor m/L\rfloor}$.
The hopping matrix has rank $3^m$ by \thmref{thm:ordered}.
Apply Lemma~\ref{lem:localchange} at order zero.
\end{proof}
For instance the length-$L$ test excludes $222$ at degree four and $22222$ at degree six.
Thus the obstruction to on-site basis changes holds at every fixed degree.
The coefficient depends on the degree and the rank test does not address a fixed nonzero error.

\topic{A rotation that does preserve the limiting state.}
For the finite pairs of \sect{sec:hopproof} write $a,b$ for the two internal basis states, let $X$ exchange them and apply $\exp(i\theta X/2)$ at every occupied site, fixing vacancies.
The pair vector becomes
\[
    \cos\theta\,\frac{\ket{aa}+\ket{bb}}{\sqrt2}
       +i\sin\theta\,\frac{\ket{ab}+\ket{ba}}{\sqrt2}.
\]
An interval of length at most half the total particle count contains at most one member of each pair.
Their reduced matrix stays maximally mixed, so the whole interval matrix is unchanged by the rotation, also between different placements of the same count.
This holds for uniform and determinant position amplitudes alike.
At $\theta=0$ the measured pair always agrees.
At $\theta=\pi/4$ its two readings are independent and the relative phase carries the correlation.
Thus the split between probability and phase depends on the basis even when the infinite state is fixed.

\section{Realizing a prescribed Rényi profile}\label{sec:placement}
Huayu Liu~\cite[Theorem~1.2]{huayu} realized every von Neumann density below $\log d$ on a chain.
To prescribe the entire profile, we distinguish the register chain from the rule that places its spins.
Two tile lengths suffice for a common density, and independent gaps let us tune a single order.
For the full curve we coordinate the gaps within each cycle.
We first work on the line and pass to cubes in \appref{app:placement}.

\subsection{Ordered placement}\label{sec:place}
A register is a finite-dimensional spin attached to a marked site.
A mark at a site specifies whether a register starts there and, if so, its type $j$.
Attach a separate spin chain to the successive starts of each type, in spatial order.
On finite rings fix all start counts and multiply the mark amplitude by the register amplitudes.
If $\kappa_{m,\mathbf k}$ is the unnormalized mark matrix for the vector of counts $\mathbf k$ and $\sigma_{j,k}$ the normalized $k$-register matrix of type $j$, reordering within the interval gives
\begin{equation}\label{eq:placing}
 \rho_m=\bigoplus_{\mathbf k}\kappa_{m,\mathbf k}\otimes\bigotimes_j\sigma_{j,k_j}.
\end{equation}
The empty register matrix is the scalar one.
Equation~\eqref{eq:placing} is the same count decomposition as Eq.~\eqref{eq:sector}, now with quantum chains in place of independent internal states.

For purity the crucial issue is a change in the number of registers.
An extra register at the left of a long common word displaces the whole intervening list.
Lemma~\ref{lem:place} reduces purity to detecting every such displacement.
A weighted sum detects it for the phase chain, and a hopping observable across a cut detects it for the determinant chain.
Both tests are proved in \appref{app:placement}.

\subsection{Two tile lengths for a common density}\label{sec:diagonal}
Fix $0<s<\log d$.
Choose two large consecutive tile lengths $K,K+1$.
A tile of length $\ell$ carries a register of entropy density $\ell s$ at every positive order, supplied by \thmref{thm:ordered}.
We use a separate register chain for each length.
We mix the tile lengths coherently, preserving invariance under translation by one site.
If $k_\ell$ starts of each length occur in an interval, then
\[
                \left|\sum_{\ell=K,K+1}\ell k_\ell-m\right|\le 2(K+1).
\]
Thus \emph{every} count vector contributes register entropy $ms+o(m)$ uniformly, including atypical counts.
The mark matrix has polynomial rank, so it contributes only $O(\log m)$ to the upper bound.
The code in \appref{app:placement} replaces each tile by a word of the same length on $d$ symbols.
Only a bounded strip at each end affects the entropy.
This realizes the upper profile $F(t)=st$ on a chain.
For this choice of registers the log rank density is
\[
       s_0=\max_{\ell=K,K+1}\frac{\log(q_\ell+1)}{\ell}>s ,
\]
where $q_\ell$ counts the internal states of a register.
Indeed each register block has full rank.
The polynomial mark rank and the length constraint give the upper bound.
An interval tiled using just the maximizing length occurs with positive probability up to a bounded end correction, giving the lower bound.
The code changes log rank by only a bounded amount.

\subsection{Independent gaps for one prescribed order}\label{sec:region}
Use one register type of common density $H$ at orders $b\ge1$.
Place successive registers at positive integer distances $L$ drawn independently with mean $\mu$.
We take the stationary law and coherent square-root amplitudes with a fixed total number of starts on each ring.
Write $C_m$ for the count in $m$ sites and $\tau_b=1-1/b$ for $1<b\le\infty$, with $1/\infty=0$.

\begin{proposition}[The effect of random spacings]\label{prop:spacing}
For the registers and spacings in \appref{app:placement},
\[
 s_1=H/\mu,\qquad
 S_b(\rho_m)=-\tau_b^{-1}\log \E e^{-\tau_b H C_m}+o(m).
\]
For bounded gaps, $s_b$ is the unique positive solution of $\E e^{\tau_b s_b L}=e^{\tau_b H}$.
For gaps of probability proportional to $\ell^{-5}$ at all sufficiently large lengths $\ell$, every $s_b$ with $b>1$ vanishes.
\end{proposition}

This gives a necessary and sufficient test for the single register type with renewal spacings.
Since $\E C_m=m/\mu$, equality at order $b>1$ holds precisely when
\[
                 \log\E e^{\tau_b H(\E C_m-C_m)}=o(m).
\]
In particular any nonconstant bounded gap with $H>0$ gives a strict loss by strict convexity.
For a prescribed $0<t<s$ we fix $\mu=H/s$ and tune the exponential moment at $\tau_a t$ by mixing two bounded gap laws of this mean.
For $t=0$ a polynomial tail suffices.
\appref{app:placement} gives the choices, proves purity and checks the alphabet size.
This proves the single-order range $0\le s_a\le s$.
Different orders in this example depend on the same gap law.

\subsection{Cycles for an entire profile}\label{sec:cycles}
To realize a given $(s,F)$ with $s>0$, we want an interval of rate $r$ to occur at exponential cost $C(r)$.
We first assign each tile an entropy budget, the common positive-order entropy density of its register chain per register.
The sum of the budgets in a complete cycle will be exactly $s$ times its length.

Choose an integer $k$ with $u=s+s/k<\log d$ and a sufficiently large integer $K$.
Mark each site by its tile type and offset.
One register sits at the start of every tile except a blank.
\[
\begin{array}{c|ccccc}
 \text{type}&H\ \text{(header)}&A\ \text{(ordinary)}&E\ \text{(blank)}&
 B\ \text{(extra)}&D_0\ \text{(singleton)}\\ \hline
 \text{length }\ell_i&K&K&K&K&K+1\\
 \text{budget }H_i&Ks&Ks&0&Ku&(K+1)s
\end{array}
\]
A cycle is $D_0$ with probability $1/2$.
Otherwise choose integers $n\ge1$, $0\le j\le n$ with conditional probabilities
\begin{equation}\label{eq:cyclelaw}
 r_{n,j}=s(1-j/n),\qquad
 w_{n,j}=Z^{-1}n^{-9}\exp[-KnC(r_{n,j})],
\end{equation}
where $Z$ normalizes the sum over the pairs.
The cycle and its first $n$ tiles after the header are
\begin{equation}\label{eq:cycleword}
 H\,W_{n,j}\,(BA^n)^{kj},\qquad
 W_{n,j}(i)=
 \begin{cases}
 E&\lfloor ij/n\rfloor-\lfloor(i-1)j/n\rfloor=1,\\
 A&\text{otherwise},
 \end{cases}
 \quad 1\le i\le n .
\end{equation}
The $j$ blanks cost $Ksj$.
Each of the $kj$ extra tiles restores $Ks/k$.
For example, at $k=1,n=4,j=2$ the word is $H\,AEAE\,(BAAAA)^2$.
The spacing of the extra tiles limits the excess entropy of an interval that misses the blanks.

On rings we fix the four register counts.
Each allowed mark word has amplitude proportional to the square root of the product of its cycle probabilities.
Multiply by the four register amplitudes in their respective orders and encode each tile on $d$-level sites.
In the stationary limit let $Y_m$ sum the budgets of starts in the interval.
The two estimates that determine the profile are
\begin{equation}\label{eq:cyclekey}
 \E Y_m=ms,\quad Y_m\le ms+O(\sqrt m),\qquad
 -\log\E e^{-tY_m}=mF(t)+O(\log(m+1))\quad(0\le t\le1).
\end{equation}
Only polynomially many nonzero mark eigenvalues occur.
Consequently the moment in Eq.~\eqref{eq:cyclekey} gives the Schatten norm in Eq.~\eqref{eq:placing} up to a subexponential factor.
\appref{app:placement} proves these assertions and purity, and uses a stretch of rate $R$ to attain the projection bound.

\topic{Two measured orders.}
For example, at $s_1=s$ the exact region is
\[
             s_2/2\le s_\infty\le s_2\le s,\qquad s_2\ge0 .
\]
Indeed the points $(0,0),(1/2,s_2/2),(1,s_\infty)$ must lie on an admissible curve.
The stated inequalities make their piecewise linear interpolant admissible.
For $F(t)=s\min(t,1/2)$ in \sect{sec:energyintro}, the maximum of $F(t)-tr$ occurs at $t=1/2$ for every $0\le r\le s$.
Hence
\[
  F(t)=s\min(t,1/2)\quad\Longrightarrow\quad
  C(r)=\tfrac12(s-r),\qquad w_{n,j}=Z^{-1}n^{-9}e^{-Ksj/2}.
\]
This one law gives $s_2=s$ and $s_\infty=s/2$.
Its decay exponent is half that for $F(t)=st$ at every $0\le R<s$.

\subsection{Maximally mixed short intervals}\label{sec:short}
How much can short intervals tell us about the spectrum of a long one?
Huayu Liu~\cite[Theorem~1.2]{huayu} prescribed the von Neumann density while making every interval up to a fixed length maximally mixed.
We use his circuit after interleaving copies of an arbitrary input chain (\appref{app:vacancy}).
This lets us preserve all its entropy densities at once.

\begin{theorem}[Preserving all existing entropy densities]\label{thm:short}
Fix a site dimension $d\ge2$ and an integer $L\ge1$.
Given a pure translation-invariant chain with interval matrices $\rho_m$, there is a pure translation-invariant chain of the same site dimension with interval matrices $\widetilde\rho_m$ such that
\[
 \widetilde\rho_m=d^{-m}\one\quad(1\le m\le L).
\]
For each $0\le a\le\infty$, the limits of $S_a(\rho_m)/m$ and $S_a(\widetilde\rho_m)/m$ exist together and agree whenever they exist.
\end{theorem}

\begin{corollary}\label{cor:short}
Fix $d\ge2$ and a finite length $L\ge1$.
Every admissible $(s,F)$ in \thmref{thm:range} occurs on a chain with $\rho_j=d^{-j}\one$ for $j\le L$.
The same state can satisfy the lower-order equalities and the projection formula in the \sharpcor.
\end{corollary}

These chains may depend on $L$.
A single state with these marginals for every $L$ would be the tracial product.
Thus two chains can agree on every measurement within a prescribed interval length and have distinct decay rates for the largest block eigenvalue.

\section{Coupled chains and distant measurements}\label{sec:space}
We first use absolutely summable couplings to recover the individual interaction strengths.
For \thmref{thm:profile} we couple centered differences instead.
Then square summability suffices for purity, and the information per site detected at a given scale is bounded below by a constant times the squared coupling.

\subsection{Coupled qutrit chains in higher dimensions}\label{sec:coupled}
We first couple qutrits at the same longitudinal coordinate on different lines.

Write $x=(j,u)$ with $j\in\Z$ and $u\in\Z^{D-1}$, and let $\mathcal R$ contain one representative of each pair $\{r,-r\}$ of nonzero transverse displacements.
For a real sequence $\kappa$ with $\sum_{r\in\mathcal R}|\kappa_r|<\infty$ define on a rectangular torus of periods $N_1,\ldots,N_D$
\begin{equation}\label{eq:coupled}
 \Psi_{\kappa}(q)=
 \prod_u\psi_{N_1}(q_{\cdot,u})
 \exp\!\left(i\sum_{j,u}\sum_{\substack{r\in\mathcal R\\ \|r\|_\infty<M}}
                  \kappa_r q_{j,u}q_{j,u+r}\right).
\end{equation}
The cutoff $M$ tends to infinity below one quarter of the shortest period.
All periods tend to infinity, with no aspect ratio restriction.

For each fixed $D\ge2$ and direction $k$ let $M_{k,-}$ and $M_{k,+}$ be the weakly closed algebras of the half-spaces $x_k<0$ and $x_k\ge0$ in the cyclic representation.
The prime denotes the commutant, the bounded operators commuting with the indicated algebra.
For the cyclic representation and weak closure see \sect{sec:cost}.
The cut assertion follows from the uncoupled case in \sect{sec:cuts} and the transformation in \appref{app:coupled}.

\begin{theorem}[Coupling across lines]\label{thm:coupled}
For each fixed $D\ge2$ the local limit $\omega_\kappa$ in Eq.~\eqref{eq:coupled} is pure, invariant under all translations and admits exact closure with $z=0$.
On cubes $B_m$ of side $m$ it satisfies
\[
 \lim_{m\to\infty}S_a(\rho_{B_m})/m^D=\log\beta
 \quad(1\le a\le\infty),\qquad M_{1,-}\subsetneq M_{1,+}'.
\]
For a fixed input line state and sufficiently small $\|\kappa\|_1$, the covariances of the local observables constructed in \appref{app:coupled} determine the whole sequence $\kappa$.
If in addition $\kappa_r\ne0$ at arbitrarily large distances on each transverse coordinate axis, no circuit of bounded depth and bounded gate diameter prepares this state from a product over parallel slabs of uniformly bounded width in any direction.
\end{theorem}

The transverse phase preserves spin probabilities and acts invertibly on the quasi-local algebra.
The line label bounds in \appref{app:coupled} give $\|\rho_{B_m}\|\le\exp[-s m^D+O(m^{D-1})]$ with $s=\log\beta$.
The von Neumann entropy correction can exceed boundary order.

\topic{A tensor network bound.}
Suppose $c m^{D-1}$ boundary indices of size $\chi_m$ span the interior vectors, giving rank at most $\chi_m^{c m^{D-1}}$.
At trace distance $\epsilon<1$ the support must retain mass at least $1-\epsilon$, so
\[
    c m^{D-1}\log\chi_m\ge s m^D-O(m^{D-1})+\log(1-\epsilon).
\]
Independent chains already give this bound.
To exclude preparation from independent slabs of arbitrary rank we now change the couplings.

\subsection{Information shared by distant regions}\label{sec:robust}
Prediction across a gap gives a lower bound on circuit depth.

\topic{What we measure.}
For classical outcomes $X,Y$, mutual information is $I(X:Y)=\mathsf H(Y)-\mathsf H(Y\mid X)$, the decrease in Shannon entropy on learning $X$.
On disjoint regions $U,W$ the quantum mutual information is
\[
 I_\rho(U:W)=S(\rho_U)+S(\rho_W)-S(\rho_{U\cup W}).
\]
It bounds the mutual information of separate measurements by data processing~\cite[Theorem~5.35]{watrous}.
Neither quantity by itself certifies entanglement between the regions.

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[thick] (0,0) rectangle (4.6,4.6);
\draw[<->] (0,4.85) -- node[above]{$m$} (4.6,4.85);
\foreach \x/\t in {0.34/U,2.94/W}{
\draw[thick] (\x,1.62) rectangle ++(1.32,1.32);
\node at (\x+.66,3.26) {$\t$};
\foreach \i in {0,1,2,3}{\foreach \j in {0,1,2,3}{
\fill (\x+.18+.32*\i,1.8+.32*\j) circle (1.25pt);
}}}
\draw[<->] (1.66,1.27) -- node[below] {gap} (2.94,1.27);
\draw[->,thick] (1.66,2.28) -- (2.94,2.28);
\node[anchor=west,align=left,text width=8.9cm] at (5.16,3.81) {A point represents a local measurement.\\A translation pairs the two grids.};
\node[anchor=west,align=left,text width=8.9cm] at (5.16,2.32) {One pair has a weak correlation.\\A statistic of all the pairs distinguishes the joint law from independent outcomes.};
\node[anchor=west,align=left,text width=8.9cm] at (5.16,.79) {In this square the grids share at least $c_\gamma m^2/(\log m)^\gamma$ of mutual information for every $\gamma>1$.};
\end{tikzpicture}
\caption{Both grid widths and their separation grow proportionally to the side length $m$.}
\label{fig:grids}
\end{figure}

For a unit vector $v$ define the projected gap of $U,W$ to be the distance between the intervals spanned by their projections onto $v$.
For $m\ge2$ let $\mathcal I_m(\rho)$ be the maximum of $I_\rho(U:W)$ over $U,W\subset B_m$ at Euclidean distance at least $m/(32\sqrt D)$, with $\mathcal I_1=0$.
For the next result fix $D,d\ge2$ and $0<s<\log d$.
Use the hopping registers of \sect{sec:diagonal} for arbitrary $s$, or the phase chains of \thmref{thm:headline} and Corollary~\ref{cor:qdegrees} at their respective rates.
The coupled state need not be a ground state of the hopping Hamiltonian.

\begin{theorem}[Separate measurements in every direction]\label{thm:robust}
Let $h$ satisfy the sum in \thmref{thm:profile}.
There is a state as in that theorem with exact closure and the following properties.
For every unit vector $v$ and all sufficiently large $m$, two subcubes $U,W$ of $B_m$ with projected gap greater than $m/(32\sqrt D)$ admit separate measurements with outcomes $X,Y$ satisfying
\[
 I_\rho(U:W)\ge I(X:Y)\ge c\left(h(m)+\frac{m^D}{\log m\,(\log\log m)^2}\right).
\]
The constant $c>0$ is independent of $m,v$.
The same state has $S(\rho_{B_m})-s m^D\ge c' m^D/\log\log m$ for some $c'>0$.
\end{theorem}

\topic{Why the logarithmic threshold is sharp.}
Tiling bounds $\mathcal I_m/m^D$ by a drop in entropy per site between two scales.
The drops sum to a finite value.
Conversely we assign the maximum of $h(m)/m^D$ on each dyadic interval to the squared coupling there (\appref{app:robust}).
Since $(\log\log m)^2=o((\log m)^{\gamma-1})$ for every $\gamma>1$, one choice works simultaneously above the threshold.
The theorem concerns all sufficiently large sizes.
For any nonnegative $f(m)=o(m^D)$ a state can still satisfy
\[
 \limsup_m\frac{\mathcal I_m}{1+f(m)}=\infty,\qquad
 \lim_m\frac{S(\rho_{B_m})-s m^D}{1+f(m)}=\infty .
\]

\topic{Preparing a cube by local operations.}
A gate is a unitary on a finite set of sites.
A circuit layer applies gates on disjoint sets.
After $T_m$ layers with gate diameters at most $R_m$, a measurement can depend only on input sites within distance $R_mT_m$ of its support.
For example, one layer of nearest-neighbor gates enlarges a support by at most one lattice step.
To reproduce the density matrix of a cube one must match the joint statistics of the two grids in Figure~\ref{fig:grids}.

\begin{corollary}[Information required before the circuit]\label{cor:input}
Use the states and corresponding grid regions constructed in \appref{app:robust}, allowing $v$ to vary with $m$.
Let $\sigma_m$ be the output on $B_m$ and $U^-,W^-$ the input neighborhoods of $U,W$ of radius $R_mT_m$.
Suppose $2R_mT_m\le m/(32\sqrt D)$.
If $I_{\rm in}(U^-:W^-)=o(m^D/(\log m)^\gamma)$ for some fixed $\gamma>1$, then
\[
              \tfrac12\|\rho_{B_m}-\sigma_m\|_1\longrightarrow1 .
\]
Here $\|\cdot\|_1$ denotes the trace norm, the sum of singular values.
The conclusion holds for products over parallel slabs of width at most $W_m$ when $W_m+2R_mT_m\le m/(32\sqrt D)$.
The orientation, circuit and input state may depend on $m$.
\end{corollary}

A slab consists of sites with $x\cdot v$ in an interval of the specified width, where $v$ is the common unit normal.
The two input neighborhoods meet disjoint sets of slabs and hence have zero mutual information.
A slab may contain an arbitrary state, including a chain with a volume law.
The conclusion allows unlimited correlations inside a slab.
The more general bound also excludes inputs with mutual information of boundary order across the two neighborhoods.
The proof uses a measurement event with exponentially small probability under independent outcomes.
An entropy comparison alone would not imply trace distance tending to one.

\begin{corollary}[Optimal approximation exponent on cubes]\label{cor:cubes}
For the states of \thmref{thm:robust} write $V=m^D$ and $s=s_1$.
At every $0\le R<s$,
\[
 \min_{\substack{\sigma\ {\rm a\ density\ matrix}\\\operatorname{rank}\sigma\le e^{VR}}}
       \tfrac12\|\rho_{B_m}-\sigma\|_1
       = 1-\exp[-V(s-R)+o(V)] .
\]
The exponent is optimal at fixed $s$ by Lemma~\ref{lem:optimal}.
\end{corollary}

\subsection{Distant regions in independent stacks of vacancy chains}
The difference in spatial correlations persists even if the regions meet the same chains.
Each cut in an ordered record loses at most the information in a single count.

\begin{proposition}\label{prop:vacancygrids}
Fix $D\ge2$ and $\gamma>0$.
Take independent copies of either vacancy chain in Table~\ref{tab:comparison} along a coordinate axis.
For any two subsets $U,W$ of a cube of side $m$ at distance at least $\gamma m$,
\[
                  I(U:W)=O_{D,\gamma}(m^{D-1}\log(m+1)).
\]
This bound is uniform in the period and occupation probability.
It persists after a unitary circuit of gate diameter $R_m$ and depth $T_m$ with $R_m T_m=o(m)$.
\end{proposition}

The proof in \appref{app:vacancy} uses independence and the ordered record formula.
It places no constraint on general interactions that couple different chains.
For our coupled states the lower bound of \thmref{thm:robust} exceeds this upper bound by a factor diverging with $m$ at the same separation scale.

\subsection{Periodic lattices and rotations}\label{sec:periodic}
Write $\rho$ for the state on the box of $m^D$ cells, each with $b$ sites.
Measure distance in physical coordinates and divide entropy by the number $V=bm^D$ of spins.

\begin{proposition}[Coupling the sublattices]\label{prop:periodic}
Let $T$ be an invertible real $D\times D$ matrix and let $t_j+T\Z^D$, $0\le j<b$, be distinct translates of the same lattice.
Take the state of density $s$ constructed in the proof of \thmref{thm:robust}.
Transport copies by $x\mapsto t_j+TM_jx$ with integer matrices $M_j$ of determinant $\pm1$.
Take their product and repeat a fixed finite list of bounded-range diagonal phase gates at every cell.
The resulting state is pure, invariant under cell translations and admits exact closure.
It satisfies
\[
 S_a(\rho)=sV+o(V)\quad(1\le a\le\infty),\qquad
 \max_{\operatorname{rank}P\le e^{VR}}\Tr(P\rho)=e^{-V(s-R)+o(V)}\quad(0\le R<s)
\]
with entropy measured per physical site.
The logarithmic lower bounds in \thmref{thm:profile} hold at projected gaps at least $c_T m$ in every direction, for a constant $c_T>0$ depending on the embeddings.
The trace distance from bounded-range circuits of depth $o(m)$ on independent parallel slabs of bounded width tends to one.
\end{proposition}

For the honeycomb use phases on every nearest-neighbor bond and for kagome on every elementary triangle of both orientations.
Each rotation in Corollary~\ref{cor:cells} cycles the sublattices.
For the projection gates of \appref{app:robust}, every sufficiently small nonzero phase strength $\eta$ correlates distinct sublattices while leaving the diagonal law unchanged.

\section{Entropy density and half-chain Haag duality}\label{sec:duality}
We now ask what positive entropy density implies about a cut through the chain.
The answer holds for arbitrary translation-invariant chains of finite site dimension, independently of the digit construction.

In the cyclic representation of a chain state, let $M_L$ and $M_R$ be the weakly closed algebras generated by the sites $j<0$ and $j\ge0$, respectively.
Locality puts $M_L$ in the commutant $M_R'$, the algebra of bounded operators commuting with every element of $M_R$.
Equality is half-chain Haag duality.

\begin{mainresult}[Half-chain Haag duality]\label{thm:general}
For any translation-invariant state $\omega$ of a spin chain over $\Z$ with finite local dimension, the von Neumann entropy density $s_\omega$ exists and
\[
 M_L=M_R' \quad\Longleftrightarrow\quad s_\omega=\lim_{m\to\infty}S(\rho_m)/m=0 .
\]
If $s_\omega>0$, the proof constructs a bounded operator in $M_R'\setminus M_L$.
\end{mainresult}

Ruizhi Liu and van Luijk~\cite[Theorem~2.2]{duality} proved the equivalence for pure states.
For mixed states $s_\omega$ need not measure entanglement.

The vacancy and digit constructions at positive entropy density give pure translation-invariant states with $M_L\subsetneq M_R'$.
Huayu Liu~\cite[Proposition~4.2]{huayu} gives an explicit projection witnessing strict inclusion in the vacancy model and computes its distance from the opposite algebra on the cyclic vector.
See also Li and Han~\cite[Section~3.4]{lihan} for the three-state chain.
Liu and Yi~\cite[Theorem~1.4]{exotic} constructed chains with different factor types at comparable entropy growth.
Their spin states in Lemma~6.4 satisfy Haag duality.
Our proof of strict inclusion does not require a classification of the factor type.

The proof of \thmref{thm:general} compares two quadratic minimization problems at positive density and uses recovery of local observables at zero density.
The arguments appear in Appendices~\ref{app:graph} and~\ref{app:duality}.

\subsection{A quadratic criterion for strict inclusion}\label{sec:cost}
Locality implies $M_L\subseteq M_R'$.
Equality would mean that every bounded operation commuting with the entire right half can be approximated weakly by operations on the left.
We distinguish the two sets by minimizing the same quadratic expression over each of them.

\topic{Separate one site.}
Let $d$ denote the site dimension and use the cyclic representation of $\omega$.
Its vectors come from completing local operators with inner product $\omega(X^*Y)$ after quotienting out zero-norm vectors.
Operators act by left multiplication and the identity gives the state vector $\Omega$.
Weak closure means closure in all matrix elements on this Hilbert space.

Take the left half to be $j<0$ and the right half $j\ge0$.
Separating site zero gives
\[
 \Omega=\sum_{i=1}^d \ket i\otimes v_i
 \quad\text{in }\mathbb C^d\otimes\cH,\qquad
 \sum_i\|v_i\|^2=1.
\]
Let $\cA$ and $\cB$ be the weakly closed algebras on $\cH$ of sites $j<0$ and $j>0$ respectively.
Commutation with every matrix at zero forces $M_R'=\one_d\otimes\cB'$ and $M_L=\one_d\otimes\cA$.
The implication from duality to $s_\omega=0$ also follows from Liu and van Luijk~\cite[Lemma~3.1]{duality}.
For either adjacent interval of length $n$, translation invariance gives conditional entropy $S(\rho_{n+1})-S(\rho_n)$ at site zero.
By strong subadditivity these increments decrease to their Cesàro limit $s_\omega$.
Continuity of relative entropy under exhaustion~\cite[after Eq.~(36)]{duality} gives the same conditional entropy $s_\omega$ for each of $\cA$ and $\cB$.
If $\cA=\cB'$, the lemma makes their sum zero.
The quadratic argument below also produces a witness when $s_\omega>0$.

\topic{The quadratic cost.}
For a weakly closed unital operator algebra $\mathcal M$ on $\cH$ closed under adjoints and $\tau>0$ set
\begin{equation}\label{eq:min}
 D_\tau(\mathcal M)=\sum_i\inf_{x_1,\ldots,x_d\in\mathcal M}
 \left(\left\|v_i-\sum_j x_jv_j\right\|^2+
 \tau\sum_{j,k}\|x_j^*v_k\|^2\right).
\end{equation}
The first term measures the error in reconstructing $v_i$.
The second penalizes the action of the adjoints on the same vectors.

\topic{The known formula and our application.}
The integrand in Hiai~\cite[p.~11, before Remark~3.7]{hiai} gives this objective at the reciprocal parameter $1/\tau$.
Use the joint vector state as the first functional and the unnormalized site trace times the marginal as the second.
Stacking the rows in Eq.~\eqref{eq:min} gives the matrix variable in that formula.

Bergh, Gao and Rahaman~\cite[Theorem~4.2]{bergh} compared conditional divergences for an inclusion of algebras and the reverse inclusion of commutants.
Our application compares the two sides of the cut.
The orthogonal projection onto the operator graph constructed in \appref{app:graph} yields $D_\tau(\mathcal M)+D_{1/\tau}(\mathcal M')=1$.
Since $\cA\subseteq\cB'$, the difference of costs satisfies
\[
  G(\tau)=D_\tau(\cA)-D_\tau(\cB')
         =D_\tau(\cA)+D_{1/\tau}(\cB)-1\ge0 .
\]
If $G(\tau)>0$, an approximating row from $\cB'$ beats the best possible cost in $\cA$ for some $i$.
One entry must lie outside $\cA$.
We now determine exactly when the cost difference is positive for some $\tau$.

\subsection{The quadratic cost measures the entropy density}\label{sec:gap}
The gap between the two infima detects the entire entropy density after integration.
In particular this test still works if the largest eigenvalue fails to decay exponentially.

\begin{theorem}[An integral identity]\label{thm:witness}
For any translation-invariant chain state as in \thmref{thm:general},
\[
  \int_0^\infty G(\tau)\frac{d\tau}{\tau}=2s_\omega .
\]
Thus $s_\omega>0$ gives a strict cost difference for some $\tau$ and hence $M_L\subsetneq M_R'$ by \appref{app:graph}.
\end{theorem}

\topic{Why the largest eigenvalue alone can miss positive density.}
Mix a pure product of zeros and the maximally mixed product on $d\ge2$ levels with equal weights.
One eigenvalue is $(1+d^{-m})/2$ and the others are $d^{-m}/2$.
Thus $s_\omega=(\log d)/2$ even though the largest eigenvalue stays above $1/2$.

\subsection{Half-space duality for parallel chains}\label{sec:cuts}
Take independent copies of the chain in \thmref{thm:main} along the first coordinate of $\Z^D$.
The two ways of cutting this product separate the dependence on geometry from the entropy calculation.
Use the half-space algebras of \sect{sec:coupled}.

\begin{corollary}[Dependence on the cut]\label{cor:cuts}
\normalfont
For each fixed $D\ge2$ this state is pure and invariant under all lattice translations.
Its cube entropy per site tends to $\log\beta$ for every order $1\le a\le\infty$, yet
\[
 M_{1,-}\subsetneq M_{1,+}' ,\qquad
 M_{k,-}= M_{k,+}'\quad (2\le k\le D).
\]
\end{corollary}

\begin{center}
\begin{tikzpicture}[x=.70cm,y=.49cm]
\foreach \offset in {0,10}{
 \begin{scope}[shift={(\offset,0)}]
 \foreach \y in {0,...,3}{
   \draw[black,thick] (-.4,\y)--(7.4,\y);
   \foreach \x in {0,...,7}{\fill[black] (\x,\y) circle (1.8pt);}
 }
 \end{scope}
}
\draw[black,densely dashed,very thick] (3.5,-.65)--(3.5,3.65);
\draw[black,densely dashed,very thick] (9.45,1.5)--(17.55,1.5);
\node[font=\small] at (3.5,-1.35) {Cut through the chains};
\node[font=\small] at (13.5,-1.35) {Cut between chains};
\end{tikzpicture}
\end{center}

A cut through a line inherits its failure of duality.
A cut between lines separates two pure factors (\appref{app:duality}).

\section{Fixed filling and restrictions on local measurements}\label{sec:applications}
We impose half filling on a qubit chain, use it to construct fermionic singlets and study what measurements confined to lines or planes can determine.

\subsection{Comparison at half filling}\label{sec:half}
Condition the qutrit word on $\sum_{j=1}^n q_j=n$ and encode $0\mapsto 0$, $1\mapsto 10$, $2\mapsto 110$.
This gives exactly $n$ ones in $2n$ sites.
The variable code length causes the gap below (\appref{app:binaryrates}), leaving open equality for other codes at half filling.

\begin{mainresult}[Unequal densities for the variable-length code at half filling]\label{thm:binary}
For $g,\alpha$ as in \thmref{thm:main} and $\theta=1-\E d_0$, the vectors in Eq.~\eqref{eq:code} are normalized, invariant under translation by one site and supported on rings of $2n$ qubits with exactly $n$ ones.
Their local limit $\varphi$ is pure and admits exact closure with $z=0$.
Each $\varphi(O)$ is a finite linear combination of local expectations from \thmref{thm:main}.
Write $\rho_L^\varphi$ for the density matrix of $L$ consecutive qubits.
The limits $s_a^\varphi=\lim_{L\to\infty} S_a(\rho_L^\varphi)/L$ exist and satisfy
\[
   \frac{\log\beta}{3}\le s_a^\varphi<s_1^\varphi=\frac{\log\beta}{2}
      \qquad (1<a\le\infty).
\]
\end{mainresult}

We prove \thmref{thm:binary} by encoding the three letters in strings of unequal lengths.
The average code length determines the von Neumann entropy per qubit.
Purity is subtler because a decomposition could depend on the positions of the code boundaries.
The key step is to realize a translation of any fixed central interval by changing two distant words.

The proofs of purity and the entropy rates are in Appendices~\ref{app:half} and~\ref{app:binaryrates}.

\subsection{Spin singlets at half filling}\label{sec:fermions}
We embed the two letters as an empty site and a doubly occupied site.
Local rotations then produce nonzero hopping while keeping the particle number, the singlet condition and the entropy density.

Use fermionic annihilation operators $c_{x\sigma}$ of spin $\sigma=\uparrow,\downarrow$ with the canonical anticommutation relations.
Write $D_x=n_{x\uparrow}n_{x\downarrow}$ for the double-occupation projection, where $n_{x\sigma}=c_{x\sigma}^\dagger c_{x\sigma}$.
For a positive coordinate vector $e$ and $y=x+e$ let
\[
  T_{xy}=\sum_\sigma(c_{x\sigma}^\dagger c_{y\sigma}+c_{y\sigma}^\dagger c_{x\sigma}).
\]

\begin{corollary}[Hopping in every direction]\label{cor:hopping}
\normalfont
In dimension $D=1,2,3$ there are normalized spin singlets on rectangular tori with one particle per site on average and fixed total number equal to the volume.
Take the first period even and let every period diverge.
Let $\gamma=(\gamma_e)_e$ denote one rotation angle per coordinate axis.
For suitable angles the local limit $\omega_\gamma$ is pure on the full fermionic algebra and invariant under all translations.
It has positive $\omega_\gamma(T_{0,e})$ along every axis and cube von Neumann entropy per site $(\log\beta)/2$.
All fixed local expectations admit exact closure.
\end{corollary}

For finite repulsion $U\ge0$ and positive hopping coefficients $t_e$, the Hubbard energy per site is $U\omega_\gamma(D_0)-\sum_e t_e\omega_\gamma(T_{0,e})$.
For a sufficiently small common positive angle this energy is below the initial value $U/2$.
\appref{app:observations} computes the derivative at zero.
We make no claim about the distance to the ground energy.

\subsection{Identical data on lines and planes}\label{sec:hyperplane}

Even all line marginals in two dimensions or all plane marginals in three can fail to distinguish area and volume laws.
We encode qutrits at the cost of a larger local dimension.

\begin{theorem}[Identical lower-dimensional marginals]\label{thm:planes}
Fix $D\in\{2,3\}$ and an integer $b\ge1$.
There is a pair of pure translation-invariant states on $\Z^D$ with the same finite site dimension and exact closure.
On every finite set contained in a union of at most $b$ affine hyperplanes, both restrictions are maximally mixed.
On cubes $B_m$ of side $m$, for every $1\le a\le\infty$, their entropies satisfy
\[
 S_a(\rho^{\rm area}_{B_m})=\Theta(m^{D-1}),\qquad
 S_a(\rho^{\rm vol}_{B_m})=m^D\log\beta+o(m^D).
\]
The volume-law example can be chosen so that the separation from circuits on independent slabs in Corollary~\ref{cor:input} holds on the enlarged sites.
The circuit inputs must again be products over parallel slabs of bounded width.
\end{theorem}

For $b=1$ the required dimensions are $5^5$ in two dimensions and $7^7$ in three.
Any interaction with finitely many translated terms, each supported on at most $b$ such hyperplanes, has equal energy density in the two states.
\appref{app:observations} encodes the volume-law input from \thmref{thm:robust} and proves both estimates.

\section{Discussion}\label{sec:map}
The energy test in Proposition~\ref{prop:family} applies to restricted families of trial states.

\topic{Neural quantum states.}
A neural network assigns a complex amplitude to each spin configuration.
For a chosen architecture let $\mathcal N$ consist of its translation-invariant local limits with $\bar S\ge s$, which may be mixed.
If $\mathcal N\ne\varnothing$, each marginal in $K_r$ at distance $\epsilon$ from $C_r$ gives a local term $h$ of norm at most one for which the energy infimum over $\mathcal N$ is at least $E_s(h)+\epsilon$.
Matching every local infimum requires individual members to approximate every state in $\mathcal K_s$ locally.
Which architectures suffice, and at what cost in network size, sampling and optimization?

\topic{Other Rényi orders.}
Which densities for $0<a<1$ can coexist with a given higher profile?
In $D\ge2$, can $s_a$ vary with $a>1$ while the sharp information bounds of \thmref{thm:profile} hold?

\topic{Physical realizations.}
Does fixing the charge or bounding the encoding range raise the infimum in \thmref{thm:energy}?
Which $(s,F)$ arise from nearest-neighbor hopping at fixed dimension and particle number?
Can independent fair bits in the spin basis give $s_a=s>0$ at all positive orders?
The linear depth bound for exact qutrit conversion in Proposition~\ref{prop:convert} leaves fixed nonzero error open.

\topic{Duality.}
Can one write the witness in $M_R'\setminus M_L$ from \thmref{thm:general} explicitly in spin variables?
Under the unshifted couplings in Eq.~\eqref{eq:coupled}, $M_{1,-}\subsetneq M_{1,+}'$ persists.
Does $M_{k,-}=M_{k,+}'$ still hold for cuts between lines ($k\ge2$) as in \sect{sec:cuts}?

\topic{Lattice symmetry and frustration.}
Can one build phases directly on kagome triangles, without selecting a line direction, and preserve both the full space group and a positive common density?
For spin $1/2$ let $P_{\triangle,3/2}$ project onto total spin $3/2$ on a triangle.
Expanding the square of the total spin gives
\[
 \sum_{\{x,y\}\subset\triangle}\mathbf S_x\cdot\mathbf S_y
       =-\tfrac34\one+\tfrac32 P_{\triangle,3/2}.
\]
At fixed $s$ and $F(t)=st$, \sect{sec:cellenergy} preserves the infimum of the average triangle energy under exact symmetry on any prescribed patch.
Does imposing the full space group on a single pure trial state change that infimum?

\clearpage
\appendix
\phantomsection
\addcontentsline{toc}{section}{Appendix and notation by topic}
\section*{Appendix}
\noindent\textbf{Notation by topic.}\enspace The references give the conventions for each group of proofs.

\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.04}
\newcommand{\notegroup}[2]{\addlinespace[5pt]\multicolumn{2}{@{}l@{}}{\bfseries #1\quad\mdseries #2}\\[-2pt]\midrule}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.255\linewidth}>{\raggedright\arraybackslash}p{.71\linewidth}@{}}
\notegroup{Sites, limits and spectra}{Sections~\ref{sec:intro}--\ref{sec:results}}
$D,\ d,\ N$ & Spatial dimension, levels per spin and number of sites in a periodic system.\\
$B_m,\ V$ & Cube of side $m$ and its site count. With $b$ sites per cell, $V=bm^D$.\\
$\omega,\ \rho_I,\ \rho_m$ & Infinite state, restriction to $I$ and matrix on $m$ consecutive sites.\\
$S_a,\ s_a$ & Order-$a$ entropy and its limit per site, with $S=S_1$ in natural units.\\
$t,\ F(t),\ C(R)$ & $t=1-1/a$, profile $t s_a$ and optimal exponent at this profile.\\
$S_0,\ S_\infty$ & Logarithm of rank and negative logarithm of the largest eigenvalue.\\
$\|\cdot\|,\ \|\cdot\|_1$ & Operator norm and trace norm on matrices.\\
$R,\ k,\ p_k$ & Log dimension per site, rank budget and maximal retained mass.\\
$\mathcal T,\ \bar S$ & Translation-invariant states and their von Neumann entropy density.\\
$\mathcal K_s,\ E_s(h)$ & States in $\mathcal T$ with $\bar S\ge s$ and their minimum energy per site.\\
$\mathcal P(s,F),\ \mathcal A_{s,F}$ & Pure invariant states with $s_1=s$ and $F_\omega=F$, and the subclass in the \sharpcor.\\
$p_\ell,\ \sigma_\ell,\ w_\ell$ & Label mass, normalized block and weighted norm $p_\ell\|\sigma_\ell\|$ in \sect{sec:blocks}.\\
\notegroup{Phase chains and exterior measurements}{Appendices~\ref{app:limits}--\ref{app:tiles}, \ref{app:degrees}, \ref{app:necessity}}
$n,\ p_n,\ \beta_n,\ \lambda$ & Degree, polynomial, largest real root and a nonreal root of modulus one.\\
$\beta,\ r$ & Quartic root $\beta_4$ and reciprocal $1/\beta$ in the digit process.\\
$d_j,\ b_j,\ q_j$ & Digit, auxiliary bit and observed spin $q_j=d_j+b_j$.\\
$\nu_N,\ \Phi_N,\ \psi_N$ & Spin law, phase and amplitude $\sqrt{\nu_N}\exp(i\Phi_N)$ on a ring.\\
$R,\ J_R,\ g,\ \alpha$ & Span, coupling $J_R=gR^{-\alpha}$, strength and exponent.\\
$L_I(u)$ & Label $\big(\sum_{j\in I}u_j\lambda^j,\sum_{j\in I}u_j\big)$ for word $u$.\\
$t,\ \pi_I(u\mid t),\ K_I(t)$ & Exterior reading, conditional word probability and conditional matrix.\\
$D_I(u,v;t)$ & Relative phase for two words with the same label at exterior $t$.\\
\notegroup{Vacancies, hopping and placement}{Appendices~\ref{app:vacancy}, \ref{app:localtests} and \ref{app:placement}}
$p,\ q,\ \sigma_{\mathrm c}$ & Filling, internal dimension and one-particle internal density matrix.\\
$N_m,\ K_{m,k}$ & Particle count and unnormalized position matrix at count $k$.\\
$u_i$ & Eigenvalues of the restricted one-particle projection in \thmref{thm:ordered}.\\
$K,\ \ell,\ k_\ell,\ p_\ell$ & Minimum length, tile length, start count and filling of that type.\\
$H,\ L,\ \mu,\ C_m$ & Register rate, random spacing, mean spacing and start count.\\
\notegroup{Distant measurements and circuits}{Appendices~\ref{app:coupled} and \ref{app:robust}}
$(j,u),\ r,\ \tau(r)$ & Site, transverse displacement and longitudinal shift.\\
$Q_{j,u},\ Z_{j,u}$ & Diagonal charge and difference $Q_{j,u}-Q_{j+1,u}$ along a line.\\
$a_k,\ \kappa_r$ & Scale weight and coupling $\delta a_k$ on selected shifts in Appendix~\ref{app:robust}.\\
$I(U:W),\ \mathcal I_m$ & Information and its maximum across gaps $\ge m/(32\sqrt D)$ in $B_m$.\\
$N,\ \mathcal P,\ \mathcal P_*$ & Number of pairs, joint grid law and product of its two marginals.\\
$R_m,\ T_m$ & Bound on gate diameter and number of circuit layers.\\
\notegroup{Cuts, filling and restricted observations}{Appendices~\ref{app:graph}--\ref{app:observations}}
$M_L,\ M_R,\ M_R'$ & Half-chain algebras and the commutant of the right algebra.\\
$\cA,\ \cB$ & Algebras of sites $j<0$ and $j>0$ after separating site zero.\\
$D_\tau,\ G(\tau)$ & Quadratic cost and difference $D_\tau(\cA)-D_\tau(\cB')$.\\
$\varphi,\ s_a^\varphi$ & Half-filled qubit chain from the variable-length code and its entropy densities.\\
$b$ & Number of allowed hyperplanes in \thmref{thm:planes}.\\
\bottomrule
\end{tabular}
\endgroup
\clearpage
\addtocontents{toc}{\protect\medskip\protect\noindent\protect\textbf{Proofs for the phase construction}\protect\par}
\section{Local convergence and relative phases}\label{app:limits}
We prove the diagonal and equal-label assertions of \thmref{thm:local}.
The finite-state process controls the two ends of the interval, and cancellation in the relative phase makes the distant terms converge in mean square.

\topic{From the ring to the line.}
Let $u_n$ be the probability of a reset boundary at distance $n$ from a fresh boundary, with $u_0=1$.
For $W(z)=\sum_k w_k z^k$ the generating function of $u_n$ is $1/(1-W(z))$.
The weights decay exponentially and $w_1>0$.
Thus the only pole on the closed unit disk is simple and at one.
Subtract $1/[M_{\rm av}(1-z)]$ to get an analytic function on a larger disk.
It follows that $u_n=1/M_{\rm av}+O(e^{-\eta n})$ for some $\eta>0$.

Counting the length and offset at the origin gives the normalizer $A_N=\sum_{k\le N}kw_ku_{N-k}=1+O(e^{-cN})$ by the renewal estimate and exponential tail.
A fixed list of consecutive segments of lengths $k_i$ at a prescribed start has mass $u_{N-\sum k_i}\prod_i w_{k_i}/A_N$.
Truncating the exponentially unlikely long end segments gives the stationary local limit.

For two sites at shorter cyclic distance $h$, discard covering segments longer than $h/4$ at cost $O(e^{-ch})$.
Both remaining gaps have length at least $h/2$.
Replacing each renewal factor by $1/M_{\rm av}$ and $A_N$ by one gives the product of stationary covering laws up to $O(e^{-ch})$.
Independent bits preserve this estimate.
Thus on rings and the line, increasing $C$ for short distances,
\[
 |\E X_iX_j|\le Ce^{-ch}
 \quad\Longrightarrow\quad
 \E\Big|\sum_j f_jX_j\Big|^2\le C_0\sum_j |f_j|^2
\]
by the uniform absolute row sums, for every finitely supported $f$.

\topic{Equal labels.}
Let $(h,k)=L_I(u)-L_I(v)$.
When every interior index contributes, the coefficient of $X_x X_y$ in the exterior phase difference has leading term
\[
 J_{R_0}\big[\operatorname{Re}(h\lambda^{-x})+
 \operatorname{Re}(h\lambda^{-y})+k c_{xy}\big],
 \qquad R_0=1+\max(0,x,y)-\min(0,x,y).
\]
The error is $O_I(R_0^{-1-\alpha})$ by the first difference of the power.
For equal labels only the error remains.
In a dyadic shell of scale $l$, each row has $O(l)$ entries, hence mean-square norm after summing against $X_y$ of order at most $l^{-1/2-\alpha}$.
Summing the row norms gives $O_I(l^{1/2-\alpha})$.
At either cutoff some interior terms can be missing.
Group these pairs by the extreme exterior index.
Only boundedly many rows occur and their $O(l)$ coefficients of size $O_I(l^{-\alpha})$ give the same bound.
Terms with just one exterior index obey the bound directly.
Summing shells gives a tail of order $M^{1/2-\alpha}$ in $L^2$.

\section{Vanishing of entries between unequal labels}\label{app:phase}
Two uses of the same phase estimate require different arguments.
One concerns the limit of finite ring amplitudes.
The other concerns a hypothetical decomposition of that limit.

\topic{The two-window estimate.}
Fix a pair of distinct labels with difference $(h,k)$ and use two disjoint windows starting at $n,2n$ of length $\lfloor\delta n^\alpha\rfloor$ with $\delta>0$ small.
Call their sets of sites $A,B$.
Replace the bits in each window with independent copies $b'_x$ of the same bias.
Write $T_A,T_B$ for these resamplings and $\eta_x=b'_x-b_x$.
The increments are independent, centered and bounded by one, with variance $2s_b$, where $s_b=\theta(1-\theta)$.
Let $K_{xy}$ be the coefficient of $X_x X_y$ in the phase difference for these two words.
The increment under both resamplings minus the two separate increments is
\[
 \Xi_n=\sum_{x\in A,\,y\in B} K_{xy}\eta_x\eta_y.
\]
The bracket in \appref{app:limits} has average square tending to $|h|^2+k^2/2$ over the windows by summing the geometric progressions at $\lambda$ and $\lambda^2$.
All diameters have order $n$.
Consequently $V=\sum_{x,y}K_{xy}^2$ is bounded above and below by positive multiples of $\delta^2$ for large $n$.
Expanding the fourth moment gives $\E|\sum_x a_x\eta_x|^4\le3(\sum_x a_x^2)^2$ for real coefficients.
Apply this conditional on the second window, then use the triangle inequality in $L^2$ for the sum of the squared row forms.
It follows that $\E\Xi_n^2=4s_b^2 V$ and $\E\Xi_n^4\le9V^2$.
Hence $\E(1-\cos\Xi_n)\ge 2s_b^2 V-9V^2/24$ stays strictly positive for sufficiently small fixed $\delta$.

\topic{The obstruction.}
Write $s$ for the hidden configuration.
A cylinder event specifies finitely many coordinates.
Approximation by functions of finitely many coordinates gives, for any measurable $f$ of modulus one,
\[
 f(T_AT_Bs)f(s)\,\overline{f(T_As)f(T_Bs)}\longrightarrow1
 \quad\text{in mean square}.
\]
The same holds on a fixed event independent of the window bits and unchanged by their resampling.
The displayed product therefore cannot equal $e^{i\Xi_n}$ there for all $n$.

\begin{lemma}[Passing a local change to the line]\label{lem:pass}
Suppose the ring laws converge on cylinders, $|F_N|\le1$, and the integrals of $F_N$ against cylinder functions converge to those of $F$ on the line.
Let $T$ be a local involution with the same bounded cylinder density $w$ for the transformed law on all sufficiently large rings and on the line.
If $F_N\circ T=e^{i\Delta_N}F_N$ and the real increments admit common cylinder approximations with vanishing $L^2$ error on large rings and on the line, then $F\circ T=e^{i\Delta}F$ for the limiting increment $\Delta$.
\end{lemma}
\begin{proof}
For a cylinder test $h$ the ring identity reads
\[
       \E[(h\circ T)w F_N]=\E[h e^{i\Delta_N} F_N].
\]
Replacing the increment by its cylinder approximation costs at most $\|h\|_\infty$ times the $L^2$ error.
Pass to the line at fixed approximation, remove it by the same estimate and undo the change of variables.
Cylinder tests determine the result almost surely.
\end{proof}

\topic{Local limit.}

For the relative phase exponential $F_N$, diagonal extraction on the countable family of exterior cylinders of the hidden variables gives
\[
  \lim_{k\to\infty}\E_{N_k}(h F_{N_k})=\E(h F),\qquad |F|\le1 .
\]
Indeed the limit functional is bounded by $\|h\|_1$ under the line law.
A flip $T_y$ of one exterior bit leaves one free index in its phase increment.
The truncations agree on large rings and the line.
By \appref{app:limits} their $L^2$ tails are $O_{I,y}(M^{1/2-\alpha})$ beyond cutoff $M$ under both laws.
With limiting increment $\Delta_y$ and density ratio given by the opposite bit odds, Lemma~\ref{lem:pass} yields
\[
 F(T_y s)=e^{i\Delta_y(s)}F(s).
\]

Suppose $A=\{|F|>\epsilon\}$ has positive probability.
Condition on the digits, marks and bits outside the two windows.
Every window pattern has positive conditional probability, so flip invariance makes $\one_A$ constant over these patterns, simultaneously at all scales by countability.
On $A$, composing the identities for the original and replacement patterns makes the four-factor product for $F/|F|$ equal to $e^{i\Xi_n}$, a contradiction.

Thus every subsequential limit vanishes, including against observed cylinders.
Fix strips of $3j$ sites before passing to the line.
Three observed zeros reset the process, making the conditional weights cylinder functions when both strips contain a reset.
In the limiting strip law a zero digit has probability at least $r$ from any age, so failure on either side costs at most $2(1-[r(1-\theta)]^3)^j\to0$.

\section{Proof of the purity criterion}\label{app:criterion}
We prove both directions of \thmref{thm:purity}.
A component of a mixture defines matrices on labels, and a failed test gives a nonscalar functional dominated by the state.

\topic{A component gives a solution.}
Let $0\le\gamma\le\omega$ denote a positive functional dominated by the state.
Purity means that every such functional is a scalar multiple of $\omega$.
Any nonscalar choice and its remainder yield two distinct states after normalization.

Condition $\gamma$ on the same exterior measurements as $\omega$, using the exterior probability law of $\omega$ for both.
The resulting matrices satisfy $0\le G_I(t)\le K_I(t)$ almost surely.
One obtains these densities by conditioning on increasing finite exterior sets.
Each entry is a bounded martingale and the matrix inequalities pass to the limit.
All identities can be imposed simultaneously since the finite words and regions are countable.

The order bound forces $G_I$ to vanish on the kernel of $K_I$.
As $V_I$ has disjoint nonzero columns, a left inverse on its range gives
\[
             G_I=V_I C_I V_I^*,\qquad 0\le C_I\le\one .
\]
The diagonal density relative to $\nu$ is therefore a function of the exterior and label for every $I$.
The record test forces it to be a constant $p_0$, so $G_I=p_0 K_I$ within each label.

For different labels divide the entry of $G_I$ by the square root of the two word probabilities multiplied together.
Call the quotient $f$ and put it equal to zero off the common support.
For any larger $J$ the normalized entry at $uw,vw$ equals $f(wt)$ because the probability of $w$ cancels.
Expression~\eqref{eq:phase} is the corresponding entry of $C_J$.
The phase test forces it to vanish.
Thus $\gamma=p_0\omega$.

\topic{A solution gives a component.}
If the record test fails, choose an event common to all records of probability strictly between zero and one.
Use its indicator in each label as the diagonal of $C_J$, with other entries zero.
The resulting functional on diagonal observations integrates over that event.

If the phase test fails, scale its nonzero solution to modulus at most one.
Put Eq.~\eqref{eq:phase} in the entry of $C_J$ for each admissible ordered pair and zero elsewhere.
Matching makes this matrix a contraction with zero diagonal.
For any exterior cylinder $E$ the value on $\ket v\!\bra u$ times its projection is
\[
       \int_E \sqrt{\pi_I(u\mid t)\pi_I(v\mid t)}\,f(t)\,d\nu_{I^c}(t).
\]
The phases cancel and the conditional chain rule supplies the probability of $w$.
Some cylinder gives a nonzero value since the integrand is nonzero on a set of positive measure.

In both cases integrate $V_J C_J V_J^*$ and take a diagonal subsequence on all local matrix units.
The real and imaginary Hermitian parts of each functional lie between $-\omega$ and $\omega$.
These bounds persist in the limit and ensure continuity.
At least one part is nonscalar, so adding $\omega$ and dividing by two gives a nonscalar dominated positive functional.

\section{Loss of information in the limiting record}\label{app:record}
We verify the first test of \thmref{thm:purity} for the qutrit process.
The entropy estimate rules out information about the bits alone.
We then use the polynomial to remove the possibility of joint dependence on bits and digits.

Enlarge each record to contain the full hidden exterior and the label of the physical word.
Let $\mathcal F$ be the intersection of these completed fields as the intervals exhaust the line.
The fields decrease since every added letter was visible in the old exterior.
The intersection is translation invariant since a shift multiplies the weighted sum by a known power of $\lambda$.

\topic{How much can the record tell us about the bits?}
Write $T$ for the full hidden exterior.
Use $\mathsf H$ for classical entropy and $\mathsf I$ for mutual information.
Conditional on the bits and on the hidden states at the ends, the weighted digit sum $\sum_{j=1}^m d_jr^j$ determines the interior digit word by \sect{sec:spectral}.
Given the initial age the digits also determine every reset.
The underlying four-state source has entropy rate $\log\beta$.
A transition of probability $r t_{k'}/t_k$ contributes $-\log r+\log t_k-\log t_{k'}$, whose last two terms cancel in stationary mean.
Conditioning on the hidden exterior costs at most the entropy of the boundary states.
Thus
\[
 \mathsf H(L_I\mid T,b_I)\ge m\log\beta-O(1),\qquad
 \mathsf I(b_I:L_I,T)\le \mathsf H(L_I)-\mathsf H(L_I\mid T,b_I)=O(\log(m+1)).
\]
We prove the rest for independent bits and the auxiliary words of \appref{app:tiles} together.

\begin{lemma}[Removing auxiliary words from the record]\label{lem:remove}
Fix a degree $n$ of \thmref{thm:headline} and use $r=1/\beta_n$ in the record, equivalent to $\lambda$ by irreducibility.
Independently of the digits let $Y$ consist of either biased independent bits with both probabilities positive, or stationary marked tiles of lengths $K,K+1$ with $K\ge n+1$, independent fair lengths at starts and uniform words of weight at most $n+1$.
In a tile each letter records the word, length and offset.
Form $\mathcal F$ as above from the hidden exterior and the two sums of the digit plus the auxiliary bit.
If $\mathsf I(Y_I:\mathcal F)=o(|I|)$, then $\mathcal F$ is independent of $Y$ and every bounded $\mathcal F$-measurable function is invariant under finite changes of the auxiliary words at fixed lengths.
\end{lemma}
\begin{proof}
\topic{Independence.}
The tile process is a finite Markov chain with a positive transition power, as the returns to a fixed length-$K$ tile include $K$ and $2K+1$.
The bit process has the same mixing property.
Take $b$ windows of length $a$ at gaps $g$ in $I$ of length $b(a+g)$.
By the Markov property each window has information at most $\epsilon_g\to0$ about all preceding windows, using the information between the separating endpoint states.
Subtracting conditional subadditivity from the resulting joint entropy lower bound gives
\[
 b\,\mathsf I(Y_{[1,a]}:\mathcal F)\le\mathsf I(Y_I:\mathcal F)+b\epsilon_g .
\]
Send $b$ and then $g$ to infinity.
This gives independence on cylinders and hence on the full auxiliary field.

\topic{From a partial change to a unitary.}
Regard a bit as a one-site tile.
Where adding a one at $j$ is legal, let $T:A\to B=T(A)$ update its tile.
Fixed bit odds or uniform word weights give $T_*\Pr(\cdot\mid A)=\Pr(\cdot\mid B)$.

For bounded $f\in L^2(\mathcal F)$ shift the label in each record representative by $(r^j,1)$, extending by zero and keeping the bound $\|f\|_\infty$.
A weak subsequential limit $U_jf$ lies in every earlier closed record space.
On $A$ the shifted functions eventually equal $f\circ T$ by absolute continuity.
Multiplication by $\one_A$ preserves weak convergence, and independence gives
\[
 \one_A U_j f=\one_A(f\circ T),\qquad
 \|\one_A g\|_2^2=\Pr(A)\|g\|_2^2\quad(g\in L^2(\mathcal F)).
\]
Hence the extension is unique, linear and isometric, since $\|U_j f\|_2^2=\E(|f\circ T|^2\mid A)=\E(|f|^2\mid B)=\|f\|_2^2$.
Subtraction on $B$ gives the inverse by the same uniqueness.
The maps extend to unitaries.
Distinct additions commute on the positive event of empty affected tiles and therefore everywhere.

\topic{The polynomial relation.}
Write $p_n(x)=\sum_i p_i x^i$ and $V_j=\prod_i U_{j+i}^{p_i}$.
For disjoint tile groups implement $V_j V_k^{-1}$ by prescribing ones precisely at the negative coefficients and deleting before adding.
Each tile needs at most $n+1$ ones.
The changes in the two sums are
\[
 (r^j-r^k)p_n(r)=0,\qquad p_n(1)-p_n(1)=0 .
\]
All sufficiently large records agree, so independence gives $V_j=V_k$.
Comparison with a distant translate removes disjointness.

For a single translate the starting event $A_j$ has probability bounded below and the density ratio is uniformly bounded.
Move the change beyond a cylinder approximation $h$ to $f$.
Since $h$ is unchanged,
\[
 \Pr(A_j)\|(V_j-1)f\|_2^2=\|\one_{A_j}(V_j-1)f\|_2^2\le C\|f-h\|_2^2 .
\]
Thus the common operator is the identity.
Monic division after clearing negative powers gives the additive representation $r^j\mapsto U_j$ of $\Z[r]$, since $p_n(0)=1$.

\topic{Both tails.}
Fix the unmarked partition and resample the words of whole tiles $B$ in $[-b,b]$ outside $[-l,l]$.
The inner product of $f$ with its resampled value, averaged also over partitions, is
\[
 \langle f,D_{l,b}f\rangle,\qquad
 D_{l,b}=\E_{\rm partition}\prod_B A_B^*A_B,\qquad
 A_B=\sum_w \Pr(w\mid B)\prod_{j\in B}U_j^{w_j}.
\]
Here $\Pr(w\mid B)$ is the auxiliary word law at that length.
Indeed one deletes the old ones and inserts the new ones.
Independence removes the starting pattern and partition from inner products of record functions.
Cylinder approximation gives $\|(1-D_{l,b})f\|\to0$ uniformly in $b$ as $l\to\infty$, since the resampling preserves the law and $D_{l,b}$ is a positive contraction.

Fix a partition and $l$.
In the joint spectral representation a character $\chi$ of $\Z[r]$ with positive limiting product must satisfy $|A_B(\chi)|\to1$ in both tails.
For independent sampled tile phases $Z,Z'$,
\[
 1-|A_B(\chi)|^2=\tfrac12\E|Z-Z'|^2\ge c|1-\chi(r^j)|^2\quad(j\in B)
\]
by the uniform lower bounds on the empty word and singleton probabilities.
Thus $\chi(r^j)=e^{2\pi i x_j}$ with $x_j\to0$ at both ends.

For $(Sx)_j=x_{j+1}$, the sequence $e=p_n(S)x$ is integral and hence finitely supported.
Summing against $\lambda^{-j}$ cancels interior terms and leaves vanishing boundary terms.
Thus $\sum_j e_j\lambda^{-j}=0$.
Irreducibility and monic division give $e=p_n(S)y$ with $y$ integral of finite support.
Decay at opposite ends excludes the two reciprocal real modes of $x-y$.
Averaging against each conjugate frequency excludes all simple unit modes.
Hence $x=y$ and $\chi=1$.

Dominated convergence over characters and partitions gives $(1-U_i)D_{l,b}f\to0$ for fixed $i,l$ as $b\to\infty$.
Letting $l$ grow gives $U_i=1$.
Deletions and additions connect all allowed words.
\end{proof}

The preceding entropy bound verifies the lemma for independent bits.
On any fixed interval replace $b_j$ by $1-d_j$.
This preserves null sets on each input pattern.
The all-ones output lets us evaluate a record representative from the hidden exterior alone.

The conditional central path is a Markov bridge.
By primitivity the two gap transition factors divided by the end-to-end probability approach the stationary factors uniformly as both gaps grow.
Exterior bits are independent.
Each two-sided tail event is therefore independent of every cylinder, hence of itself.
This proves the first test.

\section{The phase test and the entropy upper bound}\label{app:density}
We complete the second test in \thmref{thm:purity} using the distant windows of Figure~\ref{fig:windows}.
We then bound the entropy density of a chain in terms of measurements on an interval and its exterior.

\begin{lemma}[Two draws from one record]\label{lem:draw}
Let $X,X'$ be independent conditional draws given the same record at $J$.
Assume the completed record fields decrease to a trivial intersection.
For a bounded function $a$ and event $C$ of positive probability,
\[
 \lim_{J\uparrow\Z}\E[\one_C(X)\one_C(X')|a(X)-a(X')|^2]
   =2\Pr(C)^2\operatorname{Var}(a\mid C).
\]
\end{lemma}
\begin{proof}
Write $\E_J$ for conditioning on the record.
Expanding the square gives twice the expectation of
\[
    \E_J(\one_C)\E_J(\one_C |a|^2)-|\E_J(\one_C a)|^2 .
\]
Each conditional mean converges in $L^2$ to its ordinary mean by the reverse martingale theorem.
\end{proof}

\topic{Testing a local change.}
Let $f$ satisfy Eq.~\eqref{eq:phase}.
Fix a positive hidden cylinder $C$ specifying the central word and enough neighbors to allow both insertions $u,v$.
Take two draws from the same record on $J$ containing this neighborhood.
On $C$ in both draws, either insertion shifts their labels equally and has positive conditional probability by the chain rule.
Equation~\eqref{eq:phase} equates the two moduli.
Lemma~\ref{lem:draw} makes $|f|$ constant on $C$.

If positive, normalize the modulus to one.
Fix a remote change $T$ and its starting pattern on an event $A\subset C$.
Assume it preserves $C$, shifts both extended labels equally across draws, and maps the restricted law to a law of bounded density.
With $\Delta_T$ the $L^2$ limit of its relative phase increment, put
\[
 a_T(s)=f(Ts)\overline{f(s)}e^{-i\Delta_T(s)} .
\]
For two draws $X,X'$ in $A$ divide Eq.~\eqref{eq:phase} after the change by the identity before it.
At cutoff $M$ the change of the two phase comparisons is exactly $\Delta_T^{(M)}(X)-\Delta_T^{(M)}(X')$.
At fixed $J$ each restricted marginal is dominated by the original law, and after $T$ by a bounded multiple.
Thus both equal-label comparisons and the increments converge as $M\to\infty$, giving $a_T(X)=a_T(X')$.
Only now let $J\uparrow\Z$ in Lemma~\ref{lem:draw}.
It follows that $a_T$ is constant on $A$.

\topic{Application to bits.}
Specify the neighborhood through three observed zeros on each side.
Such cylinders cover the admissible support almost surely by the reset property.
If $f\ne0$, choose one with positive modulus.
For a flip $T_y$, fix the starting bit on $A$.
The two bit odds bound the density ratio.
Compose the flips taking each old window pattern to its replacement.
The other window leaves each starting bit fixed, so the constants cancel in conjugate pairs in the four-factor product of \appref{app:phase}.
This leaves $e^{i\Xi_n}$, the same contradiction.

\begin{lemma}[Entropy after measuring the exterior]\label{lem:exterior}
Let $I$ be a cube of $V$ sites in a translation-invariant state on $\Z^D$ of finite site dimension and entropy density $s_\omega$.
Write $q_I$ for its spin readings, $K_I$ for the conditional state given all exterior readings, $\mathsf H$ for Shannon entropy and $\mathsf I$ for mutual information.
Then
\[
      V s_\omega\le\mathsf I(q_I:q_{I^c})+\E S(K_I)\le S(\rho_I).
\]
\end{lemma}
\begin{proof}
Dephasing $\mathcal D$ erases entries between distinct spin readings on $I$.
Its entropy gain equals the relative entropy $D(\rho\Vert\mathcal D\rho)$ since $\log(\mathcal D\rho)$ is block diagonal on its support.
For readings on a finite exterior set $E$, write $K_{I,E}$ for the conditional state.
Dephasing $I$ after measuring $E$ gives the gain
\[
 G_E=\mathsf H(q_I\mid q_E)-\E S(K_{I,E})
     =\mathsf H(q_I)-\mathsf I(q_I:q_E)-\E S(K_{I,E}).
\]
Forgetting outcomes commutes with $\mathcal D$ and cannot increase this gain by data processing~\cite[Theorem~5.35]{watrous}.
Thus $G_E\ge G_\varnothing=\mathsf H(q_I)-S(\rho_I)$, giving the upper bound.

Tile a larger cube by $b$ copies of $I$ and dephase them successively.
On each tile away from the boundary, measuring its translated $E$ and discarding the rest gives the same $G_E$, a lower bound on that step's gain.
The boundary fraction vanishes at fixed $E$.
The final classical entropy is at most $b\mathsf H(q_I)$ by subadditivity.
Divide the total gain by $b$ and let the cube grow to obtain $G_E\le\mathsf H(q_I)-Vs_\omega$.
As $E$ exhausts the exterior, bounded martingale convergence of the conditional entries and continuity in fixed dimension give the result.
\end{proof}

\section{Interval spectra and local coding}\label{app:spectrum}
We prove \thmref{thm:spectrum} and control the entropy cost of changing the ends of an interval.
A bound on a single label controls the largest eigenvalue, and the number of labels controls the von Neumann entropy.
Orders below one require a further estimate within each label.

\topic{The largest label probability.}
The unconditional matrix is block diagonal by label.
Each block has norm at most its trace, which equals the probability of its label.
Condition on the auxiliary bits and the initial age $k$ before folding repeated ages in Figure~\ref{fig:ages}.
Given that age, the digit word fixes the path uniquely.
The reset and continuation probabilities telescope to $r^m t_{k'}/t_k$ for final age $k'$.

Each finite digit word starting at age $k$ has $\sum_{j=1}^m d_jr^j<t_k\le1$.
Induct on the length by using $r(a_{k+1}+t_{k+1})=t_k$ for continuation and $r\le t_k$ for a possible reset.
Two words differing first at site $j$ cannot have the same sum because the smaller digit has a remaining tail of weight strictly below $r^j$.
Given the bits, the label determines this sum by conjugacy.
Thus it fixes the digits.
The stationary mass of age $k$ is $r^k t_k/M_{\rm av}$, so
\[
 \max_y \nu(L_I=y)
 \le\sum_{k\ge0}\frac{r^k t_k}{M_{\rm av}}\frac{r^m}{t_k}
 =\frac{r^m}{M_{\rm av}(1-r)} .
\]

\topic{The matching upper bound on entropy.}
Reduce $\sum_{j=0}^{m-1}u_j x^j$ modulo the monic integer polynomial $p_4$.
The four coefficients of the remainder are integers.
Evaluation at $\beta,\beta^{-1},\lambda,\bar\lambda$ is invertible by the Vandermonde determinant.
Using the real and imaginary parts at $\lambda$ for the last two real coordinates therefore gives a fixed lattice.
Their widths are $O(\beta^m),O(1),O(m),O(m)$ after moving the first site to zero.
A fixed neighborhood of this box contains disjoint balls of fixed radius about all its lattice points, giving at most $C\beta^m(m+1)^2$ points by volume.
The count coordinate adds at most $2m+1$ choices.
Consequently the label entropy is at most $m\log\beta+O(\log(m+1))$.

The rank-one conditional blocks give one eigenvalue per occupied label.
The hidden process has bounded information across the two ends of the interval.
Lemma~\ref{lem:exterior} therefore gives $\limsup_m S(\rho_m)/m\le\log\beta$.
For $1\le a\le\infty$, the lower bound on $S_\infty$ and monotonicity give the common rate.
The proof for $0<a<1$ follows in \sect{sec:series}.

\topic{Entropy at the boundary of a code.}
The following estimate controls the cost of adding or removing a bounded number of sites at the ends of an interval.
\begin{lemma}\label{lem:ancilla}
For a finite bipartite density matrix $\rho_{AB}$ with $\dim B=D$ and $0\le a\le\infty$,
\[
       |S_a(\rho_{AB})-S_a(\rho_A)|\le\log D .
\]
\end{lemma}
\begin{proof}
Schmidt decomposition of each eigenvector splits its weight $\lambda_i$ into at most $D$ ensemble weights $w_{ij}=\lambda_i p_{j|i}$ for $\rho_A$.
The weighted vectors have Gram matrix with diagonal $w$ and nonzero spectrum that of $\rho_A$.
Taking the diagonal is doubly stochastic, and equal splitting maximizes entropy, so
\[
 S_a(\rho_A)\le H_a(w)\le H_a((\lambda_i/D)_{i,1\le j\le D})
     =S_a(\rho_{AB})+\log D .
\]
Here $H_a$ is classical Rényi entropy.
Below one use concavity of $x^a$ for $a>0$ and count positive entries at zero.
For the reverse inequality purify on $ABC$ and apply the bound to $CB$, since $CB$ and $A$, and $C$ and $AB$, have identical nonzero spectra in pairs.
\end{proof}

\subsection{Small eigenvalues of a phase chain}\label{sec:series}
Averaging over exteriors can give each label a large rank.
We bound the number of eigenvalues above each exponential threshold, as required by \sect{sec:tiny}.
The proof works for the qutrits and for the larger alphabet before binary coding.
Fix the degree $n$, write $\beta=\beta_n$ and let $m$ be the length of the interval $I$.
All constants may depend on the chosen chain.

\topic{The matrix to be approximated.}
For each label $z$ pick a single reference word $u_z$ of that label.
We can use it even on exteriors where it is forbidden, since the equal-label phase difference is a function of charges and has the same cancellation for every such pair.
Use the marginal exterior measure on $t$ and form the operator from its $L^2$ space to the words of label $z$ with kernel
\[
       T_z(u,t)=\sqrt{\pi_I(u\mid t)}\,\exp[iD_I(u,u_z;t)] .
\]
The block is $T_zT_z^*$ by Eq.~\eqref{eq:condition} and its marked-letter version in \appref{app:tiles}.
We approximate this kernel by a sum of $\exp[o(m)]$ products of a word function and an exterior function, with squared Hilbert--Schmidt error at most $e^{-c m^{3/2}}$, uniformly in $z$.
All estimates below concern a fixed finite alphabet.

\topic{Conditional probabilities.}
Conditional independence across the $B$ possible Markov boundary pairs gives
\[
 \pi_I(u\mid t)=\sum_{b=1}^{B} w_b(t) f_b(u)
\]
with posterior weights $w_b$ and word laws $f_b$.
Discard weights below $2^{-m^2}$ at square-root cost $\sqrt B\,2^{-m^2/2}$.
Dyadic bins plus one discard bin give $O((m^2+1)^B)$ joint cells.

In a cell replace retained weights by bin midpoints, giving $h(u)$.
The retained sum is $h(u)(1+x)$ with $|x|\le1/3$ where $h>0$, and zero otherwise.
Taylor expansion of $\sqrt{1+x}$ to degree $m^2$ costs $O(3^{-m^2})$ uniformly.
Grouping monomials in the $B$ weights with the cell indicator gives polynomial rank.

\topic{Typical exterior sums.}
Take $1/2<\gamma<\alpha$.
Index each exterior ray outwards by $y\ge1$ and write $X_y^{\rm out}$ for its centered charges.
On both rays impose
\[
   \left|\sum_{y=1}^{h}X_y^{\rm out}\xi^y\right|\le m h^\gamma
    \qquad(h\ge1,\quad \xi=1,\lambda,\bar\lambda).
\]
The letter chain and its reverse are primitive.
Subtracting the common mass of a positive transition power bounds future effects by a geometric series.
Thus revealing one letter changes the conditional mean of each real or imaginary sum by at most a constant $A$.
For the resulting martingale differences $Z$,
\[
 \E(e^{tZ}\mid\text{past})\le\cosh(tA)\le e^{t^2A^2/2}
\]
by convexity.
Iteration and optimization give $C\exp(-c m^2 h^{2\gamma-1})$.
Summing over $h$, frequencies and rays bounds the exceptional probability by $Ce^{-cm^2}$.

\topic{Separation of the relative phase.}
Remove the part depending only on the word.
Triples with sites on both exterior rays cancel because their diameter is independent of the interior index and the word differences sum to zero against $1,\lambda^i,\bar\lambda^i$.
For a triple meeting just one ray let $y$ be the farthest exterior distance and $d'$ the greatest depth of an interior index measured from that end, starting at zero.
The kernel is $(y+1+d')^{-\alpha}$ up to $g$.
Expand each cosine into two powers, separating the interior and exterior indices.
Up to constant factors the exterior sum at $y$ has one of the forms
\[
 X_y^{\rm out}\xi^y,\qquad
 X_y^{\rm out}\xi^y\sum_{x<y}X_x^{\rm out}\eta^x,
       \qquad \xi,\eta\in\{1,\lambda,\bar\lambda\}.
\]
For the second form subtract $(y+1)^{-\alpha}$ from the kernel.
The subtraction sums to zero by the same label equalities.
At fixed $m$ replacing the diameter cutoff by a common cutoff $y\le Y$ changes only $O_m(1)$ terminal rows, costing $O_m(Y^{\gamma-\alpha})$ on this event.

For $L\le d'<2L$ with $L$ a power of two put $v=(d'-3L/2)/(L/2)$.
Then $|v|\le1$ and
\[
 (y+1+d')^{-\alpha}
 =\sum_{j\ge0}v^j\binom{-\alpha}{j}
 \frac{(L/2)^j}{(y+1+3L/2)^{\alpha+j}} .
\]
For $j\ge1$ the coefficient is bounded by $C L\,3^{-j}(y+1)^{-1-\alpha}$.
The subtracted constant coefficient satisfies this bound at $j=0$.
The second exterior form is at most $C m y^\gamma$, so these sums converge absolutely.
For the first form the unsubtracted constant term converges by summation by parts with bound $C m\sum_{y\ge1} y^{\gamma-1-\alpha}$.
The case $d'=0$ uses this last estimate or vanishes after subtraction.
Summing at most $O(m^2)$ interior terms per group and taking real and imaginary parts gives a sum of real products $f_{ji}(u)g_{ji}(t)$ with
\[
        |f_{ji}|\le1,\qquad |g_{ji}|\le C m^4 3^{-j},
        \qquad 1\le i\le C\log(m+2)
\]
at each $j\ge0$.
The cutoff comparison identifies this series almost surely with the prescribed mean-square limit on the event.

\topic{Exponentiation without an exponential rank cost.}
Take $J=O(\log(m+2))$ large enough that the bounds for $j>J$ are at most $2^{-j}$.
For $j\le J$ expand each exponential through degree $\lceil m^6\rceil$.
The real Taylor remainder is bounded by $(Cm^4)^{k+1}/(k+1)!$ at degree $k$, so the total error is at most $e^{-m^2}$ for large $m$.
The product has at most $\exp[O(\log^3(m+2))]$ terms.

For $j>J$, expand the product in powers $k_{ji}$ and keep weighted degrees $\sum j k_{ji}\le m^{3/2}$.
The absolute sum of omitted terms is at most
\[
 2^{-m^{3/2}/2}\exp\!\left(\sum_{j>J,i}2^{-j/2}\right).
\]
For $\delta=m^{-3/4}$ the number retained is bounded by
\[
 e^{\delta m^{3/2}}\prod_{j\ge1}(1-e^{-\delta j})^{-C\log(m+2)}
       =\exp[o(m)] .
\]
Indeed the logarithm of the product is at most $C\log(m+2)\sum_{k\ge1}1/(\delta k^2)$ by expanding the logarithms.
Each retained term separates the word from the exterior.
Include the exterior event indicator, the interior phase and the square-root approximation.
On the event the uniform error is $O(e^{-c m^{3/2}})$, even after summing its square over exponentially many rows.
Off the event the squared column norm of the original kernel is at most one and the approximation is zero.
This proves the claimed approximation.

\topic{Counting eigenvalues.}
The next singular value after the approximating rank is bounded by the Hilbert--Schmidt error.
Thus each block has only $\exp[o(m)]$ eigenvalues at least $e^{-mt}$ for any fixed $t>0$.
There are at most $C_n\beta^m(m+1)^{n-1}$ labels by \appref{app:degrees}.
The test in \sect{sec:tiny} gives $s_a=\log\beta$ for every $0<a<1$.
For the marked chain, Lemma~\ref{lem:ancilla} transfers the conclusion through the bounded end strips of the code in \appref{app:tiles}.

\begin{lemma}[Reversible local coding]\label{lem:recode}
Suppose a translation-equivariant map on the supported basis configurations has an inverse on its image, both given by fixed finite windows on the line and all sufficiently large rings.
Keeping the amplitudes under this relabeling preserves normalization, local convergence, purity of the limit and exact closure.
The entropy of any interval changes by $O(1)$ at every order $0\le a\le\infty$.

On $d\ge2$ symbols, for fixed $h\ge2$ there are at least $d^{(1-1/h)\ell-O_h(1)}$ words of each sufficiently large length $\ell$ with marker $0^h1$ occurring precisely at word starts under concatenation, also on rings.
\end{lemma}
\begin{proof}
For the code $C$ and its local inverse, extend both arbitrarily on invalid windows.
Use modular addition and subtraction on two registers,
\[
      (x,0)\longmapsto(x,Cx)\longmapsto
       (x-C^{-1}(Cx),Cx)=(0,Cx)
\]
on supported inputs.
Within each step distinct targets and controls on the opposite register make the gates commute.
Both conjugations and their inverses preserve locality, defining an automorphism on the line.
The unused register is in a fixed product state, so pulling observables back proves purity and the local equations.

In each step apply interior and exterior gates first, preserving the interval spectrum.
The crossing gates leave the marginal outside the two bounded end strips unchanged.
Apply Lemma~\ref{lem:ancilla} before and after each step.

Begin each word with $0^h1$, then force every $h$th remaining symbol and the last to equal one.
This leaves $(1-1/h)\ell-O_h(1)$ free symbols.
No other run of $h$ zeros occurs, even across joins.
\end{proof}

\section{Proof for the length-preserving qubit code}\label{app:tiles}
We prove \thmref{thm:tiles} by constructing the marked process before encoding it.
We check purity and the local equations for this process and then give a reversible map to qubits.

\begin{proof}[Proof of \thmref{thm:tiles}]
\topic{A larger alphabet before encoding.}
Fix an integer $K\ge5$, to be chosen sufficiently large below.
Independently of the stationary path of Figure~\ref{fig:ages}, choose a tiling of the line as follows.
At a new tile choose length $\ell=K$ or $K+1$ with equal probabilities and then choose a word $b$ uniformly from
\[
    \mathcal B_\ell=\{b\in\{0,1\}^\ell:\textstyle\sum_i b_i\le5\}.
\]
The marked tile state $Y_j=(\ell,b,o)$ includes the offset $o$ of site $j$ from the left endpoint.
Increase $o$ from zero through $\ell-1$ and then choose a fresh tile independently.
This chain is irreducible and a specified length-$K$ tile at offset zero admits returns at times $K$ and $2K+1$.
Use its stationary law.
The letter at site $j$ consists of the digit edge and $Y_j$.
Write $d_j$ for the emitted digit, $b_j$ for the bit at the current offset and $q_j=d_j+b_j$ for the charge.
We retain the whole letter even when different letters give the same charge.

The transition matrix $P$ on letters is primitive since both independent chains are primitive.
On an $N$-site ring, give a word $a$ probability
\[
       \nu_N(a)=\frac{\prod_{j\bmod N}P_{a_j a_{j+1}}}{\Tr P^N}.
\]
This prescription includes all closed paths and works for all sufficiently large $N$.
It converges locally to the stationary law $\nu$.
Use amplitude $\sqrt{\nu_N(a)}\,e^{i\Phi_N(q)}$, with the phase of Eq.~\eqref{eq:amp} and the new centering $X_j=q_j-\E_\nu q_0$.
Use the two sums $L_I$ of the charges as the label of a word of letters.

\lead{The record test}
We show that the intersection $\mathcal F$ of the completed record fields of \thmref{thm:purity} is trivial.
The records contain the full exterior letters and the charge label on the interval.
The intersection is translation invariant as a field because shifts multiply the weighted sum by a known power of $\lambda$.

\topic{Independence from the marked tiling.}
Given the tiling $Y$ and exterior edges, the path on $m$ sites is a Markov bridge.
Telescoping as in \sect{sec:spectral} bounds each bridge probability by $C\beta^{-m}$ since primitivity bounds all positive transition-power entries away from zero.
Subtracting the known bits, the strict suffix bound recovers the digit word and hence the path from its starting vertex.
The same mass bound holds before and after averaging, with at most $C\beta^m(m+1)^3$ labels.

The information between $Y_I$ and its exterior is bounded by the entropy of two endpoint states.
The digit edges are independent of $Y$.
Write $\mathsf H$ for Shannon entropy, $\mathsf I$ for mutual information and $T$ for the exterior letters.
The chain rule gives
\[
 \mathsf I(Y_I:\mathcal F)
 \le \mathsf I(Y_I:T,L_I)
 \le O_K(1)+\mathsf H(L_I)-\mathsf H(L_I\mid Y,T)
 =O_K(\log(m+1)).
\]
Lemma~\ref{lem:remove} now gives invariance under all finite word replacements at fixed lengths.
The bounded tile size ensures that the representative of a changed record sees all copies of each affected word once the interval is large enough.

\topic{Removing the remaining variables.}
Deletions and additions generate finite word changes.
Given path and partition, conditional independence and the tail law thus remove the words.
Enlarge two fillings with common exterior to common tile boundaries.
Prescribing empty words on both fillings has positive probability and gives identical charges, hence identical records.
For almost every digit path $f$ therefore depends on the partition only through its two-sided tail.
This is trivial by uniform bridge convergence of the primitive length and offset chain.

Between two visits to vertex zero erase the last digit one and follow zero loops.
Only that digit changes, since every source of a one admits a reset.
Compensate by a singleton there on the smaller side, with all other affected words empty.
Equality of charges preserves $f$.
Iteration reduces every such bridge to zero loops.
Almost surely visits to zero bracket every fixed interval, so $f$ belongs to the trivial two-sided tail of the primitive edge chain.

\lead{The local equations and the phase test}
\topic{Phase estimates for the new law.}
Use Eq.~\eqref{eq:condition} on the augmented letters, with $\pi_I$ the Markov bridge given the two neighboring letters.
We justify the formula including its zero entries.
For the stationary row vector $\pi$, primitivity gives $P^n=\one\pi+O_K(\gamma^n)$ entrywise for $0<\gamma<1$.
In the cyclic trace insert the diagonal matrix of centered charges twice, at separation $d$.
The term using $\one\pi$ twice vanishes, so $|\E_{\nu_N}X_jX_{j+d}|$ is bounded by $C_K(\gamma^d+\gamma^{N-d})$.
This proves the uniform quadratic moment bound of \appref{app:limits} by summing the absolute row values.
The line bound follows on taking the limit.

For equal labels the leading term cancels, leaving coefficients $O_I(n^{-1-\alpha})$ for $X_xX_y$ at scale $n$.
In each of $O(n)$ rows use $|X_x|\le2$ and the moment bound in $y$.
Including the exceptional cutoff rows of \appref{app:limits} gives a dyadic $L^2$ bound $O_{I,K}(n^{1/2-\alpha})$.

For arbitrary labels a finite exterior bit change leaves at most one free index, so the same moment bound gives a convergent $L^2$ tail.
Both estimates allow formal inadmissible insertions.

\topic{One exchange per tile.}
For label difference $(h,k)\ne0$ use the windows of \appref{app:phase} starting at $n,2n$ of length $\lfloor\delta n^\alpha\rfloor$.
For the coefficient $K_{xy}$ of $X_xX_y$, the geometric sums there give limiting mean square $|h|^2+k^2/2$ for $K_{xy}/J_{R(0,x,y)}$.
Dropping incomplete tiles costs at most $2(K+1)$ sites per window and $o(1)$ in the sum of squares, since $K_{xy}^2=O(n^{-2\alpha})$.

Maximize the sum $V$ of squared coefficients by choosing one site per full tile, breaking ties lexicographically.
Uniform independent choices retain at least $(K+1)^{-2}$ of the sum in expectation.
Hence $c_K\delta^2\le V\le C_K\delta^2$ uniformly in the partition for large $n$, with constants also depending on the words and phase parameters.

On each selected tile exchange the empty word and the singleton at the selected position, fixing all other words.
Only one charge changes, although the entire marked word is updated.
The exchanges preserve the law conditional on the partition and path.
The changes $\eta_x$ in the charges are independent on these tiles, centered, bounded by one and have variance $2/|\mathcal B_{\ell}|$.
Let $T_A,T_B$ act on the respective windows.
The mixed increment of the relative phase is exactly $\Xi_n=\sum_{x,y}K_{xy}\eta_x\eta_y$ over the selected pairs.
As in \appref{app:phase}, conditionally also on the unselected words,
\[
 \E\Xi_n^2\ge c'_K\delta^2,\qquad
 \E\Xi_n^4\le9V^2,\qquad
 \E(1-\cos\Xi_n)\ge c'_K\delta^2/2-9C_K^2\delta^4/24 .
\]
Fix $\delta$ small enough that this is positive.

\topic{Vanishing and purity.}
Take a weak limit $F$ against exterior cylinders as in \appref{app:phase}.
Transpose two possible words of a remote tile of prescribed length and location, acting trivially if absent.
This preserves cyclic weights, so Lemma~\ref{lem:pass} with $w=1$ gives
\[
 F(Tt)=e^{i\Delta_T(t)}F(t).
\]
Transpositions generate the permutations of the allowed words.
Given the partition, path and central tiles, this invariance makes $\{|F|>0\}$ a tail event for independent remote words.
Its conditional probability is zero or one.
On the event, composing exchanges for $F/|F|$ gives the four-factor product $e^{i\Xi_n}$, since the partition determining the exchanges stays fixed.
Cylinder approximation forces convergence to one in mean, contradicting the conditional estimate if the event has positive probability.
Thus $F=0$, also with the square-root bridge weights, which depend only on adjacent letters.

For the second test of \thmref{thm:purity}, apply the local change argument of \appref{app:density} to unequal labels.
Specify $u$ on $I$ and the two neighboring letters permitting both insertions.
These cylinders cover the admissible support.
Prescribing the original remote tile fixes the label shift, and the exchange preserves its uniform law.
The mean-square estimates above therefore make the normalized ratio $a_T$ constant for each starting tile word wherever the modulus is positive.
Disjoint exchanges preserve these words, so the constants cancel and the same mixed increment rules out positive modulus.

Each occupied label gives a rank-one conditional block and each unconditional block has trace at most $C\beta^{-m}$.
The classical information across the two ends is bounded by the entropy of the adjacent Markov states.
The conditional entropy is at most $\log(C\beta^m(m+1)^3)$ by the label count.
Thus Lemma~\ref{lem:exterior} gives the upper density $\log\beta$ and the block norm bound gives the matching lower density at order infinity.
The argument of \sect{sec:series} applies to the primitive letter chain and gives the same density below one.

\lead{A reversible binary code}
Telescoping the path probabilities from each initial vertex and counting auxiliary words bounds the number of tile contents by $C\beta^\ell(\ell+1)^5$.
Use the marker construction of Lemma~\ref{lem:recode} with $d=2$ and $2^{1-1/h}>\beta$.
For large $K$ both lengths admit injections.
Order contents by starting vertex, digit word and auxiliary word, then assign the first available codewords lexicographically.

The current and next tile starts determine the length and offset, and the intervening code gives all edges and the entire auxiliary word.
Both the code and its inverse on valid strings use radius at most $2(K+1)+h$ and commute with translations.
The ring vector assigns each encoded word its original amplitude and all unused words zero.
The injection preserves normalization.

Lemma~\ref{lem:recode} now transfers the state, the local equations and all the densities.
At order infinity its bounded entropy cost multiplies the norm estimate by at most a constant.
\end{proof}

\section{Coupling parallel lines}\label{app:coupled}
We prove \thmref{thm:coupled} for the transverse phase in Eq.~\eqref{eq:coupled}.
First we control observables and entropy and then use correlations to recover the transverse couplings.
For the additional assertion about the cut we use Corollary~\ref{cor:cuts}.

\topic{Purity and entropy.}
Before coupling the lines, any component of a mixture must have the same pure marginal on each line.
Conditioning on any measurement outcome of positive probability on the other lines leaves that marginal fixed by purity.
This forces factorization on every finite set of lines and hence global purity.
The cube of side $m$ has matrix $\rho_m^{\otimes m^{D-1}}$.
Dividing its entropy $m^{D-1}S_a(\rho_m)$ by $m^D$ gives $S_a(\rho_m)/m$.
Local expectations factor on products of line observables, which span every local algebra.

\topic{Local equations and the cut.}
Denote the uncoupled state by $\omega_0$ and the diagonal observable with value $q_{j,u}$ by $Q_{j,u}$.
The phase gates commute.
Only edges meeting the support $B$ of a local operator $O$ enter its conjugation.
Omitting the terms with $\|r\|_\infty\ge M$ incurs an operator norm error of at most
\[
             16|B|\,\|O\|\sum_{\|r\|_\infty\ge M}|\kappa_r|.
\]
Each displacement contributes at most $2|B|$ edges of charge-product norm four.
Conjugation costs at most twice the generator norm times $\|O\|$.
Evaluate at fixed cutoff by \thmref{thm:local}, then use the uniform tail estimate.

The limit extends by isometry from local operators, with inverse given by $-\kappa$.
This automorphism preserves purity.
Both maps preserve each side of the first cut, leaving the weakly closed half-space algebras unchanged in the precomposed representation.
This gives no duality claim for other cuts.

The next lemma also applies to the strong limits in \appref{app:robust}.
Call interval labels stable if a matrix entry between words of different labels vanishes even after appending identical exterior words on the left and right.

\begin{lemma}[Entropy under diagonal coupling]\label{lem:stable}
Let the uncoupled state be a product of identical translation-invariant lines of density $s_1=s$ with stable labels of maximal probability $\exp[-s\ell+o(\ell)]$ or less at length $\ell$.
Suppose translation-invariant commuting diagonal phases of increasing cutoff have a local limit, and the states retaining only terms beyond cutoff $K$ converge locally to the uncoupled state as $K\to\infty$.
If each finite cutoff has finite range, the resulting densities are $s_a=s$ for $1\le a\le\infty$ on cubes and on their images under fixed integer matrices of determinant $\pm1$.
\end{lemma}
\begin{proof}
At finite cutoff insert the spin basis on the exterior sites involved, completing each line to an interval.
Every term uses the same exterior word on the two sides of a matrix entry.
Distinct lists of line labels therefore give orthogonal blocks, also in the limit.
Their traces still factor over lines because diagonal phases leave all probabilities fixed.
For the box $B$ the largest block trace bounds the largest eigenvalue.
There are $O(m^{D-1})$ nonempty slices, each an interval by convexity.
Their lengths $\ell_i$ sum to $m^D$, so
\[
 \log\|\rho_B\|\le -s m^D+\sum_i o(\ell_i)
 \le -s m^D+\epsilon m^D+O_\epsilon(m^{D-1})
\]
for every $\epsilon>0$, by bounding the error on short slices by a constant.

Let $\omega_{>K}$ retain only terms beyond $K$.
The omitted finite-range phases act last.
Interior and exterior gates preserve the spectrum, and gates crossing the boundary cost $O_K(m^{D-1})$ in entropy by removing and restoring the inner strip (Lemma~\ref{lem:ancilla}).
Tile $B$ from within by cubes of fixed side $L$, missing at most $O_L(m^{D-1})$ sites along its faces.
Subadditivity gives
\[
 \limsup_m |B|^{-1}S(\rho_B)
 \le L^{-D}S((\omega_{>K})_{B_L})
 \xrightarrow[K\to\infty]{} L^{-D}S((\omega_0)_{B_L}).
\]
Let $L\to\infty$ and use $S_\infty\le S_a\le S_1$.
\end{proof}

For Eq.~\eqref{eq:coupled} the two sums are stable.
Padding shifts both ordinary sums equally and multiplies the weighted difference by a nonzero power.
The tail estimate above and \thmref{thm:spectrum} apply, giving $\|\rho_{B_m}\|\le(C\beta^{-m})^{m^{D-1}}$.

\topic{Recovering transverse couplings.}
Choose a Hermitian local operator $A$ on line zero such that the finitely supported vector $v_j=i\omega_0([A,Q_{j,0}])$ is nonzero.
Such an $A$ exists.
Otherwise the state would commute in expectation with $Q_{0,0}$ and, by polynomial expansion, its spectral projections.
A projection $P$ of probability strictly between zero and one exists because the independent bit has both outcomes.
Then the two conditional functionals from $P$ and $1-P$ would decompose the pure line state, since all cross terms have zero mean.

For $r\in\mathcal R$ put $B_r=\sum_j v_j Q_{j,r}$ and
\[
   F_r(\kappa)=\omega_\kappa(AB_r)-\omega_\kappa(A)\omega_\kappa(B_r).
\]
If $\kappa_r=0$, the conjugated $A$ is independent of line $r$ and $B_r$ is unchanged, so $F_r=0$.
At zero coupling only the edges from line zero to line $r$ contribute to the derivative of the covariance.
The edges to line $-r$ cancel by independence.
Thus
\[
  \partial_r F_r(0)
  =\sum_j v_j\,{\rm Cov}_{\omega_0}(Q_{j,r},B_r)
  ={\rm Var}_{\omega_0}(B_r)=:a_0
  \ge\theta(1-\theta)\sum_j v_j^2>0 .
\]
For a direction $h$, the generator on the edges incident to $A$ has norm at most $8|\operatorname{supp} A|\|h\|_1$.
Two commutators therefore bound the second derivative of every $F_r$ in directions $h,k$ by $C_1\|h\|_1\|k\|_1$, uniformly in $r$ because $\|B_r\|$ is uniformly bounded.
Integrating $\partial_r F_r$ from zero in the $r$ coordinate gives $F_r(\kappa)=\kappa_r D_r(\kappa)$, where $D_r(0)=a_0$ and all $D_r$ are $C_1$-Lipschitz.
For $\|\kappa\|_1,\|\eta\|_1\le\epsilon$ split the difference using $(\kappa_r-\eta_r)D_r(\kappa)+\eta_r[D_r(\kappa)-D_r(\eta)]$.
Summing gives
\[
 (a_0-2C_1\epsilon)\|\kappa-\eta\|_1
 \le\|F(\kappa)-F(\eta)\|_1
 \le(a_0+2C_1\epsilon)\|\kappa-\eta\|_1.
\]
Choose $2C_1\epsilon<a_0$.
Each nonzero coupling is then detectable and the full sequence is uniquely determined.

\topic{Ruling out products over slabs.}
The preceding covariances give nonzero correlations at unbounded separation along every transverse coordinate axis under the stated hypothesis.
We also need this property along the first axis.
The diagonal observables $Y_j=Q_{j,0}-\theta\one$ have conditional means $d_j$ given the digits and conditionally independent outcomes at distinct sites.
Consequently for $n\ge1$ the covariance
\[
 c_n={\rm Cov}_{\omega_\kappa}(Y_0Y_1,Y_{1+n})
     ={\rm Cov}(d_0d_1,d_{1+n})
\]
is independent of $\kappa$.
The word $11$ occurs with positive probability but $111$ never occurs, so $c_1<0$.
Let $P$ be the four-state transition matrix in Figure~\ref{fig:ages} and $E$ the matrix of transitions emitting one, with their probabilities.
For stationary row $\sigma$,
\[
 c_n=\sigma E^2P^{n-1}E\one-(\sigma E^2\one)(\sigma E\one).
\]
The matrix $P$ is invertible.
In its determinant the only nonzero permutation uses the transitions $0\to0$, $1\to2$, $2\to3$ and $3\to1$.
The constant sequence and the matrix powers satisfy the recurrence from the characteristic polynomial of $P$, since one is an eigenvalue.
Its nonzero constant coefficient permits backward recursion, so $c_1\ne0$ excludes eventual vanishing.

A partition into parallel slabs of bounded width groups sites by intervals of uniformly bounded length in the coordinate $x\cdot v$ for a fixed unit vector $v$.
A bounded-depth circuit with bounded gate diameter enlarges the support of each observable by a bounded distance.
Observables sufficiently far apart in that coordinate then depend on disjoint groups of input slabs and have zero connected expectation in the output.
At least one coordinate axis has nonzero projection on $v$.
The correlations along that axis contradict this factorization.
For example $\kappa_r=\epsilon'2^{-\|r\|_1}$ with sufficiently small $\epsilon'>0$ meets all the conditions.

The construction retains the first axis and the separate charge symmetry of each line.
It is a norm limit on local observables of finite-range conjugations.
The exact circuit obstruction alone gives no quantitative bound on approximation.
We obtain one next for a different choice of interactions.

\section{Distant measurements and circuit preparation}\label{app:robust}
Tiling gives the necessary condition in \thmref{thm:profile}.
A single construction proves sufficiency for both types of line.
The circuit test needs an additional variance estimate.

\begin{proof}[Necessity in \thmref{thm:profile}]

\topic{An upper bound from tiling.}
Write $e_m=S(\rho_{B_m})/m^D$.
Choose an integer $b$ with $2^b>64D$.
For $2^{j-1}\le m\le2^j$ and $j\ge b$, embed $B_m$ in $B_{2^j}$ and tile the latter by cubes of side $2^{j-b}$.
Their diameter is less than $m/(32\sqrt D)$, so no tile meets both regions in the definition of $\mathcal I_m(\rho)$.
The relative entropy of the large cube state with respect to the product of its tile marginals is $2^{jD}(e_{2^{j-b}}-e_{2^j})$.
After restriction to the two regions the reference state is a product across them.
Relative entropy to any product state is mutual information plus the two marginal relative entropies, by expanding the logarithm.
Data processing therefore gives
\[
 \max_{2^{j-1}\le m\le2^j}\frac{\mathcal I_m(\rho)}{m^D}
       \le 2^D(e_{2^{j-b}}-e_{2^j}).
\]
Summing telescopes to a bound of $2^D b\log d$ for $j\ge b$.
The finitely many smaller scales do not affect convergence.

\end{proof}

\topic{Two inputs for the same test.}
Use normalized translation-invariant ring vectors converging locally to a pure line state $\omega_{\rm line}$ with exact closure.
Work before the final reversible code.
In addition to stable labels as in Lemma~\ref{lem:stable}, we need a bounded diagonal one-site observable $Q$ of positive variance.
For any uniformly bounded real weights $w_j$ on $L$ sites of an interval of length $L$, require
\begin{equation}\label{eq:gridmoment}
 \log\E\exp\!\left(t\sum_j w_j(Q_j-\E Q_j)\right)\le C L t^2
 \qquad (|t|\le1),
\end{equation}
where $C$ may depend on the weight bound and the line.

\emph{Phase chains.}
Use the two sums and the charge $Q_j=q_j$ on qutrits or on the augmented chain in \appref{app:tiles}.
The label estimate is $C_n\beta_n^{-L}$ with a further code-dependent constant for the augmented chain.
The independent bit, or the choice of the empty word and singletons on each tile, gives positive variance.
Reveal the primitive finite-state chain of digit edges and bits or marked tiles one letter at a time.
For transition matrix $P$, two possible revelations change the conditional mean of the weighted sum by at most
\[
 2\|w\|_\infty\|Q\|\sum_{j\ge0}\max_{x,y}\|P^j(x,\cdot)-P^j(y,\cdot)\|_{\rm TV}<\infty .
\]
Here total variation is half the sum of absolute differences.
A positive power of $P$ contracts it geometrically by subtracting the common row mass.
Each conditional mean increment is thus centered and bounded by a fixed $C_0$.
The chord of the exponential gives conditional moment at most $\cosh(t C_0)\le e^{t^2 C_0^2/2}$.
Iteration proves \eqref{eq:gridmoment}.

\emph{Hopping chains.}
For $q$ uniform internal states the ordered list is stable by Eq.~\eqref{eq:sector}, since a common prefix and suffix cancel.
With $N_L$ occupied sites the largest list probability is at most $\E q^{-N_L}\le\exp[-Lp\log q+O_q(\log(L+1))]$ by the count estimate in \sect{sec:ordered}.
For the two uniform hopping registers with irrational fillings in \appref{app:placement}, record the counts $k_\ell$ of starts and the two ordered lists on the registers.
If the counts differ, Eq.~\eqref{eq:placing} still separates them after padding.
For equal counts the appended lists agree on each side.
Conditional on the marks, the two register chains are independent, so the probability of any fixed label is at most
\[
 \prod_{\ell=K,K+1}\exp[-k_\ell\ell s+O_K(\log(L+1))]
       =\exp[-Ls+O_K(\log(L+1))].
\]
Here $|\sum_\ell\ell k_\ell-L|\le2(K+1)$.
Take $Q$ equal to $1,-1$ on two occupied internal states of one type and zero otherwise.
Its variance is positive.
Given marks and occupations, the occupied registers have independent uniform internal readings, so the same chord bound gives \eqref{eq:gridmoment}.

\begin{proof}[Proof of \thmref{thm:robust} and sufficiency in \thmref{thm:profile}]
\topic{A phase with square-summable coefficients.}
Write $Z_{j,u}=Q_{j,u}-Q_{j+1,u}$.
At scale $k\ge2$ put $n=2^k$.
Use the transverse displacements and longitudinal shifts
\[
 (r,\tau(r))=(n e_i,0)\quad (2\le i\le D),\qquad ((n+1)e_2,n+1),
\]
where $e_i$ are the coordinate vectors.
Their transverse parts are distinct even up to sign.
Give each of these $D$ displacements the positive coefficient $\kappa_r=\delta a_k$, where
\[
 a_k^2=k^{-2}+\frac1{k(\log k)^2}
       +\max_{4\cdot2^k\le m<8\cdot2^k}\frac{h(m)}{m^D}.
\]
Then $\sum_k a_k^2<\infty$.
The one-pair estimate below fixes $\delta>0$.
Multiply the line amplitudes on the torus by
\[
 U_M=\exp\!\left(i\sum_{j,u}\sum_{\max(\|r\|_\infty,|\tau(r)|)<M}
      \kappa_r Z_{j,u} Z_{j+\tau(r),u+r}\right)
\]
with the cutoff convention of Eq.~\eqref{eq:coupled}.
Each difference is centered even on finite rings.

\topic{Purity in the limit.}
Use the irreducible cyclic representation $(\pi,\mathcal H,\Omega)$ of the product of lines.
For a matrix unit $E$ on a fixed set $F$, $U_M^* E U_M=E D_M$ with $D_M$ a diagonal unitary outside $F$ given by the difference of the two phase arguments.
Only gates meeting $F$ enter, so the formula also defines conjugation at finite cutoff on the infinite lattice.
For sufficiently large $M$ the added terms up to $M'>M$ meet $F$ at just one end.
The change of a difference $Z$ there is a scalar because $Q$ enters linearly.
Group the remaining centered terms by remote line.
Each such line receives only $O_F(1)$ terms, since each signed transverse displacement occurs once.
Independence across lines and $|e^{it}-1|\le|t|$ give
\begin{equation}\label{eq:strongtail}
 \|(D_{M'}-D_M)\Omega\|^2\le C_F\sum_{r\ {\rm added}}|\kappa_r|^2 .
\end{equation}
We suppress $\pi$ on diagonal factors.
The estimate also holds for adjoints and uniformly on tori because the cutoff prevents identifications.

For local $Y$ the far part $D_M^*D_{M'}$ commutes with $\pi(Y)$ once $M$ is large enough.
Thus the squared bound on $\pi(Y)\Omega$ gains at most $\|Y\|^2$.
Density and uniform boundedness give strong convergence of both factors and adjoints to a unitary $D_E$ and its adjoint.
Products pass to the limit, so $\pi_\kappa(E)=\pi(E)D_E$ defines a representation by extension from local matrices.
It agrees with $\pi$ on the diagonal algebra.
Its weak closure contains $D_E$, hence $\pi(E)=\pi_\kappa(E)D_E^*$ for every matrix unit.
It is therefore all of $\mathcal B(\mathcal H)$.
The vector state of $\Omega$ is pure.

Take the torus limit at fixed cutoff and then use \eqref{eq:strongtail}.
This proves translation invariance and exact local equations with norm rate zero, with coefficients given as input.
The same estimate for the phase beyond $M$ gives local convergence to the product as $M\to\infty$.
Lemma~\ref{lem:stable} now yields the densities.
The final length-preserving codes of Appendices~\ref{app:tiles} and~\ref{app:placement} act on legal words, which diagonal gates preserve.
Their bounded-range reversible layers leave the discarded registers in a fixed product state.
They preserve purity and local equations and cost only $O(m^{D-1})$ in entropy by Lemma~\ref{lem:ancilla}.
Appending those registers and inverting the layers on the measurement supports recovers the original outcomes with bounded support growth.

\topic{The response of one pair.}
Positive variance of $Q$ and the spectral projection argument in \appref{app:coupled} give a local Hermitian $A$ with $i\omega_0([A,Q_0])\ne0$ on one line.
Then $v_j=i\omega_0([A,Z_j])$ is a nonzero first difference of a finitely supported sequence.
Let $B=\sum_j v_j Z_j$.
It is centered and $\omega_0(B^2)>0$ since $i\omega_0([A,B])=\sum_j v_j^2>0$.
Place $A$ on line zero and translate $B$ by $(\tau(r),r)$ to $B_r$.

Vary one coefficient independently of all others at its scale.
Set $\lambda_r=0$ and $\lambda_{r'}=\kappa_{r'}$ otherwise.
At $\lambda$ the conjugated $A$ omits the target line, so $\omega_\lambda(AB_r)=0$.
Differentiating at a finite cutoff containing $r$ gives
\[
 \partial_r\omega_\lambda(AB_r)
 =\sum_j i\omega_\lambda([A,Z_{j,0}])\,\omega_{\rm line}(Z_j B)
 =\omega_0(B^2)+O(\|\lambda\|_2).
\]
Indeed the edges to the opposite line leave the target centered, and the other phases on $A$ omit the target.
The last estimate follows as in \eqref{eq:strongtail} from zero cutoff, since each other displacement reaches a different line on either side of the source.
Only a bounded number of gates of coefficient $\kappa_r$ meet $A$, so two commutators bound the second derivative uniformly.
Taylor expansion followed by the cutoff limit gives $\omega_\kappa(AB_r)\ge c_0 a_k$ for small enough fixed $\delta$, uniformly in $r$.

\topic{Two separated groups of measurements.}
For large $m$ take $m/8<n\le m/4$ dyadic.
Given any unit vector $\xi$, one of $e_2,\ldots,e_D,e_1+e_2$ has absolute scalar product with $\xi$ at least $1/(2\sqrt D)$.
This follows from $\max_i|\xi_i|\ge1/\sqrt D$ and $\xi_1=(\xi_1+\xi_2)-\xi_2$.
Choose the corresponding displacement above.
Its projection in absolute value is at least $m/(16\sqrt D)$.

Translate a cube $U$ of side $l=\lfloor m/(128D)\rfloor$ by the chosen displacement to obtain $W$.
Both fit in $B_m$ since each component has size at most $m/4+1$.
Their projected gap is at least $m/(16\sqrt D)-\sqrt D l>m/(32\sqrt D)$.

Place copies $A_i,B_i$ of $A,B_r$ on corresponding grids with fixed face margins and spacing exceeding the decoded support diameter.
Using all grid points gives $N\asymp m^D$ pairs on $J\asymp m^{D-1}$ transverse positions, $O(m)$ per position.
The transverse displacement exceeds $l$, so groups use disjoint lines with disjoint supports along each line.

\topic{Information from the mean.}
Let $\mathcal P$ be the joint law of the grid outcomes $X=(x_i),Y=(y_i)$ and let $\mathcal P_*=\mathcal P_U\otimes\mathcal P_W$ be the product of their marginals.
For $T=\sum_i x_i y_i$ we have $\E_{\mathcal P} T\ge c_0 N a_k$.
Under $\mathcal P_*$ condition on $X$.
The diagonal readings on the second grid have the original independent line laws.
On each line $T$ uses centered charges with bounded coefficients because $B$ is a fixed finite sum of differences.
The line lengths including gaps sum to $O(N)$.
Equation~\eqref{eq:gridmoment} gives $\log\E_{\mathcal P_*} e^{tT}\le C N t^2$ for $|t|\le1$.
Nonnegativity of the relative entropy to the probability proportional to $e^{tT}\mathcal P_*$ now gives
\[
 I(X:Y)\ge t\E_{\mathcal P} T-\log\E_{\mathcal P_*}e^{tT}
 \ge c N a_k^2
 \ge c'\left(h(m)+\frac{m^D}{\log m\,(\log\log m)^2}\right)
\]
by taking $t=c_0a_k/(2C)$, since $4\cdot2^k\le m<8\cdot2^k$.
No variance bound under the joint law enters this estimate.

\topic{The entropy above the volume term.}
Take the unshifted displacement $2^k e_2$.
Place the two grids across the common face of two adjacent cubes of side $m$ in the tiling of $B_{2m}$, keeping one grid in each cube.
Their side $l$ fits on each side of the face because $2^k>m/8$.
The total entropy deficit of the tiling bounds their mutual information, as in the first step.
Thus $e_m-e_{2m}\ge c_5 a_k^2$.
Doubling $m$ increases $k$ by one.
Summation and the integral test give
\[
 e_m-s\ge c_5\sum_{p\ge k}a_p^2
 \ge c_5\sum_{p\ge k}\frac{1}{p(\log p)^2}
 \ge \frac{c_5}{\log k}.
\]

For the two limits in \sect{sec:robust}, take strictly increasing $k_j\ge2$ with $(1+f(m))/m^D\le j^{-6}$ for all $m\ge m_j=2^{k_j+2}$.
Use $h(m_j)=m_j^D j^{-4}$ and $h=0$ elsewhere.
The dyadic sum converges and $\mathcal I_{m_j}\ge c m_j^D j^{-4}$.
Throughout $m_j\le m<m_{j+1}$ the tail for $e_m-s$ contains the terms $i^{-4}$ for $i\ge j+1$, giving at least a constant times $j^{-3}$.
This proves both limits.
The coefficients are fixed before any measurement and need not be computable for arbitrary $h$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:input}]
We need a test with small error for the joint law as well as for the product.
Let $J\asymp m^{D-1}$ be the number of pairs at one longitudinal grid coordinate.
For the event $E=\{T/N\ge c_0a_k/2\}$ we claim
\begin{equation}\label{eq:gridtest}
 \mathcal P(E^c)\le\frac{C(1+\log m)}{J a_k^2},\qquad
 \mathcal P_*(E)\le e^{-L_m},\qquad L_m=c_1 N a_k^2 .
\end{equation}
The second bound follows by the exponential moment above with $t=c_0 a_k/(4C)$ for a suitable $c_1>0$.

\topic{Concentration under the joint law.}
Conjugate the slice average back to the product of lines at finite cutoff and denote it by $H$.
For each line $u$ let $H^{(u)}$ omit that line.
Projecting each line onto its state vector gives commuting projections whose product fixes just the product vector.
The complement of their product is bounded by the sum of their complements.
The complement at $u$ kills $H^{(u)}\Omega$, so $\operatorname{Var}(H)\le\sum_u\|H-H^{(u)}\|^2$.
Drop pairs on the omitted line and delete incident gates in other conjugations.
The second readings are diagonal, and only a bounded number of deleted gates per first reading matter.
For the distinct source positions $u_i$, extend $|\kappa|$ evenly with zero at zero to get
\[
 \|H-H^{(u)}\|\le\frac{C}{J}\sum_{i=1}^J
   \big(\one_{u=u_i}+\one_{u=u_i+r}+|\kappa_{u-u_i}|\big).
\]
For scales $2^k\le8m$ the $\ell^1$ norm of the coefficients is $O(\sqrt{1+\log m})$ by Cauchy--Schwarz.
Each shift of the source indicator has $\ell^2$ norm $\sqrt J$.
Above $8m$, translates from distinct scales are disjoint because successive radii differ by at least $2^k-1$ in the maximum norm.
Within a scale there are at most $2D$ shifts, so the squared norm of the far sum is $O_D(J\sum_r|\kappa_r|^2)$.
This gives variance $O((1+\log m)/J)$ uniformly in the cutoff.
Pass to the limit at fixed $m$ and average over slices by convexity of the square.
Chebyshev's inequality proves the first bound in \eqref{eq:gridtest}, which tends to zero since $a_k\ge1/k$.

\topic{Competing marginals.}
Apply the two grid measurements to the competing output and call their law $\mathcal Q$.
Their backward supports are disjoint at every layer by the projected gap.
The input-to-measurement channel therefore factors into two local channels on $U^-,W^-$.
Data processing gives $I_{\mathcal Q}(X:Y)\le I_{\rm in}(U^-:W^-)$.

To use \eqref{eq:gridtest} with different marginals, remove outcomes in either group for which the competing marginal exceeds the target marginal by a factor greater than $e^{\sqrt{L_m}}$.
This removes probability at most $2e^{-\sqrt{L_m}}$ under $\mathcal P$.
On the remaining part $E'$ of $E$,
\[
 \mathcal P(E')=1-o(1),\qquad
 (\mathcal Q_U\otimes\mathcal Q_W)(E')\le e^{-L_m+2\sqrt{L_m}} .
\]
The binary relative entropy bound yields
\[
 \mathcal Q(E')\le
 \frac{I_{\rm in}(U^-:W^-)+\log 2}{L_m-2\sqrt{L_m}}=o(1),
\]
since $L_m=c_1Na_k^2\ge c_\gamma m^D/(\log m)^\gamma$ for the chosen $\gamma>1$.
Their difference in event probabilities bounds the trace distance from below.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:periodic} and Corollary~\ref{cor:cells}]
A cell translation induces a translation on each copy.
On periodic approximants use the quotient by $LT\Z^D$ for a common period $L$, preserved by each integer change of coordinates in the lattice basis.
The product is pure by the argument in \appref{app:coupled}.
Only gates meeting a local observable enter its conjugation and reversing them gives the inverse.
Thus purity and the local equations persist.
In copy $j$ the cell box pulls back to $M_j^{-1}B_m$.
Apply Lemma~\ref{lem:stable}, add the entropies and allow $O(m^{D-1})$ for the codes and gates by Lemma~\ref{lem:ancilla}.
Lemma~\ref{lem:optimal} gives the projection exponent.

In copy zero set $F=TM_0$.
A translated coordinate cube of side $\lfloor\alpha m\rfloor$ fits with a fixed margin for small fixed $\alpha>0$, by rounding the preimage of the box center and taking $2\alpha\|M_0\|_{\infty\to\infty}<1$.
For physical normal $v$ use $F^\mathsf{T}v/\|F^\mathsf{T}v\|$ in the grid construction.
The physical gap gains a factor $\|F^\mathsf{T}v\|$ bounded below by the least singular value.
Undoing the gates on the measurement supports reduces the gap by at most a constant.
The logarithmic bounds persist, and the backward supports still meet disjoint slabs, so \eqref{eq:gridtest} and the competing marginal argument apply.
For necessity group each cell into one $d^b$-level site.
A tile of side $L$ has physical diameter at most $\|T\|\sqrt D L+\max_{i,j}\|t_i-t_j\|$.
A sufficiently fine fixed dyadic subdivision thus gives the same telescoping bound for any fixed positive gap fraction at all large sizes.

\topic{Rotations and correlations.}
Set $u=(1,0)$, $v=(1/2,\sqrt3/2)$ and $T=(u,v)$.
Use offsets $0,(u+v)/3$ for the honeycomb and $0,u/2,v/2$ for kagome.
Rotation $g$ by $2\pi/b$ about their mean cycles the offsets.
Its linear part takes the basis to $(-u,-v)$ or $(v-u,-u)$ respectively.
Use embeddings $g^j T$.
On each bond or triangle $f$ specified in \sect{sec:periodic} apply $\exp(i\eta\prod_{x\in f}P_x)$ for a one-site diagonal projection $P$ with mean $0<p<1$.
Positive density guarantees such a projection.
This family respects $g$, and each $f$ meets every sublattice once.

Choose distinct sublattices $A,B$ in common cell coordinates.
By the spectral projection argument in \appref{app:coupled}, a local Hermitian $X$ on $A$ has nonzero response $z_x=i\omega_A([X,P_x])$ of finite support.
Let $n_{y-x}$ count the faces $f$ containing $x$ on $A$ and $y$ on $B$.
Then $w=n*z$ is nonzero since nonzero Laurent polynomials have nonzero product.
For $Y=\sum_y w_yP_y$ on $B$, differentiating the covariance at the product state gives
\[
 \left.\partial_\eta\operatorname{Cov}(X,Y)\right|_0
  =p^{b-2}\sum_y w_y\operatorname{Cov}_B(P_y,Y)
  =p^{b-2}\operatorname{Var}_B(Y)>0 .
\]
Indeed zero variance would force zero expected commutator with every translate of a local response witness on $B$.
The convolution of $w$ with the reflected response of that witness cannot vanish by the same polynomial argument.
Thus small nonzero $\eta$ produces correlations between every pair of sublattices.
\end{proof}

\section{Higher degrees and the entropy supremum}\label{app:degrees}
We prove Lemma~\ref{lem:roots} and check every change required in the digit process, the purity tests and the binary code.
This completes the proof for all degrees in \thmref{thm:headline}.

\begin{proof}[Proof of Lemma~\ref{lem:roots}]
Since $(1-z)p_n(z)=1-2z+(2-z)z^n$, its zeros on the unit circle satisfy
\[
       z^n=\frac{2z-1}{2-z}.
\]
The quotient has modulus one, winding number one and argument derivative $3/|2-z|^2\le3$ with respect to the angle.
Thus the difference of the two arguments increases strictly by $2\pi(n-1)$ around the circle.
This gives $n-1$ simple solutions including $1$, and hence $n-2$ roots of $p_n$ on the unit circle.
Since $p_n(1)=3-n<0$ and $p_n(2)=3$, reciprocity supplies the other two roots.
For each fixed $1<x<2$ the identity for $(1-x)p_n(x)$ gives $p_n(x)<0$ eventually, proving the limit.

If $p_n(\zeta)=0$ for a root of unity of order $k>1$, then $2-\zeta$ divides $2\zeta-1$ and hence $3$ in $\Z[\zeta]$.
Thus its norm $\Phi_k(2)>1$ is a power of three, with $\Phi_k$ the cyclotomic polynomial.
For $k=3^a m$, $3\nmid m$, and Euler's totient $\varphi$,
\[
 \Phi_k(z)\equiv\Phi_m(z)^{\varphi(3^a)}\pmod3,
\]
by reducing $\Phi_k(z)\Phi_m(z^{3^{a-1}})=\Phi_m(z^{3^a})$ when $a>0$.
Separability of $z^m-1$ forces every root of $\Phi_m$ to have order $m$ modulo three.
Since $2$ has order two, $m=2$.

For $a\ge1$, $\Phi_k(2)=u^2-u+1\equiv3\bmod9$ with $u=2^{3^{a-1}}\equiv-1\bmod3$.
It exceeds three for $a\ge2$.
Order two requires odd $n$ by the quotient at $-1$.
For order six, $\zeta^2=\zeta-1$ gives $(2-\zeta)\zeta^2=2\zeta-1$, forcing $n\equiv2\pmod6$.
Neither occurs in \thmref{thm:headline}.

In a monic integral factorization the factor containing $1/\beta_n$ must also contain $\beta_n$, since otherwise the absolute constant term would lie strictly between zero and one.
Any other factor would have all roots on the unit circle.
The monic polynomials formed by raising all its roots to a common positive integer power have bounded integer coefficients by symmetry.
Only finitely many such polynomials exist, so every root would be a root of unity.
This proves irreducibility.
\end{proof}

\topic{A digit process for each degree.}
In this appendix write $\beta=\beta_n$ and $r=1/\beta$.
Starting with $t_0=1$, choose the first $n$ digits $a_1\cdots a_n=1^{n-2}00$ and then repeat from age one.
With $t_j=\beta t_{j-1}-a_j$ we have
\[
  t_j=\frac{1-(2-\beta)\beta^j}{\beta-1}\quad(0\le j\le n-2),
  \qquad
  t_{n-2}=\frac{\beta-1}{\beta^2},\qquad
  t_{n-1}=1-\frac1\beta,\qquad t_n=\beta-1=t_1 .
\]
The second equality follows from $(2-\beta)\beta^n=2\beta-1$.
The remainders during the ones decrease and stay positive, and all remainders after the start are less than one.
Thus these are exactly the greedy digits.
Use the reset and continuation probabilities of \sect{sec:source}, identifying age $n$ with one.
Every vertex can reach a reset, all vertices are accessible from zero and zero has a loop.
The transition matrix is primitive.

\topic{Transferring the proof.}
Choose any nonreal root $\lambda$ in the upper half-plane.
By Lemma~\ref{lem:roots}, equality of two finite integer sums at $\lambda$ is equivalent to equality at $r$.
The strict suffix estimate and the telescoping path probabilities in \sect{sec:spectral} apply to the new graph.
The label count is at most $C_n\beta^m(m+1)^{n-1}$.
Indeed one conjugate coordinate has width $O(\beta^m)$, one bounded width, and the other $n-2$ real coordinates width $O(m)$.
The ordinary sum adds one factor of order $m$.

\topic{The qutrit chain.}
Keep the independent bits of \sect{sec:source}.
The continuation digits contain at most two consecutive zeros, so three observed zeros must include a reset and leave the age at zero.
The segment law still has exponential tails and positive mass at length one.
Thus the local calculations in Appendices~\ref{app:limits} and~\ref{app:phase} apply with the new ages and $\lambda,\lambda^2\ne1$.
The label bound above and the telescoping path probabilities give $\mathsf I(b_I:L_I,T)=O_n(\log(m+1))$ in \appref{app:record}.
This verifies the information hypothesis of Lemma~\ref{lem:remove} for independent bits.

The masking and phase tests then prove purity as in Appendices~\ref{app:record} and~\ref{app:density}.
The largest label mass is at most $r^m/[M_{\rm av}(1-r)]$ by \appref{app:spectrum}.
The proof in \sect{sec:series} uses only the primitive letter chain, the two label equalities and the polynomial factor in the label count.
This gives the remaining orders in Corollary~\ref{cor:qdegrees}.

\topic{The qubit code.}
In \sect{sec:tiles} allow up to $n+1$ ones per tile.
Lemma~\ref{lem:remove} applies since the information estimate in \appref{app:tiles} changes only by a constant factor depending on $n$.

Each source of a one admits a reset, so the last one can still be erased.
Conditional on path and partition the words are independent and uniform, with empty words and all singletons allowed.
The phase estimates use primitivity, bounded charges and $(1-\lambda)(1-\lambda^2)\ne0$.
Since $\beta<2$, the marker code accommodates $C_n\beta^\ell(\ell+1)^{n+1}$ tile words.
This proves \thmref{thm:tiles} at $\beta_n$.

Fix the degree and tile length before choosing the small transverse couplings in \sect{sec:robust}.
For fixed $D\ge2$ use all $D$ directions of \appref{app:robust}.
Both diagonal laws have primitive finite-state presentations and charges of positive variance.
Their common padding and label estimates give Lemma~\ref{lem:stable}, and the conditional mean bound gives \eqref{eq:gridmoment}.
Thus the grid still tests order $m^D$ pairs at code cost $O_{n,K,D}(m^{D-1})$, giving both corollaries for $s=\log\beta_n$ without uniformity in $D,n$.

\topic{The one-bit limit.}
For any fixed cube $B$, the tiling bound in \sect{sec:intro} gives
\[
 \log\beta_n\le S(\rho_B^{(n)})/|B|\le\log 2
 \quad\Longrightarrow\quad
 \rho_B^{(n)}\longrightarrow 2^{-|B|}\one .
\]
Use compactness and uniqueness of the entropy maximizer.
The limiting tracial product splits by conditioning on one bit.
For independent lines, $S_a(\rho_{B_m})=m^{D-1}S_a(\rho_m)$ at every positive order (\appref{app:placement}).
Lemma~\ref{lem:optimal} gives the exponent in \thmref{thm:headline}.
For coupled lines we retain orders $1\le a\le\infty$.

\addtocontents{toc}{\protect\medskip\protect\noindent\protect\textbf{Hopping, comparisons and applications}\protect\par}
\section{Vacancy spectra, hopping and short intervals}\label{app:vacancy}
We first prove the entropy and projection bounds of \sect{sec:empty} by conditioning on the number of nonempty strings.
We then treat correlated outputs, local circuits, the hopping ground states and prescribed short marginals.

\begin{proof}[Proof of Proposition~\ref{prop:empty}]
Each attainable string gives one rank-one block of $D_n$ whose trace is the probability of that string.
Thus its nonzero spectrum is the output law $P_n$ on attainable strings.
Conditioning on the locations of the nonempty letters gives independent retained letters, and the output law depends on those locations only through their number $K$.
Consequently
\[
  P_n=\sum_{k=0}^n p_{n,k}R_k,\qquad
  p_{n,k}=\Pr(K=k)=\binom nk b^k(1-b)^{n-k}.
\]
Concatenating independent outputs of lengths $k$ and $\ell$ in retained letters gives the law $R_{k+\ell}$.
A deterministic function cannot increase any of these entropies, since it merges probability masses.
Additivity for independent pairs therefore gives subadditivity of $H_a(R_k)$ in $k$.
Its rate $h_a$ is the infimum of the ratios for $k\ge1$.
For every $\epsilon>0$ there is a constant $D_\epsilon$ such that
\[
     k h_a\le H_a(R_k)\le k(h_a+\epsilon)+D_\epsilon
\]
for all $k$ at the given order.
The difference $H_1(P_n)-\E H_1(R_K)$ is the mutual information of the output and $K$, between zero and $\log(n+1)$.
Since $\E K=nb$, division by $n$ gives $s_1=b h_1$.

For $a>1$ let $T_n=\sum_k p_{n,k}\|R_k\|_a$ with the usual vector norm, including the maximum norm at infinity.
Nonnegativity makes $\|P_n\|_a$ at least the norm of each summand, and the triangle inequality gives the upper bound
\[
          T_n/(n+1)\le\|P_n\|_a\le T_n .
\]
This step allows different values of $K$ to produce the same string.
Using $\|R_k\|_a=e^{-\tau_a H_a(R_k)}$ and the binomial formula yields
\[
 e^{-\tau_a D_\epsilon}
 (1-b+b e^{-\tau_a(h_a+\epsilon)})^n
 \le T_n\le (1-b+b e^{-\tau_a h_a})^n.
\]
Taking logarithms and dividing by $-\tau_a n$ gives the formula as $n\to\infty$ and then $\epsilon\downarrow0$.
If $h_1>0$, monotonicity of the orders and strict convexity of the exponential give
\[
 1-b+b e^{-\tau_a h_a}\ge 1-b+b e^{-\tau_a h_1}>e^{-\tau_a b h_1}.
\]
This proves strict separation.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:strictmass}]
Concatenating the two maximizing sets gives at most
\[
   \lfloor e^{nR}\rfloor\lfloor e^{mR}\rfloor\le\lfloor e^{(n+m)R}\rfloor
\]
strings.
Independence gives these strings mass at least $M_n(R)M_m(R)$, even if concatenation has collisions.
Thus $-\log M_n(R)$ is subadditive and the limit exists.
Fix $x$ and $k=\lfloor nx\rfloor$.
Lemma~\ref{lem:optimal} puts mass $c_\epsilon>0$ of $R_k$ on at most $e^{k(h_1+\epsilon)}$ strings for large $k$.
Each string gives one eigenvector even if several counts produce it.
Taking the most likely strings in that set and using Stirling's formula gives
\[
 M_n(R)\ge c_\epsilon p_{n,k}\min\{1,\lfloor e^{nR}\rfloor e^{-k(h_1+\epsilon)}\},
 \qquad p_{n,k}=e^{-nD(x\Vert b)+O(\log n)} .
\]
For $x=0$ take the empty string.
Take negative logarithms per letter, then $n\to\infty$ and $\epsilon\downarrow0$.
At $x=b-t$ with small $t>0$, $x h_1>R$ and the gain $t h_1$ exceeds the cost $D(b-t\Vert b)=O_b(t^2)$.
\end{proof}

\topic{Periodic vacancy models.}
Grouping $p_0$ sites records their internal states and positions in one list.
Concatenation gives the full record since residues repeat.
With vacancy probability $v_0$ and $0\le j<p_0$ we obtain
\[
 b=1-v_0^{p_0},\qquad \rho_{np_0}=D_n,\qquad
 0\le S_a(\rho_{np_0+j})-S_a(D_n)\le p_0\log d\quad(a\ge1).
\]
Indeed concatenation at a fixed suffix is injective on prefixes.
Mixing over independent suffixes cannot decrease entropy by concavity at one and the norm triangle inequality above one.
The independent pair bounds the entropy from above.
Divide the rates in Proposition~\ref{prop:empty} by $p_0$.

\topic{The qubit limit in Table~\ref{tab:comparison}.}
In the binary model of Table~\ref{tab:comparison}, write $p_0\ge2$ for the period, $u$ for the occupation probability and $H$ for binary entropy in natural units.
The nonzero eigenvalues are the probabilities of the ordered lists of occupied positions modulo $p_0$.
In a block of $p_0+1$ sites the two words with one occupied site at opposite ends have the same list and equal probabilities.
The list on a long interval is a function of the lists on consecutive blocks with known offsets.
The loss of entropy on just this pair therefore gives
\[
 s_1\le H(u)-\frac{2u(1-u)^{p_0}\log 2}{p_0+1}.
\]
Thus $s_1\to\log 2$ requires $u\to1/2$ and $p_0\to\infty$.

For a fixed list of $r$ occupied sites in $m$ positions, the list and $m$ fix the residues of all $r+1$ gaps of zeros, including the two end gaps.
After removing the least nonnegative residues, the gap lengths in units of $p_0$ sum to a fixed integer $K$ with $r+p_0K\le m$.
The number of words with this list is
\[
 \binom{r+K}{K}\le\binom{m}{K}\le \exp[mH(1/p_0)].
\]
Indeed $K/m \le 1/p_0 \le 1/2$, and the term with $K$ successes in the binomial law of parameter $K/m$ has probability at most one.
The empty list has just one word.
Each word has probability at most $\max(u,1-u)^m$, so
\[
 s_\infty\ge -\log\max(u,1-u)-H(1/p_0).
\]
Taking the interval limit first, we obtain $s_\infty\to\log 2$ and hence the same limit for every intermediate order.
For each fixed $R<\log 2$ with $R\ge0$, the decay exponent of the best retained mass lies between $s_\infty-R$ and $s_1-R$ once $s_1>R$.
It too converges to $\log 2-R$.

For period $p_0$ use rate $p_0R$ and divide the exponent by $p_0$.
An incomplete suffix preserves each selected string with probability at least $v_0^{p_0}$.
At fixed rank an independent suffix cannot increase the best mass, by injectivity at each suffix.
Partitioning larger sets into sets of the original size absorbs bounded log-rank changes at constant cost.
Thus all lengths have the same limit.

On independent lines tensor the chosen projections.
Their rank is at most $e^{m^DR}$ and their probabilities multiply, giving the strict comparison for independent stacks.

\begin{proof}[Proof of Proposition~\ref{prop:count}]
Write $P_n$ for the law of $Y_n$.
The mutual information of $Y_n$ and $K_n$ is at most $\log(n+1)$.
For every $\epsilon>0$ we have $|H_1(R_k)-kh|\le \epsilon k+C_\epsilon$ for all $k$.
Taking expectations gives the order-one limit.
For higher orders, the lower norm bound for the mixture in Proposition~\ref{prop:empty} and $H_a(R_k)\le H_1(R_k)$ give
\[
 \|P_n\|_a\ge
 \frac{\exp[-\tau_a(C_\epsilon+n\epsilon)]}{n+1}
 \E\exp(-\tau_a h K_n).
\]
Taking the negative logarithm and dividing by $n\tau_a$ bounds the entropy per site by
\[
 h\,\frac{\E K_n}n+\epsilon+\frac{C_\epsilon}n+\frac{\log(n+1)}{n\tau_a}
 -\frac{\log\E\exp[-\tau_a h(K_n-\E K_n)]}{n\tau_a}.
\]
Take the upper limit and then send $\epsilon$ to zero.
\end{proof}

\topic{A sufficient condition with dependence.}
Suppose that after conditioning on some data, $K_n$ is a known integer plus a sum of at least $cn$ conditionally independent bits for all large $n$.
Assume $c>0$ and all conditional success probabilities lie in $[\eta,1-\eta]$ for some $0<\eta\le1/2$.
For $t>0$ the minimum
\[
 \kappa(t)=\min_{\eta\le p\le 1-\eta}
 \big[(1-p)e^{tp}+p e^{-t(1-p)}\big]
\]
exceeds one by strict convexity and compactness.
Center the sum first at its conditional mean.
The conditional exponential moment is at least $\kappa(t)^{cn}$.
Jensen's inequality bounds the expected exponential of the difference of means below by one.
Thus $\Gamma(t)\ge c\log\kappa(t)>0$.

For a stationary binary occupancy chain with positive transition matrix $P$, fix even sites and endpoints.
The remaining odd sites are independent with weights $P_{ij}P_{jk}$ for value $j$ between $i,k$.
Four neighbor pairs suffice for a common $\eta>0$.

Independently concatenate the first $K_n$ terms of a stationary sequence from a finite set of nonempty strings.
Deterministic concatenation and stationarity give a Shannon rate by subadditivity.
A positive rate implies strictly smaller upper densities at every higher order.
This conclusion concerns spectra alone.

\topic{Why the count matters.}
Choose a uniform translate of the periodic occupation pattern $0011$ and draw each retained internal state independently and uniformly from two choices.
Now $K_n=n/2+O(1)$, so $\Gamma(t)=0$.
The largest output probability is at most $2^{-n/2+O(1)}$, while the number of possible outputs is at most $2^{n/2+O(1)}$.
Every entropy density from order one to infinity is therefore $(\log 2)/2$.
This example concerns output laws alone.
Neither this example nor the Markov calculation asserts the existence of compatible interval matrices of a pure chain.

\begin{proof}[Proof of Lemma~\ref{lem:localchange}]
The images of diagonal matrix units are orthogonal projections of equal rank summing to the identity.
Their rank is $d^{\ell_m}$, since the off-diagonal matrix units identify their ranges isometrically.
Transport an orthonormal basis of the first range to the others by those matrix units.
In this basis the representation is $X\mapsto X\otimes\one_{d^{\ell_m}}$.
Apply Lemma~\ref{lem:ancilla}.
Each layer enlarges the required interval by at most one site at each end.
A second application to the original interval gives the circuit bound.
\end{proof}
If the densities differ at order $a$, division by $m$ gives $\liminf T_m/m\ge |s_a^{\rm out}-s_a^{\rm in}|/(4\log d)$.
For gates of diameter at most $R$ replace $T_m$ by $RT_m$.
For the two chains in \sect{sec:localchange} at least one of the orders $1,\infty$ distinguishes them.

\begin{proof}[Proof of Proposition~\ref{prop:vacancygrids}]
Split each of the $m^{D-1}$ lines into $L$ consecutive pieces as evenly as possible, with fixed integer $L>1/\gamma$.
For large $m$ each piece has diameter less than $\gamma m$.
Write $C$ for the record of a line and $C_1,\ldots,C_L$ for the records of its pieces.
Each interval matrix has one nonzero eigenvalue per occupied record, equal to its probability.
Use absolute position residues throughout, since the offset of each piece is known.
The $C_i$ are independent by the product letter law, and $C$ is their concatenation.
The lengths of the first $L-1$ records and $C$ determine every $C_i$.
Thus the sum of piece entropies minus the line entropy is
\[
 \sum_i\mathsf H(C_i)-\mathsf H(C)
 =\mathsf H(C_1,\ldots,C_L\mid C)
 \le (L-1)\log(m+1).
\]
The sum over lines is the relative entropy of the cube state to the product of all piece marginals.
It is at most $m^{D-1}(L-1)\log(m+1)$.
No piece meets both regions, so restriction and data processing bound $I(U:W)$ by the same quantity, as in \appref{app:robust}.

For the circuit, enlarge both regions by $R_mT_m$.
They remain separated by at least $\gamma m/2$ for large $m$ and lie in a cube of side at most $2m$.
Apply the preceding estimate with separation fraction $\gamma/4$ and then the two local channels as in Corollary~\ref{cor:input}.
\end{proof}

\subsection{Proof of the hopping construction}\label{sec:hopproof}
We first determine the ground vectors and their interval spectra in \thmref{thm:ordered}.
The remaining question is purity on the full spin algebra.
We prove it by detecting a shift of the ordered internal states across a cut.

\begin{lemma}[From neutral purity to full purity]\label{lem:torus}
Let a translation-invariant spin chain state be invariant under an on-site torus of rotations.
Call its fixed algebra neutral and call a local operator of degree $h$ one that transforms by the character $z^h$.
Suppose the restriction to the neutral algebra is pure and $\omega(A^*\tau_l(B))\to0$ as $l\to\infty$ for local $A,B$ of the same nonzero degree, where $\tau_l$ denotes translation.
Then the full state is pure.
\end{lemma}
\begin{proof}
Rotations and translations commute and fix the cyclic vector $\Omega$.
Torus averaging of local vectors identifies the invariant space with the neutral cyclic space.
An invariant commutant operator is scalar there by neutral purity, hence everywhere by cyclicity.

For commutant Fourier components $T,S$ of equal degree, $T^*T,TT^*,T^*S$ are invariant.
Thus each nonzero $T$ is proportional to a unitary and spans its degree.
Translation preserves degree, making $T\Omega$ a translation eigenvector.
In nonzero degree this contradicts decay of translation matrix elements, extended by density from local vectors projected onto that degree.
Fourier uniqueness on matrix elements leaves a scalar commutant.
\end{proof}

\begin{proof}[Proof of \thmref{thm:ordered}]
\topic{Positions and pairs.}
Choose an even particle number $n$ nearest to $pN$ on a sufficiently large ring of $N$ sites.
For occupied sites $0\le x_1<\cdots<x_n<N$ use the amplitude
\[
 A_N(x)=N^{-n/2}\prod_{i<j}2\sin\!\left(\frac{\pi(x_j-x_i)}{N}\right).
\]
Pair occupied indices $j$ and $j+n/2$ for $1\le j\le n/2$.
On each pair put $\sum_c\sqrt{r_c}\ket{cc}$ and denote the product by $\chi_n$.
The internal vector at positions $x$ is $A_N(x)\chi_n$.
These are the opposite-index pairs discussed in \sect{sec:prior}, now with position amplitudes from a Slater determinant.

The determinant of the normalized Fourier waves with frequencies $-(n-1)/2,\ldots,(n-1)/2$ in units of $2\pi/N$ equals $A_N$ up to a constant phase.
Factor the lowest power out of each column and expand the Vandermonde product.
The position phases cancel and all displayed sines are positive.
Orthonormality and Cauchy--Binet give normalization.
Both the position amplitude and the pairing are invariant under cyclic translation.

\topic{Energy and signs.}
Replace each competitor's internal vector by its norm at each configuration.
A hop permutes internal states unitarily, cyclically at the closing bond.
Cauchy--Schwarz bounds the energy below by the hard-core energy of these norms, with equality for our cyclically invariant $\chi_n$.

Antiperiodic boundary conditions cancel the ordered fermionic sign $(-1)^{n-1}=-1$ at the closing bond.
The filled half-integer modes have the $n$ lowest energies $-2t\cos(2\pi j/N)$, minimizing the sum at fixed number.

For the spinful fermionic assertion use the creation operators in increasing site order.
The boundary twist associated with cyclic spin translation is familiar from the charge and spin factorization of Penc et al.~\cite[Section~II]{penc}.
With periodic fermions the reordering sign remains on the closing bond.
For $q=2$ replace each ordered pair by $(\ket{\uparrow\downarrow}-\ket{\downarrow\uparrow})/\sqrt{2}$.
The cyclic shift reverses exactly one pair, canceling that sign.
The norm bound is again attained and the vector is a singlet.
Here translation includes fermionic reordering.
In spin coordinates take the ordering cut outside any fixed interval and send it to infinity.

\topic{The interval matrices.}
On $m\le n/2$ consecutive sites the exterior occupation fixes the interior count $k$.
The corresponding $k$ consecutive occupied indices contain no whole pair, so their internal matrix is $\sigma_{\mathrm c}^{\otimes k}$.
This also holds for the singlets with $\sigma_{\mathrm c}=\one/2$.
Tracing out the exterior gives \eqref{eq:sector} with the count blocks of the occupation state.
These matrices are consistent and translation invariant by construction.

The number-preserving spin and fermion algebras identify consistently on nested intervals.
Extending an interval to the left adds Jordan--Wigner signs that cancel in every number-preserving monomial.
For the filled determinant the expectation of $r$ creators followed by $r$ annihilators in reverse order is the determinant of the corresponding two-point matrix.
To see this, expand the annihilators in occupied modes.
Distinct removed subsets are orthogonal and Cauchy--Binet sums their alternating coefficients.
The two-point matrices tend by Riemann sums to $P$, the Fourier projection on $[-p/2,p/2]$ in frequency modulo one.
This gives the local limit $\kappa$ of the occupation state and determines its count blocks $K_{m,k}$.

\topic{The spectrum.}
In a basis diagonalizing the compressed projection, the determinant rule gives independent binary occupations with probabilities $u_i$.
Off-diagonal monomials with different creation and annihilation index sets have expectation zero.
This change of basis preserves counts, so the eigenvalues in the sector $k$ are the binary products with $k$ occupied modes.
Tensoring with $\sigma_{\mathrm c}^{\otimes k}$ gives exactly the lists in the theorem.
Both the arc and its complement have positive measure, and a nonzero trigonometric polynomial cannot vanish on either.
Hence $0<u_i<1$, proving the rank assertion.

For $I=[1,m]$ the projection identity gives
\[
 \sum_i u_i=mp,\qquad
 \sum_i u_i(1-u_i)=\sum_{i\in I,\,j\notin I}|P_{ij}|^2=O(\log(m+1)).
\]
At distance $l$ there are at most $2\min(l,m)$ crossing pairs with squared entries at most $(\pi l)^{-2}$.
The second sum is the particle count variance.
For any fixed $0<a\le\infty$ the entropy $f_a(u)$ of the list $(1-u,u r_1,\ldots,u r_q)$ is continuous, with endpoints $0$ and $S_a(\sigma_{\mathrm c})$.
For fixed $\epsilon>0$ only $O_\epsilon(\log(m+1))$ eigenvalues lie in $[\epsilon,1-\epsilon]$.
Using continuity near both endpoints and then sending $\epsilon$ to zero gives
\[
 S_a(\rho_m)=\sum_i f_a(u_i)=mp S_a(\sigma_{\mathrm c})+o(m).
\]

\topic{Purity of the occupation state at fixed charge.}
In any convex decomposition of $\kappa$ on this neutral algebra, extend each component to the full fermion algebra by composing it with the average over number rotations.
In each component with cyclic vector $\Omega$, positivity and finite-mode approximation force occupation one on $\operatorname{ran}P$ and zero on $\ker P$.
For $f\in\ell^2(\Z)$ the creation and annihilation operators therefore satisfy
\[
 a^*(Pf)\Omega=0,\qquad a((1-P)f)\Omega=0 .
\]
Split each mode accordingly, moving these operators to the right and their adjoints to the left.
Anticommutators reduce length by two, fixing every moment and hence the neutral state.

\topic{The neutral algebra with internal states.}
Let $(\pi,\mathcal H,\Omega)$ be the irreducible cyclic representation of the neutral occupation state.
Take the cyclic representation $(\sigma,\mathcal K,\xi)$ of the two-sided internal product state with one-site density $\sigma_{\mathrm c}$.
Translation invariance makes $U\sigma(B)\xi=\sigma(\tau_1 B)\xi$ unitary, where $\tau_1$ shifts right by one site.
In particular $U\xi=\xi$.
For local vectors, product factorization gives $U^j\to\ket{\xi}\bra{\xi}$ weakly as $j\to\infty$.
Density and unitarity extend this limit to all vectors, so only multiples of $\xi$ are fixed.

On an interval containing the cut between $0$ and $1$, take occupation words $x,y$ of count $k$ and write $l_x,l_y$ for their counts at sites $\le0$.
Let $B[x]$ place a matrix $B$ on the ordered internal indices $1-l_x,\ldots,k-l_x$.
Represent the neutral spin matrix units by
\[
 e_{xy}\otimes B\ \longmapsto\
 \pi(e_{xy})\otimes\sigma(B[x])U^{l_y-l_x},\qquad e_{xy}=\ket{x}\bra{y}.
\]
The shift takes the index set for $y$ to that for $x$, proving the product and adjoint rules.
Adding a site on the left adds the same count to both words and inserts an identity before the original internal indices.
Adding one on the right appends an identity.
Thus the representation is consistent and $v=\Omega\otimes\xi$ gives \eqref{eq:sector}.

\topic{A test across the cut.}
Write $c_i$ for the occupation annihilators and set
\[
 b_l=\sum_{-l<i\le0<j\le l}|P_{ij}|^2,\qquad
 A_l=b_l^{-1}\sum_{-l<i\le0<j\le l}P_{ij}c_i^\dagger c_j .
\]
Distances $h\le l$ contribute $\sin^2(\pi ph)/(\pi^2 h)$ to $b_l$.
Their sum diverges by the harmonic series and bounded partial sums of $\cos(2\pi ph)$.
Both $A_l$ and its adjoint have mean one.
For $X=\sum F_{ij}c_i^\dagger c_j$ with finite support, the four-point determinant gives
\[
 \|(\pi(X)-\kappa(X))\Omega\|^2
 =\Tr(PF^*(1-P)F)\le\sum_{i,j}|F_{ij}|^2 .
\]
Thus both centered vector norms are at most $b_l^{-1/2}$.
The commutator of $A_l$ or its adjoint with a fixed creation or annihilation operator is a field with coefficient norm at most $b_l^{-1/2}$.
The product rule gives convergence to the identity on vectors $\pi(C)\Omega$ for local neutral $C$.
This calculation uses only finite fermionic algebras before restricting to neutral products.

Lift $A_l$ with identity internal matrix.
Every term moves one particle left across the cut, giving $B_l=\pi(A_l)\otimes U^{-1}$.
Extend a neutral commutant operator $T$ by zero on the reducing complement of the cyclic space.
For dense tests $w=\pi(C)\Omega\otimes\eta$,
\[
 B_lTv=TB_lv\to Tv,\qquad B_l^*w\to(1\otimes U)w,\qquad
 \langle w,Tv\rangle=\langle(1\otimes U)w,Tv\rangle .
\]
This needs no uniform norm bound on $A_l$.
Thus $Tv\in\mathcal H\otimes\mathbb C\xi$.
This space reduces the lifts with identity internal matrix, which act there as $\pi$.
Their irreducibility makes the compression of $T$ scalar, so $Tv$ is proportional to $v$.
Cyclicity proves neutral purity.

\topic{Passage to the full spin algebra.}
Write $\omega$ for the spin state.
For local matrix units $A,B$ with opposite nonzero count changes of magnitude $h$, expand the gap identity in common words.
Matching ordered lists forces agreement with a shift by $h$ on the overlap.
Given $K$ occupied gap sites, each of the last $(K-h)_+$ internal states is fixed by an earlier one.
Positivity and Cauchy--Schwarz bound the sum by the matching probability after dropping endpoint restrictions, giving
\[
 |\omega(A\tau_l(B))|\le\E[(\max_c r_c)^{(K-h)_+}]\longrightarrow0 .
\]
Indeed $K\to\infty$ in probability by the mean and variance above.

These matrix units span every required degree for particle-number rotations, so Lemma~\ref{lem:torus} proves purity.

\end{proof}

\subsection{Probability at the critical rate}\label{sec:critical}
We prove Proposition~\ref{prop:critical} by estimating one highly probable occupation pattern and a moment of the full spectrum.
Put $h=\log q$.
The count variance in \sect{sec:hopproof} satisfies
\[
 v_m=\sum_i u_i(1-u_i)
    =\sum_{l\ge1}\frac{2\min(l,m)\sin^2(\pi p l)}{\pi^2 l^2}
    =\pi^{-2}\log m+O_p(1).
\]
The last step uses bounded partial sums of $\cos(2\pi p l)$ up to $m$ and the summable tail weighted by $m$ beyond it.

\topic{Lower bound.}
Occupy precisely the modes with $u_i\ge1/2$.
Since $\min(u,1-u)\le2u(1-u)$, the number $b$ of these modes differs from $mp$ by at most $2v_m$.
Their pattern has weight $\prod_i\max(u_i,1-u_i)\ge e^{-4v_m}$ by $-\log(1-x)\le2x$ for $0\le x\le1/2$.
This weight is spread equally over $q^b$ eigenvalues.
At rank $k=\lfloor e^{ms}\rfloor$ we can therefore retain at least $e^{-4v_m}\min(1,k/q^b)$, which is bounded below by an inverse power of $m$.

\topic{Upper bound.}
Choose $0<\delta<1$ so that $t=\delta h\le\log 2$ and $t^2\le\delta/2$.
For $B(z)=1-u+ue^{-z}$, concavity gives $x^\delta\le1-\delta(1-x)$ on $[0,1]$, hence
\[
 \log\big[(1-u)^{1+\delta}+e^{-t}u^{1+\delta}\big]
 \le\log B(t)-\delta u(1-u)
 \le-tu-\tfrac{\delta}{2}u(1-u).
\]
Indeed $(\log B)''(z)=e^{-z}u(1-u)/B(z)^2\le2u(1-u)$ for $0\le z\le t$.
Multiplying the moments in \thmref{thm:ordered} yields $\Tr\rho_m^{1+\delta}\le\exp[-\delta ms-\delta v_m/2]$.
Hölder's inequality gives $p_k\le k^{\delta/(1+\delta)}(\Tr\rho_m^{1+\delta})^{1/(1+\delta)}\le\exp[-\delta v_m/(2(1+\delta))]$.
This proves the upper bound.

\subsection{Proofs for short intervals}
We first modify an arbitrary input and then compare two inputs at the same density.

\begin{proof}[Proof of \thmref{thm:short}]
Put $q=3L$ independent copies of the input on the residue classes modulo $q$, in increasing order within each class.
Translation by one site cycles the copies and shifts one of them internally, preserving their product.
The product is pure.
In any convex decomposition each component restricts to the original pure state on each copy.
For a component $\varphi$ and a positive contraction $B$ on the other copies, $A\mapsto\varphi(AB)$ is dominated by that pure restriction on the first copy.
It is a scalar multiple of the restriction by extremality, and setting $A=\one$ identifies the scalar as $\varphi(B)$.
Linearity and iteration give factorization on all local tensors.

Let $\eta_m$ be the interval matrix of this product.
If $n_j$ sites of the interval belong to class $j$, additivity gives
\[
 S_a(\eta_m)=\sum_{j=1}^q S_a(\rho_{n_j}),\qquad |n_j-m/q|<1 ,
\]
with zero contribution from an empty class.
For $m\le q$ each site belongs to a different copy, so $\eta_m=\rho_1^{\otimes m}$.

Diagonalize $\rho_1$ by the same unitary at each site.
Now use the Fourier transform and phase gates of Huayu Liu~\cite[pp.~13--14]{huayu}.
Write $\zeta=\exp(2\pi i/d)$ and let $x,y$ range from $0$ to $d-1$.
The one-site Fourier matrix $F_{xy}=d^{-1/2}\zeta^{xy}$ sends the diagonalized marginal to a matrix $\sigma$ with diagonal $1/d$.
On every pair $j,j+L$ apply the gate $\ket{x,y}\mapsto\zeta^{xy}\ket{x,y}$.
All gates commute, so only those meeting the support of an observable enter its conjugation.
Their adjoints give the inverse.
The resulting automorphism commutes with translation and preserves purity.

For an interval $I$ of length $m\le L$, the sets $I-L,I,I+L$ are disjoint and lie in $3L$ consecutive sites.
Their joint state before the gates is a product of copies of $\sigma$.
Each site in $I$ has two exterior neighbors, each used by that site alone.
Tracing out one of them multiplies a matrix element with indices $x,x'$ by
\[
 d^{-1}\sum_{y=0}^{d-1}\zeta^{(x-x')y}=\one_{\{x=x'\}} .
\]
The gates preserve the diagonal, which proves the marginal formula.

For arbitrary $m$ the output is a unitary conjugate of $\eta_{m+2L}$ followed by a partial trace over $2L$ sites.
Lemma~\ref{lem:ancilla} gives
\[
 \big|S_a(\widetilde\rho_m)-S_a(\eta_{m+2L})\big|\le 2L\log d.
\]
Divide by $m$ with $L$ fixed and use the sum over residue classes.
Conversely, on the subsequence $m=qk-2L$ the larger input entropy is exactly $q S_a(\rho_k)$.
Convergence of the output density therefore implies convergence of the input density to the same value.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:short}]
Apply \thmref{thm:short} to a chain in $\mathcal A_{s,F}$ from \sect{sec:cyclefinish} for $D=1$.
To retain the projection exponent, take the tensor product over residue classes of optimal projections at ranks $\lfloor e^{n_jR}\rfloor$.
Their product has rank at most $e^{mR}$ and mass $e^{-mC(R)+o(m)}$ since $q$ is fixed.
The reverse bound follows from Lemma~\ref{lem:optimal}.
At the same rank cap, Eq.~\eqref{eq:stripmass} applied to the boundary strips bounds the change in the logarithm of the optimal retained mass through these gates by $O_L(1)$.
\end{proof}

\topic{Independent vacancies after the circuit.}
The positive-density examples in the proof of Liu's Theorem~1.2 retain a strict gap $s_a<s_1$ for $1<a\le\infty$.
Before the circuit, the record in Eq.~(3.1) of that paper groups into independent letters of length $r$ with empty probability $t^r$ for a fixed vacancy probability $0<t<1$.
The preceding boundary estimate preserves all densities through the circuit, so the input density is positive and Proposition~\ref{prop:empty} applies.
This last conclusion concerns those examples, and does not follow from specifying the order-one density alone.

\section{Local tests for coherence}\label{app:localtests}
We first give the two-site calculation for the vacancy models and then prove Proposition~\ref{prop:few} for the qutrit chain.
We give a six-site example for $n=4$ and then prove the four-site test for every admissible degree.

\topic{What a pair of spins detects.}
Let $p_0$ be the period, or one without position records.
For any internal state $a$ of positive probability and vacancy $0$, the two-site contraction is
\[
       \bra{0}_{p_0}\rho_{\{0,p_0\}}\ket a_{p_0}
           =c\ket a\!\bra0,\qquad c>0 .
\]
Matching ordered lists fixes the first site's two entries.
All terms are nonnegative, and an empty intervening word matches both lists and residues.
This nonzero square-zero matrix cannot be normal, whereas a product basis diagonalizing the pair would diagonalize the contraction.

\subsection{A local measurement of a distant phase}\label{sec:example}
Six is the shortest interval on which two different words can share a label.
We show that an observable on fourteen sites detects a change of the phase.

\topic{Why six sites.}
Number the sites of the interval from zero.
For a pair of words $u,v$ define $H(x)=\sum_j(u_j-v_j)x^j$.
Equal labels require $H(\lambda)=H(1)=0$.
Thus $(1-x)p(x)$ divides $H$ because $p$ is irreducible and $p(1)=-1$.
No distinct pair of words on five or fewer sites can have the same label.
At length six there is the following pair.
\[
\begin{array}{c|rrrrrr}
 j&0&1&2&3&4&5\\ \hline
 u_j&1&0&0&0&2&0\\
 v_j&0&2&0&0&0&1\\ \hline
 u_j-v_j&1&-2&0&0&2&-1
\end{array}
\qquad
 H(x)=1-2x+2x^4-x^5=(1-x)p(x).
\]

\topic{A finite observation.}
Require the exterior pattern $11000$ immediately to the left and $000$ immediately to the right.
Call this event $E$ and its diagonal projector $P_E$.
The zero runs certify resets, so both $u$ and $v$ occur with positive conditional probability on $E$.
At the unique site with spin value two, start a segment $10$ and set the first bit to one.
All other digits can be reset zeros with suitable bits.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.91cm,y=.72cm]
\fill[black!9,rounded corners] (0.5,-.5) rectangle (6.5,1.5);
\foreach \y/\w in {1/{1,0,0,0,2,0},0/{0,2,0,0,0,1}}{
\foreach \num [count=\i] in \w {\node[font=\bfseries] at (\i,\y) {\num};}}
\foreach \num [count=\i] in {1,1,0,0,0}{\node at (\i-5.1,.5) {\num};}
\foreach \num [count=\i] in {0,0,0}{\node at (\i+6.1,.5) {\num};}
\node[font=\footnotesize\rmfamily] at (-2.1,-1) {same exterior};
\node[font=\footnotesize\rmfamily,text=black] at (3.5,-1) {two alternatives};
\node[font=\footnotesize\rmfamily] at (8.1,-1) {same exterior};
\end{tikzpicture}
\caption{The operator exchanges the central words and tests the eight exterior spins.
Its support has 14 sites.}\label{fig:words}
\end{figure}

\topic{A measurement sensitive to arbitrarily distant triples.}
Keep only couplings $J_R=g\one_{\{R>M\}}R^{-\alpha}$ beyond any fixed $M\ge3$.
Write $A(g)$ for the expectation of $P_E(\ket u\!\bra v+\ket v\!\bra u)/2$.
With $D$ the relative phase for unit coupling and $W=\one_E\sqrt{\pi_I(u\mid t)\pi_I(v\mid t)}$,
\[
 A(g)=\E[W\cos(gD)],\qquad A(g)>A(2g)>0
\]
for all sufficiently small $g>0$ at that cutoff.
The nonzero response is proved below.
The infinite-volume limit precedes the small-coupling comparison.

\topic{A nonzero response.}
If $\E[W D^2]=0$ then $D=0$ on $E$ almost surely.
Flipping bits at two distant positions $x<y$ would force $\sum_i A_i(c_{ix}+c_{iy}+c_{xy})=0$, where $A_i=(u_i-v_i)(1+y-i)^{-\alpha}$.
Three consecutive $x$ separate the frequencies $1,\lambda,\bar\lambda$ and force $\sum_i A_i=0$.
Yet this sum has leading term $\alpha H'(1)(1+y)^{-1-\alpha}$ with $H'(1)=1$.
The Taylor expansion of the expected cosine now gives the strict comparison.

\subsection{A distinction on a few sites that does not use entropy}\label{sec:few}
We remove the exterior measurement and trace out the $n-2$ middle sites.
The four remaining sites test diagonality in every product basis.

We use a necessary condition.
Fix one site and take matrix elements of the other sites between arbitrary vectors.
If the original matrix is diagonal in a product basis, every resulting one-site matrix is diagonal in the same basis at that site and hence normal.
One nonzero matrix whose square vanishes rules this out because a normal matrix with square zero vanishes.

\begin{proof}[Proof of Proposition~\ref{prop:few}]
\topic{Three sites.}
Enclose the chosen sites in an interval and trace out the gaps.
Every term in a surviving matrix entry has the same spins in those gaps on both sides.
Thus the differences $h_j$ on the chosen sites satisfy
\[
              \sum_j h_j=0,\qquad \sum_j h_j\lambda^j=0.
\]
The powers $\lambda^j$ at distinct positions are distinct because a root of unity cannot have $\beta_n>1$ as a conjugate.
Three distinct points on a circle are not collinear.
The two equations therefore force all differences to vanish on any set of at most three sites.

\topic{Four sites.}
For each $w\in\{0,1,2\}^{n-2}$ use $u_w=10w20$ and $v_w=02w01$ on $I=\{0,\ldots,n+1\}$.
Their difference polynomial is $1-2x+2x^n-x^{n+1}=(1-x)p_n(x)$, so both sums agree.
Fix row $120$ and column $001$ on sites $0,n,n+1$ in the four-site marginal.
Equality of the ordinary sums forces the remaining matrix on site $1$ to be $c(g)\ket0\!\bra2$, with
\[
 c(g)=\sum_w\int \sqrt{\pi_I(u_w\mid t)\pi_I(v_w\mid t)}
                  \exp[i g D_w(t)]\,d\nu_{I^c}(t).
\]
Here $D_w$ is the equal-label relative phase at unit coupling.
As $g\to0$ through nonzero values, dominated convergence gives a sum of nonnegative integrals.
For $w=0^{n-2}$ require three observed zeros immediately on either side of $I$, an event of positive probability.
Realize both inserted words by
\[
 d_j=\one_{\{q_j=2\}},\qquad b_j=\one_{\{q_j\ne0\}} .
\]
Reset at the next zero after the digit one.
Both paths have positive weight from age zero and agree in age after the right zeros.
Thus both conditional weights are positive there.
For sufficiently small $0<|g|$, $\operatorname{Re}c(g)>0$ and the one-site matrix is nonzero with square zero.
No state at $g=0$ is used.

\end{proof}

\section{Constructing a bounded commutant operator}\label{app:graph}
We prove the identity for the two quadratic costs in \sect{sec:cost} and construct a bounded operator when the costs differ.
The construction uses the state vector and works without a purity assumption.

Use the vectors in \sect{sec:cost} for an arbitrary unital von Neumann algebra $\mathcal M$ on $\cH$.
Write $v=(v_k)_k$.
In $\cH\oplus\cH^{d\times d}$ use the real part of the inner product.
Let $U,V$ be the closures of the two real linear spaces generated respectively by
\[
 \left(\sum_j x_jv_j,(\sqrt\tau\,x_j^*v_k)_{jk}\right),\qquad
 \left(\sum_k b_kv_k,(-b_k^*v_j/\sqrt\tau)_{jk}\right),
 \quad x_j\in\mathcal M,\quad b_k\in\mathcal M'.
\]
Commutativity gives $U\perp V$.
For $e_i=(v_i,0)$ the squared distances to the two spaces give the two row infima with reciprocal parameters.
It suffices to prove $e_i\in U+V$.

\topic{The residual defines a graph.}
Let $P_U$ be the orthogonal projection onto $U$.
Write $e_i-P_U e_i=(y,-z)$ and let $z_j=(z_{jk})_k$.
Take $H_1$ to be the closed span of all $\mathcal M v_j$ and $H_2$ the closed span of the diagonal action of $\mathcal M$ on $v$.
Then $y\in H_1$ and $z_j\in H_2$.
In $H_1\oplus H_2$ form the closed complex span of
\[
               (xv_j,\sqrt\tau\, x z_j),\quad x\in\mathcal M .
\]
For each pair $(a,c)$ there, $\langle a,y\rangle=\langle c,v\rangle$ by real orthogonality to $U$ applied to $x$ and $ix$.
If $(0,c)$ belongs, so does $(0,xc)$ for every $x$.
Then $c$ is orthogonal to $H_2$ and vanishes.
The span is the graph of a closed densely defined operator $T$ with $Tv_j=\sqrt\tau\,z_j$ and $T^*v=y$.

\topic{Bounded approximants.}
Let $P$ project onto the graph of $\epsilon T$ for $\epsilon>0$ and extend it by zero outside $H_1\oplus H_2$.
It commutes with the diagonal action because the graph reduces that action.
With $P_{21}$ the lower left block, the column $C_\epsilon=P_{21}/\epsilon$ has bounded entries in $\mathcal M'$.
Projecting $(a,0)$ onto the graph gives $(a_\epsilon,\epsilon Ta_\epsilon)$ with
\[
  \|a-a_\epsilon\|^2+\epsilon^2\|Ta_\epsilon\|^2\le\epsilon^2\|Ta\|^2
\]
for $a$ in the domain of $T$.
Weak closedness of the graph and the norm bound give $C_\epsilon a\to Ta$ strongly.
Apply the same estimate to the orthogonal complement $\{(-\epsilon T^*c,c):c\in\mathrm{dom}\,T^*\}$ in $H_1\oplus H_2$ to obtain $C_\epsilon^*c\to T^*c$ on its domain.
Thus the row $b=C_\epsilon^*$ approximates the residual in $V$.
Pythagoras gives the cost identity after summing over $i$.

Take $\mathcal M=\cB$ with parameter $1/\tau$ at a strict gap.
For some $i$ and sufficiently small $\epsilon$ the row beats the infimum over $\cA$.
An entry $X$ lies in $\cB'\setminus\cA$ and $\one_d\otimes X$ is the required operator.

\section{Entropy and the commutant of a half-chain}\label{app:duality}
We prove the integral identity in \thmref{thm:witness} and then the converse implication of \thmref{thm:general}.
We finish with the two orientations of the half-space cut in Corollary~\ref{cor:cuts}.

\topic{Finite intervals.}
Use the $n$ adjacent sites on each side of zero to obtain finite algebras $\cA_n,\cB_n$ and the corresponding sum $G_n(\tau)=D_\tau(\cA_n)+D_{1/\tau}(\cB_n)-1$.
These quantities are nonnegative and decrease to $G(\tau)$.
Weak operator convergence of the rows gives weak convergence of their actions and adjoint actions on the fixed vectors.
The norm closed real subspaces in \appref{app:graph} are weakly closed, so passing to the weak closure leaves the infima unchanged.

For one orientation let $P$ be the density matrix on the site and the $n$ neighbors and let $Q=\Tr_0 P$.
Write $(\lambda_j,u_j)$ and $(\mu_k,w_k)$ for their eigenpairs with positive eigenvalues in orthonormal bases.
The cost for the stacked matrix $X$ is
\[
 \Tr[(1-X)P(1-X)^*]+\tau\Tr[(\one_d\otimes Q)XX^*].
\]
In the two eigenbases each entry contributes a scalar quadratic.
Completing its square gives, for the left interval,
\[
 D_\tau(\cA_n)=\E\frac{\tau}{R_n+\tau},\quad
 R_n=\frac{\lambda_j}{\mu_k},\quad
 \Pr(j,k)=\lambda_j\sum_i|\langle i\otimes w_k,u_j\rangle|^2 .
\]
These probabilities have marginals $\lambda_j$ and $\mu_k$ by completeness and the partial trace.
Zero eigenvalues have zero weight.
Use $R_n'$ for the other orientation.

\topic{A spectral ratio at each step.}
Subtract the two reference costs at ratio one, whose sum is one.
Integration of $1/(R+\tau)-1/(1+\tau)$ over $\tau>0$ gives $-\log R$.
Inverting $\tau$ on the other side gives
\[
 \int_0^\infty G_n(\tau)\frac{d\tau}{\tau}
  =\E\log(1/R_n)+\E\log(1/R_n').
\]
Both expectations equal $S(\rho_{n+1})-S(\rho_n)$ by the two spectral marginals and translation invariance.
Here $\rho_0=1$.
Completeness gives $\E(1/R_n)\le d$ in either orientation.
Each cost is at most one, so $0\le G_n(\tau)\le d\min(\tau,1/\tau)$.
Dominated convergence implies that the entropy increments converge to half the integral of $G$.
Their arithmetic means $S(\rho_m)/m$ have the same limit, proving \thmref{thm:witness}.

\subsection{Recovering left operators at zero density}\label{sec:recovery}
Assume $s_\omega=0$.
We follow the local vector argument of Liu and van Luijk~\cite[Eqs.~49--50]{duality}.
Their abstract setting assumes that the two halves jointly generate all bounded operators~\cite[Section~4, after Eq.~28]{duality}.
As in their Eq.~29, we keep the full commutant of a finite block.
For mixed states this may include more than the exterior spin algebra.
Cyclicity will suffice for the last step.

\topic{A finite auxiliary space.}
Write $F_k$ for the matrices on $[-k,k)$ and $F_k^L,F_k^R$ for its two halves.
For $n>m\ge1$, let $X,Y$ denote the matrices on $[-n,-m)$ and $[m,n)$.
Juxtaposition of these factors denotes the algebra they generate.
Thus $F_n=F_mXY$.
Splitting off the finite matrix factor $F_n$ as in \sect{sec:cost} leaves a Hilbert space $K_n$ on which $C_n=F_n'$ acts as all bounded operators.
Expand $\Omega$ in a basis of the block.
Its at most $d^{2n}$ coefficient vectors in $K_n$ span a finite space $E$.
The resulting vector on $F_m,X,Y,E$ is pure even when the spin state is mixed.

\topic{Conditional mutual information.}
Write $S(U)$ for the entropy on a subsystem $U$ of this vector.
Complementary subsystems have the same nonzero eigenvalues.
Translation invariance and \sect{sec:gap} give
\[
\begin{aligned}
 I_{m,n}&=I(F_m:E\mid X)=S(F_mX)+S(XE)-S(X)-S(F_mXE)\\
         &=S(F_mX)+S(F_mY)-S(X)-S(Y)\\
         &=2\big[S(\rho_{n+m})-S(\rho_{n-m})\big]\longrightarrow 4ms_\omega=0
\end{aligned}
\]
as $n$ grows at fixed $m$.
Choose $n=n(m)$ so that $I_{m,n}\le m^{-2}$.

\topic{One channel for all tests on the middle block.}
By Fawzi and Renner~\cite[Theorem~5.1 and Eq.~6]{recovery}, a channel from $X$ to $XE$ recovers the $F_mXE$ marginal from $F_mX$ with trace norm error at most $2\sqrt{I_{m,n}}\le2/m$ in natural units.
On observables, compress $K_n$ to $E$ and apply the channel adjoint, acting identically on $F_m$.
The resulting unital completely positive contraction $T:F_mXC_n\to F_mX$ respects multiplication on both sides by $F_m$.
Compression preserves expectations in $\Omega$, so trace duality gives
\[
 |\langle\Omega,(z-T(z))\Omega\rangle|\le2\|z\|/m .
\]

\topic{Weak convergence.}
For $x\in M_R'$, commutation with the matrices on $[0,n)$ implies $x\in F_m^LXC_n$.
Thus $x_m=T(x)\in F_m^LX\subset M_L$ with $\|x_m\|\le\|x\|$.
Take $z=a^*xb$ for any $a,b\in F_m$ to obtain
\[
 |\langle a\Omega,(x-x_m)b\Omega\rangle|\le2\|a\|\|b\|\|x\|/m .
\]
The union of the $F_m\Omega$ is dense by cyclicity.
The uniform bound extends convergence to all matrix elements.
Weak closure gives $x\in M_L$, completing \thmref{thm:general}.

\subsection{The two half-space cuts}
For the uncoupled product, purity and the entropy calculation are given at the start of \appref{app:coupled}.
We prove the two algebra assertions of Corollary~\ref{cor:cuts} separately.

\topic{Cut between chains.}
Splitting the lines into two groups gives a tensor product of cyclic spaces because inner products of local vectors factor.
Each group is pure, so its algebra acts irreducibly and generates all bounded operators on its factor.
The two half-space algebras are therefore mutual commutants.

\topic{Cut through chains.}
Separate one line from all others.
On that line take $W\in M_R'\setminus M_L$ from \thmref{thm:general}.
Then $W\otimes1$ commutes with the entire positive half-space.
Taking the matrix element against the cyclic vector of the other lines maps every negative-side local operator into $M_L$.
This operation is weakly continuous, so it maps $M_{1,-}$ into $M_L$ as well.
It sends $W\otimes1$ to $W$, proving strict inclusion.

\section{The variable-length code at half filling}\label{app:half}
We prove the local limit, purity and von Neumann entropy formula in \thmref{thm:binary}.
Two distant changes of length allow a shift in the center without changing the total length.

\subsection{Conditioning on one unit per site}\label{sec:projection}
We condition the ring on its mean total charge.
The following estimate shows why this conditioning preserves the local limit.

Let $\delta_d=\E d_0$ in the stationary digit process and choose $\theta=1-\delta_d$.
Both digits occur, so $0<\theta<1$ and $\E q_0=1$.
On a ring of length $n$ put $Q_n=\sum_j q_j$ and $a_n=\nu_n(Q_n=n)$.
Define
\[
       \widehat\psi_n(q)=a_n^{-1/2}\one_{\{Q_n=n\}}\psi_n(q).
\]
The all-one word has positive probability.
Although $a_n$ tends to zero, this projection leaves every limiting local matrix unchanged.

\begin{lemma}\label{lem:projection}
\normalfont
We have $a_n=\Theta(n^{-1/2})$ and the local limit of $\widehat\psi_n$ is the state of \thmref{thm:main} with the indicated bias.
\end{lemma}
\begin{proof}
Write $p_k(j)$ for the mass at $j$ of a binomial variable with parameters $k,\theta$, extended by zero.
Uniformly in $j$, $p_k(j)=O(k^{-1/2})$ and $|p_k(j+1)-p_k(j)|=O(k^{-1})$.
Indeed the modulus of the Fourier integrand on $[-\pi,\pi]$ is at most $e^{-ckx^2}$ for some $c>0$, and taking a difference introduces a factor bounded by $|x|$.
Stirling's formula gives the matching lower bound for $p_k(j)$ within any fixed multiple of $\sqrt k$ of $k\theta$.
The digit sum lies within a fixed multiple of $\sqrt n$ of $n\delta_d$ with probability at least one half by the covariance estimate of \appref{app:limits} applied to digits.
Conditioning on the digits proves the estimate for $a_n$.

For a fixed interval about zero, reserve the $k$ bits at cyclic distance greater than $n/3$.
Write $S_n$ for the sum of all digits and unreserved bits.
After integrating the reserved bits, the density of the conditioned law relative to the original law on retained variables is
\[
            W_n=p_k(n-S_n)/a_n .
\]
Since $k\asymp n$, the density is bounded and changes by $O(n^{-1/2})$ under finitely many fixed bit changes.
Average a cylinder indicator over its first $\lfloor n/8\rfloor$ translates, using only retained bits.
Split into fixed-length blocks and a negligible remainder.
By convexity the limiting mean-square error is bounded by the stationary block variance, vanishing as the block grows by mixing.
Bounded $W_n$ and conditional translation invariance transfer this limit to the conditioned cylinder.

An entry between words of different totals vanishes identically after projection.
For words of common total $c$, the original exterior integrand for the entry is multiplied by the indicator of exterior total $n-c$ divided by $a_n$.
On fixed flanking strips with certified resets the probability factors are cylinder functions.
The relative phase uses no reserved bit by the cutoff in Eq.~\eqref{eq:amp}.
Let $S_{n,\mathrm{out}}$ sum all exterior digits and the unreserved exterior bits.
Integrating the reserved bits replaces the extra factor by
\[
   W_n^{(c)}=p_k(n-c-S_{n,\mathrm{out}})/a_n=W_n+O_I(n^{-1/2}).
\]
For equal labels use the mean-square tail estimate of \appref{app:limits}, then the cylinder limit at fixed cutoff.
For unequal labels apply the weak limit argument of \appref{app:phase} with this bounded weight.
A flip $T_y$ of one retained bit changes $W_n^{(c)}$ by $O_I(n^{-1/2})$ uniformly.
Its probability ratio $\Pr(b_y=1-b)/\Pr(b_y=b)$ at $b_y=b$ is bounded for fixed $\theta$.
The limiting flip identity therefore holds for the bounded weighted limit as well.
Finally, the absolute contribution from missing resets is bounded by the conditioned probability of that failure by the arithmetic mean inequality.
First let $n$ increase and then widen the strips.
\end{proof}

\subsection{Binary words and local expectations}
The encoding doubles the total length of each conditioned word.
To evaluate a local observable we account for the position of the code boundary relative to its support.

For $j=0,1,2$ let $c(j)=1^j0$ be $j$ ones followed by a zero.
Concatenate the codes to obtain $c(u)$ for a word $u$.
A word of $n$ letters and total $n$ has $n$ ones and $n$ zeros after encoding.
On a binary ring of length $2n$ start just after any zero and read successive strings ending in zero.
Set
\begin{equation}\label{eq:code}
 \varphi_{2n}(\sigma)=
 \begin{cases}
    2^{-1/2}\widehat\psi_n(q),&\text{if the parse gives }n\text{ letters }q_j\in\{0,1,2\},\\
    0,&\text{otherwise}.
 \end{cases}
\end{equation}
Changing the starting zero only rotates $q$, so the amplitude is invariant under every one-site translation.
We call the qutrit word before encoding the logical word.
Fixing a zero at a prescribed site gives a bijection with logical words of total $n$.
The squared weight for that zero is $1/2$.
Summing over all $2n$ choices counts each configuration $n$ times, proving normalization.

Call a zero marking the start of a parse an anchor and denote its projection at $x$ by $P_x$.
For logical words $u,v$ of equal length and total, place the following binary matrix unit immediately after $x$.
For sufficiently large rings the anchor and the code sites are distinct.
The unchanged suffix gives an exact identity at finite size and hence in the limit,
\begin{equation}\label{eq:anchor}
   \varphi\big(P_x\ket{c(u)}\!\bra{c(v)}\big)
       =\tfrac12\,\omega(\ket u\!\bra v).
\end{equation}
A matrix unit that changes the number of ones has zero expectation.
Otherwise partition the exterior by the nearest zero on each side of the interval.
Both are within three sites since $111$ has zero probability.
The resulting two strings have the same number of zeros and the same length, so their logical words have equal length and total.
Invalid parses have zero contribution by positivity.
This proves existence of $\varphi$ and the reduction of local expectations in \thmref{thm:binary}.

\subsection{A criterion for purity after encoding}\label{sec:shift}
A decomposition of the encoded state might distinguish positions inside a code word.
We exclude this possibility by implementing a shift away from the ends of a long interval.

The charge of a logical word is the sum of its letters and that of a binary word is the number of ones.
A rotation through $\xi$ multiplies a word of charge $k$ by $e^{ik\xi}$.
Call an operator neutral if it preserves charge and let $\mathcal N$ be the norm closure of the neutral local binary algebra.
Write $\tau$ for the right shift of observables.

\Needspace{13\baselineskip}
\begin{lemma}[Local implementation of a shift]\label{lem:shift}
\normalfont
Let $\varphi$ be invariant under translations and charge rotations, supported on binary strings without $111$, and related to $\omega$ by Eq.~\eqref{eq:anchor} for every anchor.
Suppose $\omega$ is pure and its interval matrices vanish between different labels $L_I$.
Assume $\lambda$ has infinite order and the largest label mass on $m$ letters is $O(b^{-m})$ for some $b>1$.
If neutral local contractions $V_N$ satisfy
\begin{equation}\label{eq:shift}
 V_N A=\tau(A)V_N\quad\text{eventually for every fixed neutral local }A,
 \qquad \liminf_N\operatorname{Re}\varphi(V_N)>0,
\end{equation}
then $\varphi$ is pure on the full binary chain.
\end{lemma}
\begin{proof}
\topic{Invariant components.}
First suppose that $0\le\gamma\le\varphi$ on $\mathcal N$ and that $\gamma$ is translation invariant.
Apply $2\gamma$ to the operators on the left in Eq.~\eqref{eq:anchor} to obtain a functional on the logical algebra preserving total charge.
For a fixed number of letters the coded matrix units form orthogonal blocks indexed by total, since different totals place the last numbered zero at different sites.
This gives positivity and domination by $\omega$.

Extend right by summing over the next complete code.
On the left sum over a common letter $j$, moving the anchor to $x-1-j$ by invariance.
Its code ends at $x$, partitioning by the preceding zero.
Domination kills missing cases.

This defines a functional on the logical neutral algebra.
Averaging over logical charge rotations extends it under the invariant state $\omega$.
Purity and the nearest-zero partition force $\gamma$ proportional to $\varphi$.

\topic{Arbitrary components on the neutral algebra.}
Represent $\mathcal N$ cyclically with vector $\Omega$, translation unitary $U$ fixing $\Omega$ and weak closure $M$.
An invariant positive contraction $T\in M'$ gives the dominated functional $A\mapsto\langle\Omega,T A\Omega\rangle$.
The preceding argument and cyclicity make $T$ scalar.
The same holds for any invariant element of $M'$ by linearity.

Take a weak operator limit point $V\in M$ of the contractions in Eq.~\eqref{eq:shift}.
It intertwines every neutral observable with its translate.
A weak limit point $W$ of the averages of $U^j V U^{-j}$ for $0\le j<k$ as $k\to\infty$ is invariant and still intertwines.
Its expectation has positive real part.
Thus $U^*W\in M'$ is invariant and is a nonzero scalar.
It follows that $U\in M$, so every member of $M'$ is invariant and scalar.
This proves purity on $\mathcal N$.

\topic{Observables that change the count.}
Consider two matrix units at separation $l$ with opposite nonzero count changes.
Fix the nearest zeros on both sides of each insertion.
There are $O(l)$ possible logical lengths $m\ge l/3-O(1)$ for the common middle word.
The left insertion has distinct logical lengths $a,a'$, so label equality fixes the middle weighted sum by its nonzero coefficient $\lambda^a-\lambda^{a'}$.
Its ordinary sum is the physical middle length minus $m$.

At each $m$ Cauchy--Schwarz bounds the absolute sum by the geometric mean of two diagonal masses, each at most half the single-label probability by Eq.~\eqref{eq:anchor}.
Summing the exponential bound over the allowed lengths gives decay.

Local operators of a fixed charge are linear combinations of the corresponding matrix units.
Thus the charged correlations satisfy Lemma~\ref{lem:torus} for the number rotations of $\varphi$.
Together with purity on $\mathcal N$ this gives full purity.

\end{proof}

\subsection{Two changes of length implement the shift}\label{sec:construction}
We verify Lemma~\ref{lem:shift} with one length increase and one length decrease.
The phase estimates control the error as both changes move away from the central interval.

The root $\lambda$ has infinite order by irreducibility and the real conjugate $\beta>1$.
The estimate of \sect{sec:spectral} supplies the label bound in Lemma~\ref{lem:shift}.
To verify Eq.~\eqref{eq:shift}, use the two logical words
\[
 u=000\,10001\,000,\qquad v=000\,01110\,000 .
\]
Their middle difference is the coefficient list of $p$.
Hence they have the same weighted sum and $c(v)$ is one site longer than $c(u)$.
For $k=4N$ and every logical word $w$ of length $k$, both labels agree in the replacement
\[
                     u\,w\,v\longmapsto v\,w\,u .
\]
In the stationary law the two words have equal probabilities even with any specified common exterior.
The leading three zeros of each end word reset the age, with equal probability for either choice at each entering age.
The rest of that word has fixed positive probability after the reset and ends at a reset.
The two factors exchange places.
In particular the source event summed over $w$ has probability bounded below independently of $k$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.87cm,y=.87cm, every node/.style={font=\small}]
\draw (0,1) rectangle (13,1.85);
\draw (3,1)--(3,1.85) (9,1)--(9,1.85);
\draw (0,-1) rectangle (13,-.15);
\draw (4,-1)--(4,-.15) (10,-1)--(10,-.15);
\node at (1.5,1.42) {$c(u)$};
\node at (6,1.42) {$c(w)$};
\node at (11,1.42) {$c(v)$};
\node at (2,-.58) {$c(v)$};
\node at (7,-.58) {$c(w)$};
\node at (11.5,-.58) {$c(u)$};
\draw[pathline] (3,1)--(4,-.15);
\draw[pathline] (9,1)--(10,-.15);
\node at (6.5,.43) {one site to the right};
\end{tikzpicture}
\caption{The outer endpoints stay fixed.
The two changes have opposite effects on length and translate the common middle.
The drawing shows relative lengths only.}\label{fig:shift}
\end{figure}

\topic{The operator.}
For an anchor $a$ with $-2N\le a<-N$, require a zero at $a$, then $c(u)$, then a middle string ending at its $k$-th zero, then $c(v)$.
Allow every middle string of length at most $3k$ with this property, including runs of more than two ones.
Exchange the end codes as in Figure~\ref{fig:shift}.
The location of the numbered zero distinguishes the domains belonging to different lengths and likewise their images.
This defines a neutral local partial isometry.

For a valid parse let $D_M$ be the target phase minus the source phase at cutoff $R\le M$.
Multiply by $e^{iD_M}$ before exchanging.
Only triples meeting a changed site contribute.
Read at most $3M$ extra sites per end, setting $D_M=0$ if exterior parsing fails.

For fixed $N$, left extensions shift the anchor by their coded length and right extensions append codes.
The entry in Eq.~\eqref{eq:condition} has opposite phase and conditional source probability as modulus by the reset argument.
Mean-square convergence for finitely many words and Eq.~\eqref{eq:anchor} thus give half the source probability in the limit.
Translation invariance allows one $M_N$ with error below $1/N$ for every anchor.

\topic{Removing dependence on the center.}
For $h=\lfloor\log N\rfloor$ mark codes ending in $[-h,h]$ and the first ending after $h$, whose initial ones may be inside.
Omit triples touching marked codes.
Parse invalid middles by zeros too, assigning two to longer runs of ones.
For large $N$ the middle covers the window since it starts at $a+1+|c(u)|$ and spans at least $4N$ sites.

A neutral change preserves the window's zero count, hence the marked indices, unmarked letters and domain test.
Thus $V_{N,a}$ intertwines the entire neutral window algebra, even for matrix units taking valid inputs outside the code.

\topic{The cost of deleting phase terms.}
Average over anchors to obtain $V_N=N^{-1}\sum_a V_{N,a}$.
We bound the error on the source event using the same logical sequence for all anchors, starting $u$ at logical index one.
There are at most $2h+2$ marked indices per anchor.
Each candidate index $j$ occurs for at most $2h+4$ anchors because its physical endpoint translates by one at each step and a valid code has length at most three.
Its logical distance from the modified ends is at least a constant times $N$.

For fixed $j$, let $Y_j$ sum the phase difference terms involving $j$ before deletion.
Each such term also touches a changed end index $i$.
Terms with another end index contribute $O(N^{-\alpha})$ in total.
The other terms for fixed $i$ give a bounded multiple of $X_j\sum_l b_{ijl}X_l$ with deterministic coefficients satisfying
\[
 |b_{ijl}|\le C(1+\max\{|i-j|,|i-l|\})^{-\alpha},
 \qquad \sum_l |b_{ijl}|^2=O(N^{1-2\alpha}).
\]
Substitute the prescribed end letters, bound $X_j$ by a constant and drop the source indicator in the absolute moment.
The second moment bound of \appref{app:limits} gives $\E[\one_{\rm source}|Y_j|]=O(N^{1/2-\alpha})$ uniformly in $M_N$.
There are $O(N)$ candidate indices and their multiplicities can be bounded before averaging over the logical law.
Triples with two marked indices are counted twice and contribute at most $O((1+h)^2 N^{-\alpha})$ per anchor.
Using $|e^{ix}-e^{iy}|\le|x-y|$ gives a total error in the averaged expectation of order
\[
        O\big((1+h)N^{1/2-\alpha}+(1+h)^2N^{-\alpha}\big)=o(1).
\]
This proves Eq.~\eqref{eq:shift}, so Lemma~\ref{lem:shift} gives purity.

\subsection{Entropy per qubit}
We compare a long binary interval with the logical words it contains.
The typical length per logical site gives the factor of two in the von Neumann density.

Write $s_\varphi$ for the binary entropy density, which exists by subadditivity.
Let $\rho_{L|i}$ be the block state conditional on reading $i$ just to its left.
Translates of a local operator converge weakly to its mean times the identity, since each limit commutes with all local operators and the state is pure.
Thus a distant fixed block recovers its original marginal under either conditioning.
Tiling by such blocks and then increasing their length gives the first bound below, and binary mixing gives the second.
\[
 \limsup_L L^{-1}S(\rho_{L|i})\le s_\varphi,\qquad
 0\le S(\rho_L)-\tfrac12\sum_{i=0}^1 S(\rho_{L|i})\le\log2 .
\]
Both conditional rates therefore equal $s_\varphi$.

Condition on an anchor and take $m=\lfloor(1/2-\varepsilon)L\rfloor$ for $0<\varepsilon<1/6$.
The length $l$ of the first $m$ codes satisfies $|l-2m|\le\varepsilon L$ with probability tending to one.
Indeed Eq.~\eqref{eq:anchor} gives the logical law, its mean letter is one and the variance of the sum is $o(m^2)$ by the same weak convergence argument.

Resolve the position $l$ of the $m$-th zero when $|l-2m|\le\varepsilon L$, combining all failures into an outcome of probability $\delta_L=o(1)$.
Pinching averages at most $L+1$ unitaries with roots of unity on these projections.
By Eq.~\eqref{eq:anchor}, tracing out the suffix on success gives the coded block of $\rho_m$ with total $l-m$.
Distinct totals have no coherence, so the outcome probabilities and their Shannon terms agree.
The entropy triangle inequality costs at most $(L-l)\log2$ per normalized success.
Together with the worst failure cost this gives
\[
 |S(\rho_{L|\mathrm{anchor}})-S(\rho_m)|
 \le \log(L+1)+(3\varepsilon L+2)\log2+\delta_L\max(L\log2,m\log3).
\]
Divide by $L$, then send $\varepsilon\downarrow0$ to obtain $s_1^\varphi=s_\varphi=(\log\beta)/2$.

\subsection{The gap between order one and higher orders}\label{sec:binaryrates}
The preceding argument discards events of vanishing probability.
For $a>1$, such events can dominate the sum of the $a$th powers of the eigenvalues.
A string of $m$ qutrits with total slightly above $m$ occupies more than $2m$ qubits.
The resulting reduction in the number of qutrits per qubit is linear in the excess, whereas the exponential cost of shifting the bit mean is quadratic.
The proof must also control the spectrum inside each label after averaging over exterior spins.

\appref{app:binaryrates} gives an exact formula for $s_a^\varphi$ in terms of classical label probabilities at fixed encoded length.
It proves the strict upper bound for each fixed $a>1$ and the uniform lower bound in \thmref{thm:binary}.
In particular the largest eigenvalue decays exponentially, at a rate strictly below the von Neumann entropy density.

\section{Rényi entropy densities at half filling}\label{app:binaryrates}
Here we complete \thmref{thm:binary}.
Fix $1<a\le\infty$ and put $b_a=1-1/a$, with $1/\infty=0$.
Write $\|\cdot\|_a$ for the $\ell^a$ norm of a vector or the Schatten $a$-norm of a matrix, the corresponding norm of its singular values.
Then $S_a(\rho)=-\log\|\rho\|_a/b_a$.

\topic{Probabilities at fixed encoded length.}
Write $p_m(y)=\nu(L_{[1,m]}=y)$ for the probability of a qutrit label and $y_2$ for its total coordinate.
A word with this label encodes into $\ell=m+y_2$ qubits.
Define
\[
 W_a(m,\ell)=\big\|(p_m(y))_{y_2=\ell-m}\big\|_a,\qquad
 V_a(\ell)=\max_{\lceil\ell/3\rceil\le m\le\ell} W_a(m,\ell).
\]
We prove existence of both limits in
\begin{equation}\label{eq:binaryrate}
 s_a^\varphi=\lim_{L\to\infty}\frac{S_a(\rho_L^\varphi)}L
       =-\frac1{b_a}\lim_{\ell\to\infty}\frac{\log V_a(\ell)}{\ell}.
\end{equation}

\topic{An upper bound on the norm.}
Fix the nearest exterior zeros at distances $i,j\in\{1,2,3\}$ from the endpoints.
An interval word $w$ of fixed weight $|w|_1$ then specifies
\[
   1^{i-1}w1^{j-1}0,\qquad
   \ell=L+i+j-1,\qquad m=L-|w|_1+1 .
\]
Valid strings inject into $m$ qutrit letters of total $\ell-m$.
Different weights do not interfere.
By Eq.~\eqref{eq:anchor} this sector is half a coordinate compression of the corresponding total block of $\rho_m$, a direct sum of positive matrices of traces $p_m(y)$.
Compression cannot increase the norm by the eigenvalue variational principle.
Summing over nine end pairs and $L+1$ weights gives
\begin{equation}\label{eq:binaryupper}
 \|\rho_L^\varphi\|_a\le \tfrac92(L+1)\max_{1\le j\le5} V_a(L+j).
\end{equation}
By \thmref{thm:spectrum} and its proof, $p_m(y)\le C\beta^{-m}$.
Since the label masses sum to one, $V_a(\ell)\le C^{b_a}\beta^{-b_a\ell/3}$.
This proves the lower bound on the entropy density even for the limit inferior.

\topic{Independent blocks separated by a fixed word.}
Recall the matrices $T_u$ and stationary row $\sigma$ from \sect{sec:local}.
The word $h=000111$ has encoded length nine.
Observing three zeros forces age zero with positive probability from every state.
Observing a one permits every digit transition because $0<\theta<1$.
In three steps from zero we can reach any age by staying at zero and then advancing.
Hence $T_h$ has rank one and $T_h\ge c\one\sigma$ entrywise for some $0<c\le1$.

Fix $m,\ell$ with $W_a(m,\ell)>0$.
Restrict the binary interval to a leading zero followed by the encoding of the logical word
\[
 h\,u_1h\,u_2h\cdots u_kh\,0^p,\qquad
 L=1+9+k(\ell+9)+p,\quad 0\le p<\ell+9,
\]
where each $u_i$ has $m$ letters and total $\ell-m$.
Each list $\mathbf y=(y^{(1)},\ldots,y^{(k)})$ of block labels specifies an orthogonal subspace.
All words in it have the same full label since the logical positions are fixed.
Let $w_{\mathbf y}$ be the trace of the compression to this subspace and $\sigma_{\mathbf y}$ the normalized compression when $w_{\mathbf y}>0$.
By Eq.~\eqref{eq:anchor} and the entrywise bound on each $T_h$,
\[
 w_{\mathbf y}\ge\tfrac12 c^{k+1}\nu(0^p)\prod_{i=1}^k p_m(y^{(i)}).
\]
For fixed $\ell$ the factor $\nu(0^p)$ is bounded below by a positive constant.

\topic{Uniform entropy bound inside each compression.}
We show that $S(\sigma_{\mathbf y})=o(k)$ uniformly in the label list at fixed $m,\ell$.
Work on the logical interval $J$ between the anchor and the end, using the isometry that encodes each block.
Conjugate away the phase from triples entirely inside $J$.
Given $\mathbf y$ and the fixed letters, the logical blocks are independent of each other and of the exterior.
Indeed in any cylinder probability the rank-one matrices $T_h$ separate the matrix product into one scalar per block and exterior factors.
Let $p_i$ be the resulting law of block $i$ and set $v_i(u)=\sqrt{p_i(u)}$.

The exterior spins need not have their stationary law under this conditioning.
For any two words $u,v$ we have $\nu(uv)\le\nu(u)\nu(v)/\min_j\sigma_j$, since each entry of $T_v\one$ is bounded by $\nu(v)/\min_j\sigma_j$.
Thus, given any interior word of positive probability, either exterior half has law dominated by its original marginal times this constant.
By \appref{app:limits} and the triangle inequality for the two halves,
\[
  \left\|\sum_{x\notin J} a_x X_x\right\|_{L^2}
         \le C_0'\left(\sum_{x\notin J}|a_x|^2\right)^{1/2}
\]
uniformly over the conditioning.

Compare two words with the same label in a block $B$ at distance $d>2m$ from the exterior.
Keep all other logical letters fixed inside $J$.
The remaining phase difference $D$ contains only triples meeting both $B$ and the exterior.
We claim that $\|D\|_{L^2}\le C_m d^{1/2-\alpha}$.

For two exterior indices, fix the radial coefficient at a common origin in $B$.
The leading sum vanishes by equality of the total and the weighted sum.
The dyadic row estimate of \appref{app:limits} applies with the uniform second moment bound above.
At scale $T$ each of $O(T)$ rows has $O(T)$ coefficients of size $O_m(T^{-1-\alpha})$.
Bounding one spin by one and summing the row norms gives $O_m(T^{1/2-\alpha})$.
At the cutoff, incomplete sums have an extreme exterior index in $O_m(1)$ positions, giving the same bound with coefficients $O_m(T^{-\alpha})$.
Opposite exterior halves give exact cancellation.
Sum the dyadic bounds from scale comparable to $d$.

For one exterior index $x$ at distance $R$ from $B$, first remove the cutoff at fixed $J$ by square summability in $x$.
Two sites in $B$ contribute a coefficient $O_m(R^{-\alpha})$ to $X_x$.
For one site in $B$ and a further interior site $j$ outside $B$, cancellation and the derivative of the power give a bound $C_m(R+\operatorname{dist}(j,B))^{-1-\alpha}$.
Indeed the diameter is at least half the sum of these distances.
Summing absolutely over $j$ gives $O_m(R^{-\alpha})$ even for atypical interior words.
The second moment estimate in $x$ proves the claim.

By Eq.~\eqref{eq:condition}, the overlap of the conjugated marginal of block $i$ with $v_i$ is the mean of $\cos D$ over two independent words of law $p_i$, the common remaining words and the exterior.
This follows by taking the partial trace with identical words on both sides outside $B$ in $J$.
The deficit $e_i$ of this overlap from one is at most $\E D^2/2$ and tends uniformly to zero with $d$.
Dephasing in a basis starting with $v_i$ bounds the marginal entropy by $h_2(e_i)+e_i m\log3$, where $h_2$ is binary entropy.
Only boundedly many blocks are within any fixed distance of the exterior.
Subadditivity in the conjugated state gives the uniform $o(k)$ estimate.

\topic{Existence of the rates.}
Take the union of the eigenbases of the compressions and complete it to a basis.
For finite $a$, convexity bounds the sum of powers of the diagonal entries by the trace of the power.
At infinity use the largest diagonal entry.
Since $\|\sigma_{\mathbf y}\|_a\ge e^{-b_a S(\sigma_{\mathbf y})}$, summing over lists or taking their maximum gives
\[
 \|\rho_L^\varphi\|_a\ge
 \tfrac12 c^{k+1}\nu(0^p)e^{-o(k)} W_a(m,\ell)^k .
\]
At fixed $m,\ell$ the lower limit of $L^{-1}\log\|\rho_L^\varphi\|_a$ is therefore at least
\[
                 \frac{\log c+\log W_a(m,\ell)}{\ell+9}.
\]
The same lower bound holds for the lower limit of $L^{-1}\log V_a(L)$.
Use the concatenation without the initial binary zero, taking $L=9+k(\ell+9)+p$.
All lists have the same logical length and total, and each list determines the full label.
Merging their nonnegative masses can only increase the vector norm.
Maximize the bound over $m$ and take $\ell$ along a sequence attaining the upper limit of $\ell^{-1}\log V_a(\ell)$.
These ratios are bounded below by the contribution of the all-zero word, using the self-loop at zero.
Together with Eq.~\eqref{eq:binaryupper} this proves Eq.~\eqref{eq:binaryrate}.

\topic{Strict decrease from order one.}
For comparison only, increase the probability of each independent bit from $\theta$ to $\theta+\delta<1$.
Under the new law the total per letter tends to $1+\delta$, and the log likelihood ratio of the new joint law to the old one per letter tends to
\[
 D_\delta=(\theta+\delta)\log\frac{\theta+\delta}{\theta}
 +(1-\theta-\delta)\log\frac{1-\theta-\delta}{1-\theta}.
\]
Both unscaled sums have variance $O(m)$ by the digit covariance bound and bit independence.
Chebyshev's inequality gives simultaneous per-letter errors at most $m^{-1/4}$ with probability tending to one.
Changing back to the original law and choosing the most probable of at most $2m+1$ totals yields an encoded length $\ell_m=(2+\delta+o(1))m$ with probability at least $\exp[-mD_\delta-o(m)]$.
There are at most $C'(m+1)^3\beta^m$ labels by \sect{sec:spectral}.
The power mean inequality, including the maximum at infinity, gives
\[
 W_a(m,\ell_m)\ge\exp[-m(D_\delta+b_a\log\beta)-o(m)].
\]
For every fixed $a>1$, Eq.~\eqref{eq:binaryrate} now gives
\[
 s_a^\varphi\le\frac{\log\beta+b_a^{-1}D_\delta}{2+\delta}<\frac{\log\beta}{2}
\]
for sufficiently small $\delta>0$ since $D_\delta=O(\delta^2)$.

\section{Spin singlets and lower-dimensional restrictions}\label{app:observations}
Both applications use local encodings of a state whose entropy density is known.
In the first case we change the hopping energy and in the second we remove information from every prescribed set of hyperplanes.

\subsection{Rotations of fermionic singlets}
We prove Corollary~\ref{cor:hopping} by starting with empty and doubly occupied sites.
We calculate the response of hopping and double occupancy to local rotations.
\begin{proof}[Proof of Corollary~\ref{cor:hopping}]
Use a copy of Eq.~\eqref{eq:code} on every first-axis line.
Identify zero with vacuum and one with $|p\rangle=c^\dagger_{x\uparrow}c^\dagger_{x\downarrow}|0\rangle$.
Each occupied site has even parity, so permuting sites across a seam contributes no sign.
The two basis states are spin singlets.
Compressing any local observable to these subspaces gives a binary calculation, retaining the fermionic signs within its support.

A positive functional dominated by the limiting state is supported on the same two-dimensional subspaces by Cauchy--Schwarz.
Their embedded matrix units are even and commute at different sites.
Enlarging a region inserts extra support projections without changing the functional.
Its compression is therefore dominated by the pure product of binary lines, hence scalar relative to that state.
This proves purity on the full fermionic algebra.
The initial cube entropy is the number of lines times the binary interval entropy.

For each oriented link order $x$ before $y$ and put
\[
   d=|p,0\rangle,\qquad d'=|0,p\rangle,\qquad
   s=(|\uparrow,\downarrow\rangle-|\downarrow,\uparrow\rangle)/\sqrt2 .
\]
Conditional on vacancies at $x-e,y+e$, rotate the two singlets and fix their orthogonal complement.
\[
 (d,s)\longmapsto(d\cos\gamma_e+s\sin\gamma_e,\ s\cos\gamma_e-d\sin\gamma_e).
\]
These even gates conserve number and commute with common spin rotations.
Apply all translates in one layer per axis, in fixed order on tori of periods at least four.
At cyclic distance one or two the active spaces are orthogonal by conflicting vacancy tests.
At distance three only vacancy tests overlap, and beyond three the supports are disjoint.
Thus each layer commutes internally.

Reversing the layers brings only finitely many gates into any local observable.
The inverse gives an automorphism, preserving purity.
Only $O(L^{D-1})$ gates cross a cube of side $L$.
Removing the affected sites of one gate leaves the same marginal before and after, bounding its entropy cost by a constant via the entropy triangle inequality.

Take the local limit before varying the angles.
At zero angles hopping has zero mean by site parity.
Direct anticommutation gives $T_{xy}d=T_{xy}d'=\sqrt2\,s$.
A generator on any other link cannot restore even occupancy at both sites.
With the two outer vacancies the cross entry between $d$ and $d'$ vanishes.
On distinct lines this follows from the line totals.
Along a line $0100$ and $0010$ encode $10$ and $01$ after the first zero, so their labels differ and Eq.~\eqref{eq:anchor} gives zero.
Let $p_e$ be the initial probability of $(0,p,0,0)$ on the four sites.
Across lines $p_e=1/16$, and along a line $p_e=\nu(10)/2>0$.
Thus the rotated state $\omega_\gamma$ satisfies
\[
 \left.\partial_{\gamma_f}\omega_\gamma(T_{0,e})\right|_0
   =2\sqrt2\,\one_{\{e=f\}}p_e,\qquad
 \left.\partial_{\gamma_f}\omega_\gamma(D_0)\right|_0=0 .
\]
The second identity follows from the two single occupations produced by the generator.
All hopping expectations are positive at sufficiently small common positive angles.
For the Hubbard energy after Corollary~\ref{cor:hopping}, the derivative along the common angle at zero is $-2\sqrt2\sum_e t_e p_e<0$.
\end{proof}

\subsection{Identical states on unions of hyperplanes}
We prove \thmref{thm:planes} by encoding each input site in several registers.
Their placement controls both the information on a union of hyperplanes and the entropy cost at a cube boundary.
\begin{proof}[Proof of \thmref{thm:planes}]
\topic{Splitting a site.}
Let $h=bD$, $n=2h+1$ and choose a prime $q\ge n$.
Use the polynomial code of Cleve, Gottesman and Lo~\cite[proof of Theorem~5, Eq.~(5)]{cgl}, restricted to three input symbols.
For $s=0,1,2$ define an isometry into $n$ registers of dimension $q$ by
\[
 V\ket{s}=q^{-h/2}\sum_{c\in\mathbb F_q^h}
 \bigotimes_{t=0}^{n-1}\ket{f_{s,c}(t)},\qquad
 f_{s,c}(t)=s t^h+\sum_{i=0}^{h-1} c_i t^i .
\]
Agreement at $h+1$ distinct points determines the polynomial, so the vectors are orthonormal.
Keep any $l\le h$ registers and trace the others out of $V\ket{s}\!\bra{s'}V^*$.
The trace forces equality at $n-l\ge h+1$ points, hence $s=s'$ and equal coefficients.
The remaining $l$ evaluations are uniform by interpolation with the $h$ free coefficients.
Thus the reduced operator is $\one_{\{s=s'\}}q^{-l}\one$.
This calculation also applies to an input entangled with other sites.

\topic{Placing the registers.}
At every site $x$ apply $V$ and send register $t$ to slot $t$ of the site
\[
             x+v(t),\qquad v(t)=(t,t^2,\ldots,t^D).
\]
These offsets are ordinary integer vectors.
Each site receives exactly one register in each slot and has dimension $q^n$.
An affine hyperplane meets any translate of the offsets at most $D$ times, because its nonzero normal gives a nonconstant polynomial of degree at most $D$.
Even a union of $b$ hyperplanes therefore sees at most $h$ registers of any one input.
The reduced maps just computed erase all input dependence and give the product of normalized identities on the observed registers.

\topic{Purity and local evaluation.}
Any component of the embedded state is supported on the three input levels at each site and hence on their product on every finite set.
Compression would decompose the pure input.
Adjoining pure ancillas and applying a unitary now implements the site isometry.
The register permutation and its inverse have finite displacement.
These operations preserve purity and commute with translations.

Reduce the offsets modulo the torus periods.
For all sufficiently large periods each fixed observable pulls back to the same local input observable.
Norms of the vectors are unchanged, so the input equations give exact closure.

\topic{Entropy in the bulk and at the boundary.}
For $C=\lceil\max_t\|v(t)\|_2\rceil$, all registers of the concentric cube of side $m-2C$ lie in $B_m$ and retain its input spectrum.
The remaining $O(m^{D-1})$ registers give, by Lemma~\ref{lem:ancilla},
\[
 S_a(\rho^{\rm out}_{B_m})=S_a(\rho^{\rm in}_{B_{m-2C}})+O(m^{D-1}).
\]
This yields the volume law for \thmref{thm:robust} and the area upper bound for product input $\ket0$.

In $B_m=\{0,\ldots,m-1\}^D$ each input on the face $x_1=m-1$ contributes only register $t=0$.
For product input these registers are maximally mixed and independent of the rest, contributing $m^{D-1}\log q$.

\topic{The circuit comparison.}
The measurement groups in \sect{sec:robust} on the inner cube can be measured on the encoded cube.
Collect the registers of each required input and apply a local decoder that inverts $V$ on its image and gives a fixed state on the orthogonal complement.
This enlarges each support by only a constant and recovers the original joint distribution exactly on the target.
The groups still have a gap proportional to $m$ in the slab normal, so the output of every such circuit on the $q^n$-dimensional sites gives a product between the groups.
The same measurement argument proves the trace-distance conclusion.
\end{proof}

\addtocontents{toc}{\protect\medskip\protect\noindent\protect\textbf{Constraints and attainable densities}\protect\par}
\section{Memory and phase at fixed spin probabilities}\label{app:necessity}
We prove Proposition~\ref{prop:minimal} and the phase rank bound.
The first assertion is a finite word test and the remaining estimates concern an interval cut.

\topic{A run test and a dimension test.}
Write $h=n-2$.
From age $j\le h$ precisely $h-j$ consecutive ones are possible before a forced zero, and from age $h+1$ the next digit is also zero.
Three zeros synchronize every initial age at zero.
The stationary law visits this age, all continuation edges have positive probability, and a spin two requires both a digit one and a bit one.
Thus the maximum run of twos is exactly $h$.

For the digit law take prefix rows and suffix columns
\[
 \{000\,1^j:0\le j\le h\}\cup\{000\,1^h0\},\qquad
 \{1^k:0\le k\le h\}\cup\{01\}.
\]
The prefixes reach all $n$ ages.
Reversing the first $h+1$ columns gives a triangular leading block with positive diagonal by the run test.
The last conditional row agrees there with age $h$ but allows $01$, forbidden at age $h$.
Scaling by positive prefix probabilities preserves rank $n$.

Every matrix representation factors this matrix through its state space.
Extreme spins specify both inputs, so $T_0/(1-\theta),T_2/\theta$ recover digit matrices from spin matrices.
Conversely the $n$ age matrices with bit weights suffice (\sect{sec:local}).

\topic{Pair phases.}
For two words on $I$ the crossing part $D$ of the relative phase is linear in the exterior $X_j$.
The covariance estimate of \appref{app:limits} gives, uniformly on large rings,
\[
 \|D-D^{(\le R)}\|_2\le C_I\Big(\sum_{r>R}|J_r|^2\Big)^{1/2}.
\]
The same bound holds for matrix entries tested against cylinders of modulus at most one, by $|e^{ix}-e^{iy}|\le|x-y|$ and the arithmetic--geometric mean bound on the two diagonal weights.

Take the ring limit first.
With probability tending to one as $R\to\infty$, the two exterior strips of length $R$ each contain three consecutive zero spins.
Both paths restart there at age zero, enforcing the cyclic reset constraint and fixing the conditional probabilities from the intervening spins.
With truncated interior and crossing phase $\Phi_R$, the conditional matrix is then
\[
 K_I^{(R)}(t)=v_R(t)v_R(t)^*,\qquad
 v_R(t)_u=\sqrt{\pi_I(u\mid t)}\,e^{i\Phi_R(u,t)} .
\]
The error bound is uniform over exterior cylinder tests of modulus at most one.
By density it bounds the $L^1$ error of each conditional entry, including a vanishing error for the missing resets.
A common subsequence converges almost surely on all finitely many entries, so the trace-one limit still has rank one.
Hence $m s_1\le I_m+\E S(K_I)=O(1)$ by Lemma~\ref{lem:exterior}.

\topic{The cost of a phase across a cut.}
For a mixture of $K$ product laws each nonzero row has exterior law $\sum_i w_i(u)Q_i$ with fixed $Q_i$.
At resolution $j\ge0$, record the positive weights' indices, round all but the last positive weight down in steps of $1/(2K\,2^j)$ and assign the remainder to the last.
This gives at most $D_j=2^K(1+2K\,2^j)^{K-1}$ laws at $\ell^1$ error $\le2^{-j}$ without enlarging support.

Keep row masses and multiply the square-root array entrywise by a rank-$r_{N,m}$ phase extension.
Expanding both factors gives rank at most $r_{N,m}D_j$.
The squared Frobenius error is at most $2^{-j}$ by $(\sqrt x-\sqrt y)^2\le|x-y|$.

Draw index $i$ with probability $\lambda_i$ from the decreasing interval spectrum.
For $J=\min\{j:i\le r_{N,m}D_j\}$, projecting onto the approximating column space gives
\[
 \Pr(J>j)\le 2^{-j},\quad \E J\le2,\quad
 S_1=H(i)\le H(J)+\log r_{N,m}+\E\log D_J=\log r_{N,m}+O_K(1).
\]
Indeed comparison with $2^{-j-1}$ gives $H(J)\le(1+\E J)\log2$.

For the degree-$n$ ring the two arc weights factor given boundary ages and the nonempty set of arcs containing a reset.
This gives $K\le3n^2$ even after adding bits and observing the sums.
Without a phase $r_{N,m}=1$ gives a uniform entropy bound.
Otherwise use entropy continuity at fixed $m$ in the local limit, then take the lower limit in $m$.

\topic{The cost at fixed error.}
For joint law $\nu$ and phase $F$ put $A=\sqrt\nu\,F$ entrywise.
With unrestricted complex approximants define
\[
 k_\epsilon=\min_{\|A-B\|_{\rm F}\le\epsilon}\operatorname{rank}B,\qquad
 r_\epsilon=\min_{\sum\nu|F-G|^2\le\epsilon^2}\operatorname{rank}G .
\]
Round each conditional weight down or up in steps $1/L$ for $L=\lceil K/\delta^2\rceil$.
Keep the row masses without renormalizing.
These arrays bracket $\nu$ with square roots within $\delta$ of $\sqrt\nu$ in Frobenius norm.
Each rounded weight vector fixes a row up to scale, so the roots and their entrywise reciprocals (zero at zero) have rank at most $T=(L+1)^K$.
Thus
\[
        k_{\epsilon+\delta}\le T r_\epsilon,\qquad
        r_{\epsilon+\delta}\le T k_\epsilon .
\]
For the first inequality multiply $G$ by the lower square root.
For the second divide a rank-$k_\epsilon$ approximant to $A$ by the upper square root.
In either case the weight ratio in the error term is at most one, the rounding costs at most $\delta$, and multiplying two separated expansions multiplies their rank bounds.

The squared error at rank $k$ for $A$ is $1-p_k$ by projection onto its leading left singular vectors.
For fixed $m$, the ordered squared singular values converge as $N\to\infty$.
Below rate $\log\beta_n$ the retained mass tends to zero in the successive limits.
Above this rate the lost mass tends to zero by \sect{sec:probprojection}.
Apply the two inequalities with $0<\delta<\min\{\epsilon,1-\epsilon\}$.
Since $T$ is independent of $m,N$, the two rates claimed in \sect{sec:necessary} follow.

\section{Placement and realization of the full profile}\label{app:placement}
We prove a common purity criterion and apply it first to the two simpler placements of \sect{sec:placement}, including Proposition~\ref{prop:spacing}.
The last three subsections give the cycle construction and its spectral estimates.

\subsection{A sufficient condition for purity under placement}
A mark belongs to a finite alphabet and designates at most one of finitely many types.
A site without a type carries a one-dimensional register.
For each type $j$ let the count be the number of its starts.
Call an operator neutral if it preserves every count.
Equivalently it is fixed by the on-site rotations which multiply each type by its own phase.
On the infinite chain take the norm closure of the local neutral algebra.

For a register chain with interval matrices $\sigma_m$, fix words $x,x',y,y'$ of lengths satisfying $|x|\ne |x'|$ and $|x|+|y|=|x'|+|y'|$.
The condition on a displaced list is
\begin{equation}\label{eq:shiftzero}
  \lim_{l\to\infty}
   \sum_{|w|=l}\sigma_{|x|+l+|y|}(xwy,x'wy')=0 .
\end{equation}
At any $l$ the sum has modulus at most one by positivity and Cauchy--Schwarz.

\begin{lemma}[Placement on ordered subsets]\label{lem:place}
Require each finite mark vector and each register vector to be normalized and fixed by cyclic translation, including its phase.
Suppose the mark vectors have fixed counts tending to infinity and a local limit $\kappa$ pure on the neutral algebra.
In its diagonal law let each type occur infinitely often in both directions almost surely.
For each type suppose the register vectors have a pure translation-invariant local limit satisfying Eq.~\eqref{eq:shiftzero}.
Then the product of amplitudes described in \sect{sec:place} has a pure translation-invariant local limit with Eq.~\eqref{eq:placing}.
\end{lemma}

\begin{proof}
Summing first over the register lists proves normalization.
Translation cyclically permutes each list, so the vector is invariant.
Start the cyclic order just before the interval.
A common exterior forces equal interior counts and matches the exterior register lists at identical indices.
Tracing it out proves Eq.~\eqref{eq:placing} in finite volume and then at fixed $m$ in the limit.
Write $\varphi$ for this limit.

\topic{Neutral operators.}
Lift each neutral mark matrix unit to transport the register lists in order, acting as the identity on them.
The lifts agree on larger intervals because each count is unchanged.
A positive functional $\gamma\le\varphi$ on the neutral algebra restricts on the lifts to $c\kappa$ by purity.
We show that its values on all neutral operators are fixed by $c$.

Fix a positive neutral mark operator $C$ on $I$.
Index each register list from the left edge of $I$, with indices zero immediately left and one immediately right.
Realize a finite register operator $B$ in the window enlarged by $L$ on both sides, setting $B_L=0$ on words missing a required index.
Then $\|B_L\|\le\|B\|$ and $[B_L,C^\uparrow]=0$ by count preservation on either side of the edge.
Nested realizations agree on the diagonal projection onto words containing all requested indices in the smaller window.
These projections increase to probability one, so Cauchy--Schwarz gives convergence and consistency under identity extensions.

Write $\Sigma=\bigotimes_j\sigma_j$ for the product of the infinite register states.
Each list changes only by translation, so for $B\ge0$ Eq.~\eqref{eq:placing} gives
\[
 0\le\eta_C(B):=\lim_L\gamma(C^\uparrow B_L)
 \le\lim_L\varphi(C^\uparrow B_L)=\kappa(C)\Sigma(B),\qquad
 \eta_C(1)=c\kappa(C).
\]
Successive domination on each factor with positive operators fixed on the others proves purity of $\Sigma$.
Thus $\eta_C=c\kappa(C)\Sigma$.
By linearity take fixed-count mark matrix units and register matrix units on their lists.
Their products exhaust the neutral matrix units, proving neutral purity.

\topic{Operators changing counts.}
For two local matrix units of opposite nonzero count changes, condition the sum on the intervening mark word.
Each register list contributes an overlap from Eq.~\eqref{eq:shiftzero} at its gap count.
For a type changed at the left insertion this overlap vanishes as the count grows.
The others have modulus at most one.

Positivity bounds the mark entry by the geometric mean of its two diagonal entries, hence by the gap word probability.
For a type with a nonzero count change at the left endpoint, the number of its marks in the gap diverges in probability.
Thus the sum tends to zero.

Lemma~\ref{lem:torus} for the separate count rotations proves full purity.

\end{proof}

\subsection{Two tests for a displacement}
The two constructions detect the same change of length by different observables.
The tests also apply to a tensor product with any further register chain since the sums factor and each factor has modulus at most one.

\topic{The phase chain.}
In the quartic chain write $Z(u)=\sum_{i=0}^{|u|-1}u_i\lambda^i$.
Equality of the labels of $xwy$ and $x'wy'$ fixes $Z(w)$ for each $l$, since its coefficient in the difference is $\lambda^{|x|}-\lambda^{|x'|}\ne0$.
Here $\lambda$ cannot be a root of unity because it has a conjugate greater than one.
Dropping the ordinary sum from the label estimate of \appref{app:spectrum} gives a bound $C(2l+1)\beta^{-l}$ on this event.
Cauchy--Schwarz on the two diagonal sums restricted to the event proves Eq.~\eqref{eq:shiftzero}.

\topic{The hopping chain.}
Use uniform internal states and irrational filling $0<p<1$ in \thmref{thm:ordered}.
Different total occupations give zero.
If the left occupations differ by $h\ne0$, the common middle list of internal states must agree with its shift by $h$ on the overlap.
Conditional on $k$ occupied sites, its probability is at most $q^{-(k-|h|)_+}$, where $z_+=\max(z,0)$.
This follows by keeping at most $|h|$ free indices.
The mean $lp$ and variance $O(\log(l+1))$ imply $k\to\infty$ in probability.
Cauchy--Schwarz on the two diagonal sums gives the required limit.

Suppose the left counts agree, hence so do the right counts.
The internal lists at each end must match separately.
Let $X,X',Y,Y'$ be the binary occupation words of the endpoints, and put $a=|X|$, $b=|X'|$.
Summing over the $q^k$ middle lists cancels the factor $q^{-k}$ in Eq.~\eqref{eq:sector}.
Up to the fixed factor $q^{-\#X-\#Y}$, where $\#$ counts ones, the sum is the occupation expectation of
\[
       V_l=\sum_{|z|=l}\ket{X'zY'}\bra{XzY}
\]
over binary words $z$.
This partial isometry has norm one.
Denote the occupation state here by $\omega_{\rm occ}$.
With the projection $P$ of \thmref{thm:ordered} and the fermion fields of \sect{sec:hopproof}, set
\[
 D_l=\sum_{-l<i\le0,\,1\le j\le l}|P_{i,a+j}|^2,\qquad
 A_c=D_l^{-1}\sum_{-l<i\le0,\,1\le j\le l}
 P_{i,a+j}c_i^\dagger c_{c+j},\quad c\in\{a,b\}.
\]
Then $V_l A_a=A_b V_l$.
A hop between the left exterior and the middle preserves the prescribed endpoint words.
The fermionic signs agree because the two left occupations coincide.
Both sides vanish on words invalid for the input endpoints.

There are $r$ pairs at distance $r=j-i\le l$ and the larger distances contribute $O(1)$ to either unnormalized mean.
In the first sum replace $r/[(r+a)(r+c)]$ by $1/r$ at summable cost.
The product of sines gives a constant cosine and an oscillating term with bounded partial sums.
Consequently
\[
 D_l=(2\pi^2)^{-1}\log l+O(1),\qquad
 \omega_{\rm occ}(A_a)=1,\qquad
 \omega_{\rm occ}(A_b)\longrightarrow\cos(\pi p(b-a))\ne1 .
\]
The variance estimate in \sect{sec:hopproof} bounds the centered vector norms of $A_a$ and $A_b^*$ by $D_l^{-1/2}$.
Taking expectations of the intertwining identity yields
\[
 |1-\omega_{\rm occ}(A_b)|\,|\omega_{\rm occ}(V_l)|\le 2D_l^{-1/2}.
\]
This proves Eq.~\eqref{eq:shiftzero} also for a displacement that inserts only vacancies.

\subsection{The two mark laws}
We verify the mark hypotheses of Lemma~\ref{lem:place} before calculating any register entropy.
The two laws differ in whether the length determines the type.

\topic{Two tile lengths.}
For $Ka+(K+1)b=N$ choose $b\equiv N\bmod K$ nearest $N/(2K+1)$, so $a,b=N/(2K+1)+O_K(1)$.
Mark lengths and offsets, putting a register of each tile's type at its start.
Give all marked tilings equal positive amplitudes.
Counting with a distinguished start gives
\[
 \#\{\text{tilings}\}=\frac N{a+b}\binom{a+b}a,\qquad
 \Pr(0\text{ starts a tile})=\frac{a+b}N\to\frac2{2K+1}.
\]
At a start, sampling without replacement gives independent fair types in the two-sided limit.
Resolving the tile at zero gives the stationary law.

Validity is nearest-neighbor.
For fixed counts and compatible ends, completions have identical weights.
Summing the cylinder probabilities over the two exterior neighbors gives the local entries.
Each compression at fixed counts and first and last marks has rank at most one.
By positivity the range projects into these compressed ranges, giving rank $O_K((m+1)^2)$.

\topic{One register type with variable gaps.}
Mark starts and blanks.
Let the gap law $w$ on integers $\ge K$ have two consecutive atoms, mean $\mu$ and variance $0<v<\infty$.
For $n$ nearest $N/\mu$, assign the start sets amplitudes proportional to $\prod_{i=1}^n\sqrt{w(L_i)}$ in circular gap order.
At a start the gaps are independent draws conditioned on sum $N$.
For unconditioned draws and integer $k=j\mu+O(1)$,
\[
 \Pr(L_1+\cdots+L_j=k)\sim(2\pi jv)^{-1/2}.
\]
The centered characteristic function is $1-vx^2/2+o(x^2)$, bounded in modulus by $e^{-vx^2/4}$ near zero and strictly below one elsewhere on $[-\pi,\pi]$ by the consecutive atoms.
Rescale Fourier inversion by $1/\sqrt j$ and apply dominated convergence.

This gives positivity for large rings.
Ratios after fixing finitely many gaps give the independent two-sided limit at a start.
The start probability tends to $1/\mu$.
Consecutive starts bracketing zero at $-i,l-i$ with $0\le i<l$ have limiting masses $w(l)/\mu$, summing to one.

At equal counts resolve the nearest exterior starts.
Their intervening gaps determine the amplitude ratio, so each contribution is the geometric mean of the two joint diagonal cylinder probabilities, including zeros.
A finite search gives finite sums with tail bounded by Cauchy--Schwarz using the probability of a start-free neighboring window.
This vanishes after the ring limit, yielding exact local entries.

Fixing count and first and last interior starts separates the internal gap product from the exterior.
Each compression has rank at most one, including the empty sector, giving mark rank at most $(m+1)^3+1$.

\topic{Purity on the neutral algebra for both laws.}
A positive functional dominated by the mark state has diagonal density $0\le f\le1$ relative to the stationary law.
Swap two adjacent complete tiles or gaps between fixed starts.
The two words have identical weights and completions even after fixing common exterior symbols.
The corresponding two-by-two matrix is constant of rank at most one.
Domination forces equality of the two diagonal entries for the smaller functional.
Testing all exterior cylinders shows that $f$ is invariant almost surely under these exchanges.

Condition on a start.
Adjacent swaps generate finite permutations of the independent lengths on each side.
Move a cylinder test beyond a finite-coordinate approximation of $f$ by such permutations.
The moved test is independent of the approximation, proving conditional constancy as the error vanishes.
Constants at sites an allowed length apart agree by positive overlap.
Consecutive lengths and almost sure coverage give one constant.

Resolve the two exterior neighbors or nearest starts.
Each neutral two-word compression has rank at most one, so domination and the diagonal fix the same multiple there.
Remove the cutoff by the preceding tail bound.
This proves neutral purity, with every designated type occurring infinitely often on both sides.

\subsection{All positive orders at the prescribed density}
Fix $s<r<\log d$ with $s>0$.
Take $Q\in\{2,3\}$ with $s/\log Q$ irrational.
If neither choice worked, $\log2/\log3$ would be rational.
For $\ell=K,K+1$ take a hopping register with
\[
 q_\ell=Q^{\lceil r\ell/\log Q\rceil},\qquad p_\ell=\ell s/\log q_\ell .
\]
Both fillings are irrational and strictly between zero and one.
The log dimension is $r\ell+O(1)$ and the entropy density is $\ell s$ at each positive order.
Lemma~\ref{lem:place} gives full purity.
In Eq.~\eqref{eq:placing} diagonalize the mark blocks.
Each nonzero mark eigenvalue $v_i$ selects a normalized product of two register matrices $\eta_i$.
The number of $v_i$ is polynomial in $m$.
For every fixed positive order $a$, uniformly in $i$,
\[
   S_a(\eta_i)=\sum_\ell k_\ell\,\ell s+o(m)=ms+o(m).
\]
Indeed the error at register length $j\le m$ is at most $\epsilon m+C_\epsilon$ for each type.
For $a\ne1,\infty$ the trace of the power is $\sum_i v_i^a\exp[(1-a)S_a(\eta_i)]$.
The probability list $(v_i)$ has entropy of every order at most the log of its length, so the stated rate follows on either side of one.
At one use the direct-sum entropy identity, and at infinity use $\max v_i\ge1/\#\{i\}$.
All ring amplitudes here can be chosen nonnegative.

\topic{A second realization at every density and every positive order.}
One can use the phase chain itself as part of every register.
Keep $q_\ell$ above and tensor a quartic qutrit with a hopping register of filling $(\ell s-\log\beta)/\log q_\ell$.
This lies in $(0,1)$ for large $K$ and need not be irrational because the qutrit detects displacements.
The log dimension remains $r\ell+O(1)$.
Each register has common rate $\ell s$ at every positive order, so the same count argument realizes $s$ at all these orders.
The two tests in Lemma~\ref{lem:place} thus give different realizations on the same final alphabet.

\subsection{Tuning one higher order}
For the strict region we give a choice of registers using the phase construction.
Take one quartic qutrit together with $k$ independent qubit chains from \thmref{thm:headline} at a fixed sufficiently large degree $n$.
The qutrit detects displacements.
The common density for orders from one to infinity is $H=\log\beta+k\log\beta_n$, at dimension $D_k=3\cdot 2^k$.
For $0<s<r<\log d$ choose $n$ so that $\log 2/\log\beta_n<(\log d)/r$.
Thus $\lim_{k\to\infty}r\log D_k/H<\log d$.
Alternatively, one hopping register with $q=2^k$ and irrational filling $p>r/\log d$ has the same strict dimension margin with $H=pk\log2$.

\topic{Proof of Proposition~\ref{prop:spacing}.}
The mark rank estimate and Eq.~\eqref{eq:placing} give $S_1(\rho_m)=O(\log(m+1))+\E S_1(\sigma_{C_m})$.
Stationarity gives $\E C_m=m/\mu$.
For $b>1$ let $\|\cdot\|_b$ be the Schatten norm, including the operator norm at infinity.
A count block of marks has norm between its trace divided by the polynomial rank bound and its trace.
Multiply by $\|\sigma_j\|_b=\exp[-\tau_b H j+o(j)]$ at $j$ starts.
The norm of the direct sum lies between the largest block norm and the sum of at most $m+1$ such norms.
The uniform error estimate used above gives
\[
             \log\|\rho_m\|_b=\log\E e^{-\tau_b H C_m}+o(m).
\]
This proves the first two assertions.

For bounded gaps choose $u>0$ by $\E e^{u L}=e^{\tau_b H}$.
For fresh gaps with partial sums $T_j$ let $J$ be the first index with $T_J>h$.
The martingale $\exp(uT_j-\tau_b H j)$ has mean one at $J\le h+1$.
Since $h<T_J\le h+\max L$, the expectation of $\exp(-\tau_b H J)$ lies between $e^{-u(h+\max L)}$ and $e^{-uh}$.
For $m\ge\max L$ condition on the first start $y$ in $[1,m]$.
Then $C_m$ has this stopping law for $h=m-y$, so $s_b=u/\tau_b$.
For the polynomial tail, counting the offsets in a gap gives $\Pr(C_m=0)=\mu^{-1}\sum_{l>m}(l-m)w(l)\ge c m^{-3}$ for large $m$.
The exponential moment is between this probability and one, giving $s_b=0$.

\topic{Choosing the gap law.}
Set $K=\lceil H/r\rceil$, $\mu=H/s$ and take $k$ large so $\mu>K+2$.
Let $P$ have mean $\mu$ on its bracketing integers, degenerating at integral $\mu$.
A second law of the same mean is
\[
 Q_M=(1-p_M)\operatorname{Unif}\{K,K+1\}+p_M\delta_M,\qquad
 p_M=\frac{\mu-K-1/2}{M-K-1/2}\quad(M>\mu).
\]
For $0<t<s$ and large $k$, $\E_P e^{\tau_a t L}\le e^{\tau_a t(\mu+1)}<e^{\tau_a H}$.
The moment under $Q_M$ diverges with $M$.
Interpolate at a finite $M$ above target, attaining equality while retaining both consecutive atoms.

For $t=0$ replace $\delta_M$ by normalized weights $l^{-5}$ on $l\ge M$, using their mean in place of $M$ in $p_M$.

\subsection{Coding and projections at the boundary}
We check that the finite alphabet suffices and that coding leaves the projection exponent unchanged.
Use the markers of Lemma~\ref{lem:recode}, choosing $(1-1/h)\log d$ above $r$ for two lengths or $\lim_k r\log D_k/H$ for one type.
This leaves room for a fixed injection at every required length for large $k$.
For bounded tiles the next marker gives the length.
For unbounded gaps read just $K$ symbols at each start and fill blanks with ones.
Both directions have bounded radius.

For an extension $\xi_{AB}$ of $\xi_A$ with $\dim B=b$, write $p_L$ for the mass of the top $L$ eigenvalues as in Lemma~\ref{lem:optimal}.
Then
\begin{equation}\label{eq:stripmass}
 p_L(\xi_A)\le p_{bL}(\xi_{AB}),\qquad p_L(\xi_{AB})\le p_{bL}(\xi_A).
\end{equation}
The first inequality lifts a projection by the identity.
For the second, $L$ vectors in $A\otimes B$ together use at most $bL$ Schmidt vectors in $A$.
Since $p_{bL}\le b p_L$, deleting or adding the strip changes $\log p_L$ by at most $\log b$.
In each commuting layer of Lemma~\ref{lem:recode}, apply the interior and exterior gates first.
The remaining crossing gates leave the same marginal after deleting fixed end strips, so $\log p_L$ changes by $O(1)$ uniformly in $L$.
This also applies to the gates in \thmref{thm:short}.

\subsection{Cycles on finite rings and the limiting mark state}\label{sec:cyclering}
We now justify the law in Eqs.~\eqref{eq:cyclelaw} and~\eqref{eq:cycleword}.
A cycle starts at each $H$ or $D_0$ start.
A header cycle is unambiguous since the first $B$ ends $W_{n,j}$ when $j>0$, and the absence of $B$ means $j=0$.
Its physical length is $K(1+n+kj(1+n))=O_K(n^2)$ with $k$ fixed.
The length has finite second moment by $\sum_{n\ge1}(n+1)n^4 n^{-9}<\infty$.
Write $\mu$ for its mean under the full cycle law, including the singletons.

\topic{Fixed counts.}
On a ring of $N$ sites take $h$ headers and $b$ singletons.
Over the $h$ header cycles let $(M,J)$ be the sum of the pairs $(n+knj,j)$.
The length and the register counts are
\[
 N=K(h+M+kJ)+(K+1)b,\qquad
 (l_H,l_A,l_B,l_{D_0})=(h,M-J,kJ,b).
\]
Thus the register counts recover all four totals.
Take $h$ nearest to $N/(2\mu)$ and $b$ nearest to $N/(2\mu)$ subject to $b\equiv N\bmod K$.
Round $J$ to the nearest integer to $h\E_w j$ and determine $M$ by the length equation.
Since $2\mu=K(1+\E_w(n+knj)+k\E_w j)+K+1$,
\[
           (M,J)=h\E_w(n+knj,j)+O(1).
\]
Every register count grows linearly because each type has strictly positive expected count per cycle.

\topic{The cycle law at a start.}
Normalize the square-root amplitudes from \sect{sec:cycles} on these marked words.
Conditional on a cycle start at zero, rooted words correspond bijectively to ordered cycle lists.
Thus the diagonal law first orders the $h$ headers and $b$ singletons uniformly.
The header parameters have law $w^{\otimes h}$ conditioned on the two sums.
To check existence and the limit, write $X=(n+knj,j)$ under $w$ and $\Sigma=\operatorname{Cov}X$.
The support differences include $(1,0)$ and $(k,1)$ by varying $n$ at $j=0$ and $j$ at $n=1$.
They generate $\Z^2$, so $\Sigma$ is positive definite and the characteristic function has modulus less than one off zero on the frequency torus.
For independent copies and any $x_h\in\Z^2$ with $x_h=h\E X+O(1)$,
\[
 \Pr(X_1+\cdots+X_h=x_h)\sim\frac{1}{2\pi h\sqrt{\det\Sigma}} .
\]
Indeed the centered characteristic function is $1-\xi^\top\Sigma\xi/2+o(|\xi|^2)$ by the finite second moment.
In Fourier inversion set $\xi=y/\sqrt h$ near zero.
The integrand there converges to $\exp(-y^\top\Sigma y/2)$ under an integrable Gaussian bound, and the outer integral decays exponentially.

All sufficiently large rings therefore exist.
After fixing any finite list of header parameters, the ratio of the remaining sum probability to the original one tends to one.
Sampling the cycle kinds without replacement tends to independent fair choices.
This gives independent cycles in both directions conditional on a start, including the cycle starting there.
The start probability is $(h+b)/N\to1/\mu$.
If a cycle has probability $p$ in the independent law, then the limiting probability that it covers zero at a specified offset is $p/\mu$.
Summing over cycles and offsets gives one, excluding loss of mass to unbounded cycles and proving convergence to the stationary law.

\topic{Local matrix entries.}
Different register counts give zero on each ring.
For equal counts expose the common exterior from the last cycle start strictly to the left of the interval and through the first strictly to its right.
Both starts are exterior symbols.
For fixed exterior fragments the complete intervening cycles determine compatibility and their product weight.
The exterior completions beyond the starts have the same residual totals for either interior word.
Thus the two amplitude vectors over completions are proportional or one vanishes.
Their nonnegative inner product equals the geometric mean of the two joint diagonal masses.
For bounded search distance this passes to the limit by diagonal convergence.
Cauchy--Schwarz bounds the omitted entry by the probability of missing one of the two exterior starts within that distance.
Taking $N\to\infty$ first and then increasing the search distance makes this bound vanish.
Denote the limiting mark state by $\kappa$.

\topic{Purity on the neutral algebra.}
Let $0\le\gamma\le\kappa$ on the algebra preserving the four counts.
On the diagonal, domination gives a density $0\le f\le1$ relative to the stationary law.
Exchanging two adjacent complete cycles preserves length, counts and amplitude, even with the next start and an arbitrary exterior cylinder fixed.
The two diagonal entries and the off-diagonal entry agree.
Domination by this rank-one compression forces the two diagonal entries of $\gamma$ to agree as well.
Testing every exterior cylinder makes $f$ invariant almost surely under these exchanges.

Conditional on a start at a fixed site, permute finitely many cycles separately on either side, including the cycle at that site on the right.
For any bounded cylinder test, move its coordinates away from a finite-coordinate $L^1$ approximation to $f$.
The moved test is independent of the approximation and its integral against $f$ is unchanged.
Letting the approximation error tend to zero proves conditional constancy of $f$.
Constants at sites separated by an allowed length agree because the two starts have positive probability together.
Lengths $2K,3K,K+1$ have greatest common divisor one, and there are starts almost surely.
Thus $f$ is one constant.
For the fixed exterior fragments above, domination by a matrix of rank at most one now fixes the same multiple on each two-word compression.
Removing the search cutoff proves $\gamma=f\kappa$ on the neutral algebra.
Every register type occurs infinitely often on both sides by independence at a start.

\subsection{Rank and interval estimates for cycles}\label{sec:cycleest}
The two cycles cut by an interval can be arbitrarily long.
We bound the number of visible fragments and the entropy they can add without bounding these lengths.

\begin{lemma}[Rank of the marks]\label{lem:cyclerank}
The interval matrix satisfies $\operatorname{rank}\kappa_m\le(m+1)^{O(1)}$.
\end{lemma}
\begin{proof}
Consider first an interval contained in one cycle.
A factor of $l$ tiles of $W_{n,j}$ is determined by successive differences of
\[
         \lfloor x+i y\rfloor,\qquad 0\le i\le l,\qquad
         0\le x<1,\quad y=j/n ,
\]
where $x$ is the fractional part at the starting index.
The $O((l+1)^2)$ lines $x+i y=z$ for integers $0\le z\le l+1$ cut the unit square into $O((l+1)^4)$ faces of all dimensions.
Each floor is constant on each relative interior, including ties.
A factor of $(BA^n)^{kj}$ contains at most one $B$ or is determined by the first $B$ and a spacing $n+1\le l$.
The choices of lengths of the pieces, joins, header and partial tile offsets multiply the count by a polynomial, since the number of pieces and $K$ are fixed.

For a general word, fix the register counts, the prefix before the first cycle start and the suffix from the last start inclusive, with both lengths.
Each end is a factor of a single cycle.
The middle consists of complete cycles, so the number of groups is polynomial.
For a fixed group the exterior completions on a sufficiently large ring are identical for all middle choices, by the common interfaces and residual totals.
Only the square root of the middle product weight varies in the amplitude.
Hence each diagonal compression has rank at most one on the ring and in the local limit.
With no start, give each word its own group by the single-cycle estimate.
For a positive matrix the kernel of each diagonal compression lies in the full kernel, as seen by taking the positive square root.
Summing the ranks proves the claim.
\end{proof}

\begin{lemma}[Interval budgets]\label{lem:cyclebudget}
The stationary sum $Y_m$ in \sect{sec:cycles} satisfies Eq.~\eqref{eq:cyclekey}.
For every $r\in[0,s]$ there is a count vector of probability at least $e^{-mC(r)-O(\log(m+1))}$ with $Y_m=mr+O(1)$.
\end{lemma}
\begin{proof}
A complete cycle of length $L$ contributes $sL$, so the stationary mean per site is $\E(sL)/\mu=s$.
For deterministic bounds spread each budget uniformly over the tile.
Only the two end tiles can change the total, by $O(1)$.
Within a cycle the cumulative deficit from rate $s$ increases by $Ks$ per blank and decreases by $Ks/k$ per extra tile, returning to zero without becoming negative.
Thus a suffix gives no positive deficit, and only the last cycle can lower the total by an unbounded amount.
In any contiguous piece of $W_{n,j}$ the number of complete blanks differs from the predicted fraction $j/n$ times the number of complete tiles by at most one.
If the rightmost site lies in a header cycle with parameters $(n,j)$, put $r=r_{n,j}$ and $z=\min(m,Kn)$.
Even if both ends lie in this cycle, ignoring the extra tiles gives
\[
                     Y_m\ge sm-(s-r)z-O(1).
\]
For a singleton at the right end use $r=s$.
Conversely, only extra tiles in the at most two incomplete cycles can increase the total.
At most $\min(kj,2+m/[K(n+1)])=O(1+\sqrt m)$ of them meet the interval in either cycle, since $j\le n$.
This gives the upper bound on $Y_m$.

By stationarity the chance that the last site belongs to the specified header cycle is at most a constant times $n^2 w_{n,j}$.
For $0\le t\le1$, Eq.~\eqref{eq:supporting} gives
\[
 KnC(r)+t[sm-(s-r)z]\ge z[C(r)+tr]+(m-z)ts\ge mF(t).
\]
Summing with the factors $n^{-9}n^2$ over $n,j$ and adding the singleton term bounds $\E e^{-tY_m}$ by a constant times $e^{-mF(t)}$.

For the reverse bound choose any $r\in[0,s]$, set $n=\lceil m/K\rceil$ and round $j$ to the nearest integer to $n(1-r/s)$.
Start the interval exactly at the beginning of $W_{n,j}$.
The event has probability $w_{n,j}/(2\mu)=e^{-mC(r)+O(\log(m+1))}$ by the Lipschitz bound on $C$.
It fixes the counts and gives $Y_m=mr+O(1)$ by the floor rule.
Taking a minimizing $r$ in Eq.~\eqref{eq:supporting} proves the moment estimate.
Conversely, for fixed $b$ the moment bound gives $\Pr(|Y_m-mr|\le b)\le e^{t(mr+b)}\E e^{-tY_m}$.
At a maximizing $t$ for $C(r)$ this is $O_b(e^{-mC(r)})$, matching the event on the exponential scale for large enough $b$.
\end{proof}

\subsection{From the cycles to the state on the lattice}\label{sec:cyclefinish}
We choose registers that realize the four budgets in \sect{sec:cycles}.
After bounding the norms and the retained mass we return to the prescribed alphabet.

\begin{proof}[Proof of \thmref{thm:range}]
Necessity and the two universal projection bounds are in \sect{sec:probprojection}.
We construct a state in $\mathcal A_{s,F}$ for every admissible pair, a property used again in \appref{app:energy}.
At $s=0$ the only profile is $F=0$, realized by a pure product.
Assume $s>0$.

\topic{Two choices of registers.}
Fix $u<v<\log d$.
For each $i\in\{H,A,B,D_0\}$ choose $Q_i\in\{2,3\}$ with $(H_i/\ell_i)/\log Q_i$ irrational.
Such a choice exists since $\log 2/\log 3$ is irrational.
Use uniform internal states in \thmref{thm:ordered} with
\[
        q_i=Q_i^{\lceil v\ell_i/\log Q_i\rceil},\qquad
        p_i=H_i/\log q_i .
\]
The filling $p_i$ is irrational and in $(0,1)$.
Each register has entropy density $H_i$ at every positive order and satisfies Eq.~\eqref{eq:shiftzero}.
The four chains are independent before placement.
Their cyclic vectors and the marks of \sect{sec:cyclering} meet every hypothesis of Lemma~\ref{lem:place}, giving a pure translation-invariant state with Eq.~\eqref{eq:placing}.

Alternatively tensor each register with a quartic phase qutrit from \thmref{thm:main}, including at a hopping vacancy.
Use $q_i=\lceil e^{v\ell_i}\rceil$ and $p_i=(H_i-\log\beta_4)/\log q_i$.
For $Ks>\log\beta_4$ this is in $(0,1)$.
The qutrit supplies the missing density $\log\beta_4$ at every positive order and detects displacements by itself.
The overlap in Eq.~\eqref{eq:shiftzero} factors, so this choice needs no irrationality condition.

For either choice, the total number of symbols including the type and register of a length-$\ell$ tile is $O(e^{v\ell})$.
Choose $h_0$ with $(1-1/h_0)\log d>v$ and then $K$ large enough for the markers in Lemma~\ref{lem:recode} at both lengths.
The next marker determines the length.
The code and its inverse need to read only bounded tiles, even though the cycles have unbounded length.

\topic{Norms before coding.}
Diagonalizing the mark blocks in Eq.~\eqref{eq:placing} gives
\[
 \rho_m=\bigoplus_{\nu=1}^{M_m}v_\nu\eta_\nu,\qquad
 \eta_\nu=\bigotimes_i\sigma_{i,l_i(\nu)},\qquad
 Y_\nu=\sum_i H_i l_i(\nu).
\]
Here $v_\nu>0$ are the mark eigenvalues and $l_i(\nu)$ the counts of their blocks.
By Lemma~\ref{lem:cyclerank}, $M_m\le(m+1)^{O(1)}$.
Summing the $v_\nu$ at given counts gives the probability of those counts.
For each fixed $0<a\le\infty$ we have $S_a(\eta_\nu)=Y_\nu+o(m)$ uniformly in $\nu$.
Indeed each of the four register errors at a length $l\le m$ is at most $\epsilon m+C_\epsilon$ in absolute value.
At order one, the direct-sum identity gives
\[
 S_1(\rho_m)=-\sum_\nu v_\nu\log v_\nu+\sum_\nu v_\nu S_1(\eta_\nu)
             =\E Y_m+o(m)=ms+o(m),
\]
since the first term is at most $\log M_m$.
For $1<a\le\infty$, $t=1-1/a$, we have
\[
 \frac{1}{M_m}\sum_\nu v_\nu\|\eta_\nu\|_a
 \le \max_\nu v_\nu\|\eta_\nu\|_a
 \le \|\rho_m\|_a
 \le \sum_\nu v_\nu\|\eta_\nu\|_a
 =e^{o(m)}\E e^{-tY_m}.
\]
Lemma~\ref{lem:cyclebudget} gives $-\log\|\rho_m\|_a=mF(t)+o(m)$.
For $0<a<1$, use the deterministic upper bound on $Y_m$ from the same lemma to obtain
\[
 \Tr\rho_m^a=\sum_\nu v_\nu^a e^{(1-a)S_a(\eta_\nu)}
        \le M_m^{1-a}\exp[(1-a)(ms+o(m))].
\]
Monotonicity gives the opposite bound on the density from order one.

\topic{Attainment for every rank budget.}
Fix $0\le R\le s$.
Use the counts in Lemma~\ref{lem:cyclebudget} at $r=R$.
At least one mark eigenvalue in the block is at least the count probability divided by $M_m$.
Thus $v_\nu\ge e^{-m C(R)-o(m)}$ and $S_1(\eta_\nu)=mR+o(m)$.
Lemma~\ref{lem:optimal} at the entropy density of this register product gives $p_{\lfloor e^{mR}\rfloor}(\eta_\nu)=e^{-o(m)}$, also at $R=0$.
Projecting inside this one summand attains mass at least $e^{-m C(R)-o(m)}$.
Lemma~\ref{lem:optimal} applied to the full profile gives the reverse exponent.
Neither the state nor the cycle probabilities depend on $R$ or on the order being tested.

\topic{Final alphabet and cubes.}
Lemma~\ref{lem:recode} and Eq.~\eqref{eq:stripmass} preserve purity, all the rates and the exponent under the tile code.
Take independent copies of the resulting chain on lines parallel to the first coordinate.
The restriction to any finite collection of whole lines is pure by the factorization argument for \thmref{thm:short}.
A dominated functional is proportional there with scalar fixed by its mass, hence on every local observable.
This proves purity of the product.
The cube entropy is $m^{D-1}$ times the interval entropy at every order.
Tensoring the interval projections gives rank at most $e^{m^D R}$ and mass $e^{-m^D C(R)+o(m^D)}$.
The universal bound completes the proof.
\end{proof}

\subsection{One state for many regions and rank budgets}\label{sec:shapes}
The line construction gives the same rates on boxes with all side lengths diverging, regardless of their ratios, and on Euclidean balls of diverging radius.
We record the argument also for the local encodings in \appref{app:energy}.

\begin{lemma}[Regions with interval sections]\label{lem:sections}
Use independent copies of a translation-invariant chain of finite site dimension on lines parallel to the first axis.
Assume the entropy limits in the \sharpcor\ and its projection formula pointwise for $0\le R\le s$.
Allow pure product auxiliaries and finitely many fixed layers of bounded-range gates commuting within each layer, as in Lemma~\ref{lem:recode}.
Any auxiliary registers removed after coding must be in a pure product state.
Take any sequence of finite regions $\Lambda$ of volume $V\to\infty$ such that
\[
 |\partial\Lambda|=o(V),\qquad
 \Lambda\cap\ell\text{ is empty or an interval on every first-axis line }\ell ,
\]
where $\partial\Lambda$ consists of sites inside with a nearest neighbor outside.
All the limits hold for the same state along every such sequence, even after adding or removing $o(V)$ sites.
\end{lemma}

\begin{proof}
There are at most $|\partial\Lambda|$ nonempty sections by counting their first sites.
Sections shorter than any fixed cutoff therefore occupy $o(V)$ sites.
For the other sections, an interval error $o(n)$ at length $n$ sums to $o(V)$ by taking the cutoff large.
Additivity gives each claimed entropy density.
Tensoring optimal projections at ranks $\lfloor e^{nR}\rfloor$ gives rank at most $e^{VR}$ and mass $\exp[-VC(R)+o(V)]$.
Lemma~\ref{lem:optimal} gives the reverse exponent.

In each layer the gates wholly inside or outside the region can act first, preserving its spectrum.
Deleting a strip as wide as the gate range removes the effect of the crossing gates on the remaining marginal.
The strip lies in fixed-radius balls about $\partial\Lambda$ and contains $o(V)$ sites.
Lemma~\ref{lem:ancilla} and Eq.~\eqref{eq:stripmass} bound the changes in $S_a$ and $\log p_k$ by $o(V)$, uniformly in $k$.
The same bounds through the common intersection allow $o(V)$ site changes.
For the new volume $V'$ the change of rank budget costs at most $R|V'-V|+\log2$ in log mass because $p_k/k$ is nonincreasing.
For boxes the boundary fraction is at most twice the sum of the reciprocal side lengths.
For a ball of radius $m$, unit cells around boundary sites lie in a shell of bounded thickness and volume $O_D(m^{D-1})$.

With $d$ the final site dimension, $F_V$ has slopes in $[0,\log d]$ by \sect{sec:probprojection}, hence converges uniformly on $[0,1]$.
The exponents $-V^{-1}\log M_V(R)$ are nonnegative and nonincreasing in $R$.
They converge pointwise to $C(R)$ up to $s$ and to zero thereafter since $C(s)=0$.
Bracketing by adjacent values on a fine grid gives uniform convergence to this continuous limit on $[0,\log d]$.
Thus $\log k_V/V\to R$ suffices for the exponent $C(R)$ for integers $1\le k_V\le d^V$.
Uniformity in $t$ concerns the weighted function $F_V$, since $F'_+(0)$ can differ from $s$.
\end{proof}

\section{Local approximation at a prescribed profile}\label{app:energy}
We prove \thmref{thm:energy} and the \sharpcor\ by changing the last encoding in \sect{sec:cyclefinish}.
We keep its entropy and projection limits while controlling a whole finite marginal.

\subsection{Entropy and available dimensions}\label{sec:available}
The target marginal determines a subspace in which we will store all the registers.
For $\sigma\in\mathcal T$, tiling a large cube by translates of $B_b$ and bounding the unused sites by $\log d$ per site gives
\begin{equation}\label{eq:localtiling}
      \bar S(\sigma)=\lim_m\frac{S_1(\sigma_{B_m})}{m^D}
                    =\inf_{b\ge1}\frac{S_1(\sigma_{B_b})}{b^D}.
\end{equation}
Indeed the limsup is bounded by each term and the liminf dominates the infimum.
The superlevel set $\bar S\ge s$ is closed for local convergence and contains $\mathcal P(s,F)$, hence also $\mathcal A_{s,F}$.
It is compact by diagonal extraction on the consistent finite-dimensional marginals.

For the reverse inclusion fix a test cube $B_r$.
We may suppose $\bar S(\sigma)>s$ since mixing in any positive fraction of the tracial product gives strict inequality by concavity and $s<\log d$.
Choose $s<v<\bar S(\sigma)$, then a large integer $b>r$.
With $J=d^{b^D}$ write
\[
    \sigma_{B_b}=\sum_{i=1}^J p_i\ket{\phi_i}\bra{\phi_i},
    \qquad H(p)=-\sum_i p_i\log p_i\ge b^D\bar S(\sigma)>b^D v ,
\]
using an orthonormal eigenbasis and $0\log0=0$.

\topic{Registers before encoding.}
For $s>0$, take independent copies of the marked line from \sect{sec:cyclefinish} parallel to the first axis.
Stop before the final encoding and use $k$ large enough that $s+s/k<v$.
We can take any sufficiently large fixed $K$.
For a tile of length $\ell=K$ or $K+1$, the register dimension is at most $\exp(v\ell+O(1))$ with a constant independent of $K$.
Keep the type and offset marks separate from the data.
The interval estimates and product argument in \sect{sec:cyclefinish} give purity, translation invariance and the spectral conclusions of the \sharpcor.
Padding shorter registers to a common dimension by the same sitewise isometry preserves all nonzero eigenvalues.
On every finite region a positive functional dominated by the padded state is supported on the image of the tensor product isometry.
The finite pullbacks agree on nested regions because each added image projection acts as the identity on this support.
Their common extension is dominated by the original pure state, hence is a scalar multiple of it.
The support condition gives the same proportionality after padding, proving purity.

\topic{The endpoint $s=0$.}
Here $F=0$ and $C(0)=0$.
We need the tile marks without data.
On each line use a Markov chain of pairs (length, offset), advancing deterministically within each tile and choosing the next length fairly between $K$ and $K+1$.
The transition matrix $P$ is irreducible and aperiodic since one may insert either tile length in a return path.
Thus $P^n$ converges to the matrix of identical stationary rows.
On a ring of length $N$ give a word $x$ amplitude
\[
       (\Tr P^N)^{-1/2}\prod_{j=1}^N\sqrt{P_{x_j x_{j+1}}},\qquad x_{N+1}=x_1 .
\]
The squared normalization before division tends to one.
The diagonal converges locally to the stationary law.
Fixing the two exterior neighbors leaves one interior vector, since all factors outside the incident bonds are common.
Thus the entries at fixed neighbors are geometric means of the diagonal masses and the interval rank is bounded by the number of neighbor pairs.
All positive-order densities vanish and the largest eigenvalue has exponent zero.

For purity let a positive functional dominated by the limiting state have diagonal density $f$ with respect to the stationary law.
Fix the neighbors and any further exterior cylinder.
Domination on the resulting rank-one block makes the interior probabilities proportional to the original ones.
Consequently $f$ is measurable outside each finite interval, by conditioning on the full exterior.
For a fixed cylinder function $G$, its conditional mean given the exterior of a growing interval tends uniformly to $\mathbb E G$.
Indeed the two transition powers between its support and the endpoints converge to stationary rows, as does the power in the bridge denominator, with positive stationary entries.
Hence $\mathbb E(fG)=\mathbb E f\,\mathbb E G$ and $f$ is constant.
Rank-one domination at each neighbor pair now fixes every off-diagonal entry with that same multiplier.
The limit is pure, and products of lines again give the required input.

\subsection{Selecting cubes without fixing an origin}\label{sec:localcenters}
We select disjoint cubes by local rules that commute with translations.
All selections act as controls in a superposition.
We use their diagonal probabilities only to count sites.

Choose $A>0$ and integers $R_0>8L$ and $L>2(K+1)$ with $p_*=AK/R_0^D<1$.
At each tile start a controlled rotation prepares the bit $\sqrt{1-p_*}\ket0+\sqrt{p_*}\ket1$.
Conditional on the marks, the sites with bit one form independent choices of centers among the starts.
Reserve symbols in a fresh $d$-level array as in Lemma~\ref{lem:recode}.
Use $0^g1$ at each start, followed by a fixed-width field for the type and center bit, then a one.
Choose $g$ longer than the field, and force a one every $g$ positions thereafter and at the last site.
The marker occurs only at starts, even for arbitrary values on all free sites.
Within distance $O(K)$ it determines the marks and bits.
The reserved fraction is $O(1/g+g/K)$.
Since $v<\log d$, for large $g$ and then large $K$ we can inject each register basis into the free sites of its tile.
Call this the default encoding.

Assign each site to its nearest center within distance $R_0$ in the maximum norm, breaking ties by lexicographic order of the displacement.
Leave it unassigned if none exists.
At each center use the grid of side-$L$ cubes anchored there.
Accept a cube if all its sites are assigned to that center.
The accepted cubes are disjoint and the rule has bounded radius.

Uniformly in the marks, the probability that a specified site lies outside the accepted cubes is at most
\begin{equation}\label{eq:misscube}
             e^{-c_D A}+O_D\bigl(A^2(L+K)/R_0\bigr).
\end{equation}
Indeed at least $c_D R_0^D/K$ starts lie within $R_0/2$ by the bounded spacing.
If a center occurs there, its nearest competitor can change the assignment within the grid cube of the closest center only if two centers within $R_0$ have distances to the site differing by at most $2L$.
Among $O_D(R_0^D/K)$ possible first starts, each has at most $O_D((L+K)R_0^{D-1}/K)$ such partners.
The disjoint length-$K$ segments from these partners fit in a shell enlarged by $K$.
A union bound over pairs, each with probability $p_*^2$, proves Eq.~\eqref{eq:misscube}.

\subsection{Encoding in a fixed set of frequencies}\label{sec:frequencies}
The same frequencies give the required capacity and fix spatial averages of local tests.
In each accepted cube take all tiles entirely inside it.
Partition the cube into $b$-cubes and a remainder.
Keep only $b$-cubes made entirely of free sites of these complete tiles.
Their number $M$ satisfies
\[
 \frac{M b^D}{L^D}
 \ge 1-O_D\bigl(b/L+b^D(1/g+g/K+K/L)\bigr).
\]
The grid remainder costs a fraction $O_D(b/L)$, and incomplete tiles occupy only end strips of width at most $K+1$.
Each excluded or reserved site spoils at most one $b$-cube.

Round the $Mp_i$ down and distribute the remaining units among distinct indices with fractional parts, obtaining counts $n_i$ with sum $M$ and $|n_i-Mp_i|\le1$.
Let $\mathcal V$ be the span of product words of the $\phi_i$ on these $M$ cubes with exactly those counts.
For fixed $b$, Stirling's formula gives
\[
       \dim\mathcal V=\frac{M!}{\prod_i n_i!}
       =\exp\bigl(M[H(p)+o(1)]\bigr).
\]
The product dimension of the complete registers is at most $\exp[(v+O(1/K))L^D]$.
Since $H(p)/b^D>v$, taking $g$, then $K$, then $L$ large makes $\dim\mathcal V$ exceed this bound uniformly.
Map the register basis tuples to distinct words in $\mathcal V$ and set unused free sites of complete tiles to a fixed symbol.
Use coordinates relative to the accepted cube for every choice.
Tiles outside or crossing its boundary retain their default encoding.

\topic{Coherent implementation.}
First perform the default encoding on each tile, retaining marks and center bits as controls and resetting the old data to zero.
The map extends to a unitary on the enlarged array by completing two orthonormal bases.
Next, in each accepted cube, a unitary on the free sites of complete tiles takes the default images to their assigned words with the specified unused sites.
Within each layer the targets are disjoint at fixed controls.
On arbitrary control strings, require local validity for each proposed gate and omit gates whose targets conflict with another proposal.
This bounded check preserves every gate on supported strings.
Because the controls are unchanged, the controlled gates commute within each layer.
Finally subtract the controls sitewise using the type, offset and bit decoded from the reserved symbols, extending the decoder arbitrarily on invalid windows.
This leaves all auxiliary spins in a pure product.

Each layer and its inverse act locally on observables and commute with translations.
Thus the output is pure and invariant.
In each layer apply the interior and exterior gates of a growing $B_m$ first.
Delete the boundary layer inside $B_m$ of width equal to the gate range.
The remaining cube has the same marginal before and after the crossing gates.
For the maximal mass $p_j(\rho)$ retained at rank $j$, Lemma~\ref{lem:ancilla} and Eq.~\eqref{eq:stripmass} give
\[
 |\Delta S_a|+|\Delta\log p_j(\rho)|=O(m^{D-1})
\]
uniformly in $j$, since the deleted layer contains $O(m^{D-1})$ sites.
Pure product auxiliaries do not change the nonzero spectra.
All code parameters stay fixed as $m\to\infty$, so the output belongs to $\mathcal A_{s,F}$.

\subsection{Convergence of the local matrices}\label{sec:localmatrices}
We bound all tests on $B_r$ at once, including off-diagonal tests between different words.
\begin{proof}[Unconstrained case of \thmref{thm:energy} and the \sharpcor]
Use a large periodic torus before taking the local limit, with side much larger than the encoding radius.
Decompose the output vector into orthogonal branches according to the decoded marks and center bits.
Their squared norms give the original diagonal probabilities of the controls.
At each test location call a branch good if the entire test cube lies in one kept $b$-cube.
Any operator on that test cube leaves all decoded controls of a good branch unchanged, since arbitrary values on the free sites preserve the markers.
Thus all matrix elements between a good branch and another branch vanish.
Write $\Psi_{\rm bad}$ for the sum of all bad branches at this location.
For a self-adjoint test $O$ of norm at most one their combined contribution satisfies
\[
  |\langle\Psi_{\rm bad},O\Psi_{\rm bad}\rangle|
  \le \|\Psi_{\rm bad}\|^2 .
\]

We now compare words at fixed controls and average over all test origins by translation invariance.
In each branch and accepted cube, fix an offset $z$ at which the test fits inside a $b$-cube.
Write $O_z$ for the translated test there and $O_z^{(j)}$ for its copy on kept cube $j$.
For the projection $\Pi$ onto $\mathcal V$,
\[
 \Pi\left(\frac1M\sum_{j=1}^M O_z^{(j)}\right)\Pi
   =\left(\sum_{i=1}^J\frac{n_i}{M}\langle\phi_i,O_z\phi_i\rangle\right)\Pi .
\]
A change of just one letter cannot preserve the counts, and every diagonal average has the displayed value.
This compression holds even for data entangled with other cubes.
The scalar differs from $\sigma(O)$ by at most $J/M$ by translation invariance and rounding.

Let $\delta$ be the expected fraction of bad origins.
By Eq.~\eqref{eq:misscube}, the bound on $M$ and the fraction $O_D(r/b)$ of internal offsets lost at the boundary,
\[
 \delta\le e^{-c_D A}+
 O_D\left(\frac{A^2(L+K)}{R_0}+\frac bL+
 b^D\left(\frac1g+\frac gK+\frac KL\right)+\frac rb\right).
\]
On bad origins the branch contribution and the omitted target expectation each cost at most $\delta$ after averaging.
Thus the total error is at most $2\delta+\sup J/M$, with the supremum over accepted cubes.
Choose $b$ first, then $g,K,L$ in order, then $A$ and finally $R_0$.
The error can be made arbitrarily small uniformly on all sufficiently large tori.
Taking the local limit preserves the bounds and gives trace norm approximation by duality.
Increasing $r$ and decreasing the error puts every such target in $\overline{\mathcal A_{s,F}}^{\,\mathrm{loc}}$.
Since $\mathcal A_{s,F}\subseteq\mathcal P(s,F)$, both local closures equal the superlevel set.
Every continuous real objective on this compact set has the same infimum on both dense classes.
\end{proof}

\subsection{Exact data in the relative interior}\label{sec:interiorproof}
We approximate an entire simplex of target data with one continuous choice of encodings.
\begin{proof}[Proof of \thmref{thm:interior}]
First let $z$ list the expectations of finitely many self-adjoint local tests $h_j$.
Choose finitely many $\sigma_i\in\mathcal K_s$, put $y_i=z(\sigma_i)$ and fix $\epsilon>0$.
Enlarge $r$ so all tests fit in $B_r$ after translation.
Mix a small fraction of the tracial product into each $\sigma_i$, obtaining $\sigma_i'$ of density strictly above $s$ with $\|z(\sigma_i')-y_i\|_2<\epsilon/2$.
Choose $s<v<\min_i\bar S(\sigma_i')$.
The strict dimension bounds in \sect{sec:frequencies} allow the same parameters for all these targets, including when $s=0$.

Let $q$ vary over probability vectors on the vertex set.
At each tile start, in addition to the center bit, prepare a label in the vector $\sum_i\sqrt{q_i}\ket{i}$, independently conditional on the marks.
A reflection normal to the difference of an orthogonal blank and this vector sends the blank to the vector continuously, even on the faces of the simplex.
Leave blanks elsewhere.
Include the label in the reserved field, increasing its width by a fixed amount before choosing $g$.
The assignment of cubes and the selection of kept subcubes ignore the labels.
In each accepted cube use the label $i$ of its assigning center to select the eigenbasis and counts for $\sigma_i'$.

One center can control more than one cube, even from outside.
Its distance is bounded by $R_0$, and the gates still have disjoint targets at fixed controls.
Decode the extra labels from the reserved field to reset the auxiliary spins.
As in \sect{sec:frequencies}, the output $\omega_q$ belongs to $\mathcal A_{s,F}$.
Only the initial label rotations depend on $q$.
Each local expectation depends continuously on $q$ since the inverse circuit uses only finitely many spins for that test.

On the tori in \sect{sec:localmatrices}, a test at a good origin preserves every decoded label.
The compression identity there applies for the chosen target in each cube, even when the data in different cubes are entangled.
Conditional on marks and center bits, the good origins are fixed and each assigning label has law $q$.
Linearity of the spatial average suffices even when cubes share a label.
Taking the local limit gives the same estimate for every norm-one test $O$ on $B_r$,
\[
 \left|\omega_q(O)-\sum_i q_i\sigma_i'(O)\right|\le 2\delta+\sup J/M .
\]
Choose the common parameters so that the right side times $(\sum_j\|h_j\|^2)^{1/2}$ is less than $\epsilon/2$.
Then $\|z(\omega_q)-\sum_i q_i y_i\|_2<\epsilon$ uniformly.

For general continuous affine $x$, the same approximation follows from finitely many local tests.
Indeed pairs in $\mathcal K_s^2$ whose $x$ values differ by at least $\epsilon$ form a compact set.
Each pair is separated by a local test with a strictly positive gap on a neighborhood.
A finite subcover gives finitely many tests with a common positive tolerance.
Approximate the mixtures on these tests as above.
Continuity of $q\mapsto x(\omega_q)$ follows from local continuity of the states.
We can include any additional finite list of local tests in the approximation.

Now fix $\sigma\in\mathcal K_s[u]$ and a basic local neighborhood of $\sigma$ given by finitely many tests and tolerance $\eta>0$.
If $Y$ is a singleton, the unconstrained result suffices.
Otherwise choose a full relative simplex around $u$ in $Y$ with vertex preimages $\sigma_i$.
Replace each $\sigma_i$ by $(1-\lambda)\sigma+\lambda\sigma_i$ for the same small $\lambda>0$.
The image simplex $Q$ contracts about $u$ by affinity, so $u$ remains in its relative interior.
Every mixture of the new targets lies within $\eta/2$ of $\sigma$ on the neighborhood tests.
Approximate these mixtures within $\eta/2$ on those tests and within $\epsilon$ on $x$, where $\epsilon$ is smaller than the relative distance of $u$ to the boundary of $Q$.
For $y\in Q$ let $q(y)$ be its barycentric coordinates.
Since $x(\omega_{q(y)})\in Y$, the continuous map
\[
          y\longmapsto u+y-x(\omega_{q(y)})
\]
stays in the affine hull and maps $Q$ into the $\epsilon$-ball about $u$ inside $Q$.
At a Brouwer fixed point $x(\omega_{q(y)})=u$, and the state lies in the chosen neighborhood.
Lemma~\ref{lem:sections} applies to the input lines and every encoding layer with its parameters fixed.
Thus $\mathcal K_s[u]\subseteq\overline{\mathcal A_{s,F}[u]}^{\,\mathrm{loc}}$.
The other inclusions follow from $\mathcal A_{s,F}\subseteq\mathcal P(s,F)\subseteq\mathcal K_s$ and closedness of $\mathcal K_s[u]$.
Every continuous real objective attains its minimum on this compact set, hence has the same infimum on either dense class.
\end{proof}

\subsection{Energy errors and a finite cube bound}\label{sec:familyproof}
Separation gives the error at one range.
Passing to all ranges uses the pure states in \thmref{thm:energy}.
\begin{proof}[Proof of Proposition~\ref{prop:family}]
Both $C_r$ and $K_r$ are compact and convex with $C_r\subseteq K_r$.
Taking a closed convex hull preserves linear infima, so
\[
 \Delta_r=\sup_{\rho\in K_r}\sup_{\substack{h=h^*\\\|h\|\le1}}
             \min_{\tau\in C_r}\Tr h(\tau-\rho).
\]
At fixed $\rho$ the inner supremum is at most its trace norm distance to $C_r$ by duality.
At positive distance separate $C_r$ from the open trace norm ball of that radius about $\rho$ in the real space of Hermitian matrices.
Orient the separating functional toward $C_r$ and normalize its representing matrix $h$ to operator norm one.
Its supremum on the ball is $\Tr h\rho$ plus the radius, giving equality.
At zero distance take $h=0$.
The distance is continuous on $K_r$, hence attains a maximum.

Suppose every $\Delta_r$ vanishes.
Each $\sigma\in\mathcal K_s$ is a local limit of finite mixtures from $\mathcal N$, by taking errors below $1/r$ on increasing cubes and using translation invariance.
Put $X=\overline{\mathcal N}^{\,\mathrm{loc}}\subseteq\mathcal K_s$.
If a pure $\sigma$ lay outside $X$, every point of $X$ would admit a self-adjoint local test with expectation strictly larger there than at $\sigma$, after a possible sign change.
Cover $X$ by finitely many open sets on each of which one such difference exceeds a fixed positive threshold, using compactness.
Assign each term of each mixture to one covering set.
Pass to a subsequence on which all group weights converge and all normalized group averages of positive limiting weight converge in $\mathcal K_s$.
Each limiting average retains its positive gap, yet their convex combination equals $\sigma$.
This contradicts purity on the full algebra.
Hence $X$ contains every pure member of $\mathcal K_s$.
By \thmref{thm:energy} those with $F(t)=st$ and density $s$ already have local closure $\mathcal K_s$.
The converse follows by continuity of local expectations.
\end{proof}

\topic{Finite cube bound.}
For $L\ge r$ let $K_r^{(L)}$ consist of common $B_r$ marginals of states on $B_L$ with entropy at least $sL^D$ and identical marginals on all contained translates of $B_r$.
Equation~\eqref{eq:localtiling} gives $K_r\subseteq K_r^{(L)}$.
For any such block state, tile space with independent copies and average over the $L^D$ offsets.
The resulting invariant state has density at least $s$ by entropy additivity on full tiles, nonnegativity on partial tiles and concavity under averaging.
The test cube fits in one tile for a fraction $(1-(r-1)/L)^D$ of offsets.
All these offsets give the common marginal, and any two states have trace norm distance at most two.
Thus for self-adjoint $h$ on $B_r$ with $\|h\|\le1$,
\[
 0\le E_s(h)-\min_{\rho\in K_r^{(L)}}\Tr h\rho
 \le 2\left[1-\left(1-\frac{r-1}{L}\right)^D\right].
\]
Replacing $K_r$ by $K_r^{(L)}$ in the distance formula increases $\Delta_r$ by at most the same amount.

\section*{Acknowledgments}
I am deeply grateful to Professor Sangkook Choi, who introduced me to this field and first drew my attention to the volume-law problem.
His guidance shaped the questions I pursued and made this research possible.
I also thank Huayu Liu for alerting me to his December 2026 preprint and the Center for Advanced Computation at Korea Institute for Advanced Study for help with computing resources.

\section*{Methodology}
The author formulated the exact closure problem, proposed exploring correlated stochastic processes and directed the study of purity, entropy growth and higher dimensions.
He used ChatGPT and Codex from OpenAI for literature searches, proof development, checks and drafting.
Human verification is partial.
The author takes responsibility for the proofs and any errors.

\Needspace{36\baselineskip}
\phantomsection

\end{document}